\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,hmargin=1.02in,vmargin=0.82in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usepackage{tabularx}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\usepackage{fancyhdr}
\hypersetup{pdftitle={Dominating n × n chessboards with n/2 queens},pdfauthor={Jason Davies}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\file}[1]{\nolinkurl{#1}}
\newtheorem{gridlemma}{Lemma}[section]
\newtheorem{gridprop}[gridlemma]{Proposition}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\HBref}[2]{\hyperref[#1]{#2 (p.~\pageref*{#1})}}
\title{Dominating $n \times n$ chessboards with $n/2$ queens}
\author{Jason Davies}
\date{3 December 2026}
\begin{document}
\maketitle
\enlargethispage{\baselineskip}
\begin{abstract}
We determine which square chessboards of even order can be dominated by half as many
queens as there are rows. The board orders are precisely
$2,4,6,10,12,18,30,130,238$. We prove Weakley's Conjecture~4, which states that for
even $n>4$, every dominating set of $n/2$ queens on the $n\times n$
board occupies a single square colour. The proof uses interpolation on the
empty rows and columns to constrain the two diagonal families of a
hypothetical bichromatic placement. For monochromatic placements, a
finite analysis of Weakley's diagonal profiles completes the classification.
On the board of order 238 we give a dominating set of size 119 and an independent dominating set of size 120.
Together with previously known values and explicit coordinate constructions, our results
determine both the ordinary and independent domination numbers for every even $n\le240$.
\end{abstract}

\section{Introduction}\label{sec:overview}
For which even orders $n$ can $n/2$ queens dominate an $n\times n$ chessboard?
Write $Q_n$ for the graph whose vertices are the squares of an $n\times n$
board, with an edge between squares sharing a row, column or diagonal.
Its domination number $\gamma(Q_n)$ is the least number of queens that
cover the board, counting each queen's own square.
For even $n$ the lower bound is $\gamma(Q_n)\ge n/2$~\cite{FW,Weakley}.
We call a dominating set attaining this bound a \emph{half-size cover}.

\begin{theorem}[Equality orders]\label{thm:classification}
For positive even $n$,
\[
 \gamma(Q_n)=n/2 \quad\Longleftrightarrow\quad
 n\in\{2,4,6,10,12,18,30,130,238\}.
\]
\end{theorem}

\begin{theorem}[Weakley's Conjecture 4]\label{thm:weakley}
For every even $n>4$, all the queens in any half-size cover of $Q_n$
occupy squares of the same checkerboard colour.
\end{theorem}

The order-four exception is necessary. In board coordinates starting at
zero, queens at $(1,1)$ and $(2,1)$ dominate $Q_4$ and have opposite
colours. For $4<n\le24$, exhaustive searches had already verified the
monochromaticity assertion, leading Weakley to state his conjecture
\cite[discussion before Conjecture~4]{Weakley}. He gave monochromatic
half-size covers at the first eight
orders in Theorem~\ref{thm:classification} and identified 238 as the
first possible addition~\cite{Weakley}. Section~\ref{sec:construction}
gives a placement at 238. For $n\equiv2\pmod4$ above $400\,000$ the monochromatic exclusion relies on
Theorem~2.3 of Kong's preprint~\cite{Kong}. We enumerate the remaining profiles below that cutoff. Korsky's general
lower bound~\cite{Korsky} implies finiteness for unrestricted covers as
well.

\paragraph{Two parts of the proof.}
Call a cover \emph{monochromatic} if $x+y$ has the same parity for all
its queens $(x,y)$, and \emph{bichromatic} otherwise. We first determine
the orders of monochromatic half-size covers. We then exclude a
bichromatic half-size cover for every even $n>4$. This proves
Theorem~\ref{thm:weakley}. The first part then gives
Theorem~\ref{thm:classification}, with orders two and four checked
directly. The two parts use different information about the board.
In the monochromatic case each queen has a prescribed row and column
parity, and Weakley's profile equations control its diagonal labels.
In the bichromatic case take the Cartesian product of the empty columns
and empty rows. Each cell of that product must be covered by a
diagonal of its own colour. Interpolation and counts of cells on the
perimeter restrict which diagonal labels can do this.

\begin{theorem}[Monochromatic equality orders]\label{thm:mono}
A positive even board admits a monochromatic half-size cover exactly at
the nine orders in Theorem~\ref{thm:classification}.
\end{theorem}

\paragraph{Numerical consequences.}
Write $i(Q_n)$ for the minimum size of a dominating set of pairwise nonattacking queens.
By Theorem~\ref{thm:weakley} and Weakley's classification of independent monochromatic covers, $i(Q_n)=n/2$ at exactly two even orders, $2$ and $10$ (at order four, $i(Q_4)=3$), and $i(Q_n)\ge n/2+1$ at every other even order~\cite[Proposition~19]{Weakley}.
Weakley's Proposition~21 gives matching independent upper bounds through $n=120$~\cite{Weakley}.
Section~\ref{sec:sequence} combines nine adaptations of published placements of Neuhaus and Kong with $50$ repository independent placements and the order-238 cover $D_{120}$ to attain $i(Q_n)=n/2+1$ at every even order through $240$ outside $\{2,10\}$.
Outside the nine equality orders, Theorem~\ref{thm:classification} gives $\gamma(Q_n)\ge n/2+1$. The matching upper bound through $240$ follows from $\gamma(Q_n)\le i(Q_n)$ (for example, $\gamma(Q_{80})=i(Q_{80})=41$, while $\gamma(Q_{130})=65$ and $i(Q_{130})=66$).
Four of the accompanying reflected-pair constructions also have removable corner queens giving optimal odd-order covers at $201,225,229,233$.

Together with Weakley's monochromatic exclusions and upper bounds~\cite{Weakley},
our bichromatic exclusions give a second proof of $\gamma(Q_n)=n/2+1$ at
several orders previously settled by certified search, including
$n=48$~\cite{Djukic,Howe}, $n\in\{50,56,58,60,64\}$~\cite{Chan},
$n\in\{66,68,72\}$~\cite{Dubiel,Davies74}, and $n=74$~\cite{Davies74}.
At orders 50 and 66 the argument uses the fixed residue enumeration in
Appendix~\ref{hb:odd-half-quarters}. At order 74 the parity argument in
Section~\ref{odd:profiles} excludes a bichromatic 37-queen cover and
\eqref{eq:weakley} excludes a monochromatic one. The known independent
placement of 38 queens then gives $\gamma(Q_{74})=i(Q_{74})=38$.

\begin{corollary}\label{cor:finite}
\begin{enumerate}\setlength{\itemsep}{0pt}
\item For every positive even $n\le240$ outside the nine orders in Theorem~\ref{thm:classification}, $\gamma(Q_n)=n/2+1$. In particular, $\gamma(Q_{240})=121$.
\item For every positive even $n\le240$ outside $\{2,10\}$, $i(Q_n)=n/2+1$. In particular, $\gamma(Q_n)=i(Q_n)=n/2+1$ at $n=78,86,94$, and independence costs one extra queen precisely at $4,6,12,18,30,130,238$ in this range ($i(Q_{130})=66$, $i(Q_{238})=120$).
\item At the odd orders $201,225,229,233,237,239$, we have $\gamma(Q_n)=(n+1)/2$, giving $101$, $113$, $115$, $117$, $119$ and $120$, respectively.
\end{enumerate}
\end{corollary}

\paragraph{Reading the proof.}
The two placements at order 238 are given in Section~\ref{sec:construction}. Section~\ref{sec:weights} excludes
the remaining monochromatic profiles. Section~\ref{hb:half-bound-mod16} develops the grid-interpolation, binomial-recurrence, and boundary-symmetry tools used across all congruence classes. For Theorem~\ref{thm:weakley} the
following cases exhaust the even orders. We write $k=n/2$ for the size of the proposed cover. In Section~\ref{sec:odd-body}, $n=4m+2$ and $k=2m+1$.
In Sections~\ref{sec:quarters-body} and~\ref{sec:all-eight}, $n=4m$ and $k=2m$.
Coordinate origins and moment parameters are local to each case.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}ll>{\raggedright\arraybackslash}X@{}}\toprule
Case & Main argument & External inputs \\\midrule
Monochromatic & Weakley profiles and line weights (\S\ref{sec:weights}) & Weakley~\cite{Weakley}; Kong's cutoff and line weights~\cite{Kong} \\
$n\equiv6\pmod8$ & Neuhaus's theorem and finite frames (\S\ref{sec:six}) & Neuhaus~\cite[Satz~4.25]{Neuhaus} for $n\ge96$; earlier spacing lemmas at $78,86,94$; known orders through $70$ \\
$n\equiv2\pmod8$ & Parity means and reflected axes (\S\ref{sec:odd-body}) & $n=18$~\cite{Weakley}, $n=34$~\cite{Hint,Davies46} \\
$n\equiv4\pmod8$ & Equal colour counts and diagonal spacing (\S\ref{sec:quarters-body}) & $n=12,20$~\cite{Weakley}, $36$~\cite{Hint,Davies46}, $52$~\cite{Chan}; odd $Q_{4m-1}$~\cite{FW,Weakley} \\
$8\mid n$ & Equal parity grids and their reflections (\S\ref{sec:all-eight}) & $n\in\{8,16\}$~\cite{Weakley}; odd $Q_{4m-1}$~\cite{FW,Weakley} \\\bottomrule
\end{tabularx}
\end{center}
Thus outside $n\equiv6\pmod8$, the bichromatic exclusion relies only on established small-board values with $n\le52$ and the odd-board theorem of Finozhenok and Weakley~\cite{FW,Weakley}.
The appendices contain the coordinate certificates (Appendix~\ref{app:coordinates}), replay information (Appendix~\ref{app:verification}), general reflection and boundary-descent lemmas (Appendix~\ref{hb:general-lemmas}), and the case-specific calculations (Appendices~\ref{app:odd-details}--\ref{hb:aligned-anti-reflection}), ordered so that every lemma is proved before it is used.

\clearpage
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\clearpage

\section{Two placements on the board of order 238}\label{sec:construction}

Use coordinates $(x,y)\in\{0,\ldots,237\}^2$, with the column first.
Let $D_{119}$ and $D_{120}$ be the placements in
Appendix~\ref{app:coordinates}. Each contains exactly one queen on every
odd row and every odd column, given by a permutation of the odd
coordinates. The second placement also contains the corner $(0,0)$.
Thus both placements are monochromatic. The diagonal labels verify domination for both placements and
independence for the second.

Write $t=y-x$ and $s=x+y-236$, and let $[a,b]_4$ denote
$\{a,a+4,\ldots,b\}$. The four columns below give the progressions in
the difference and sum diagonal multisets, separated by residue modulo
four. The additional occurrences listed after the table complete the
multisets.
\[
\begin{array}{c|cccc}
 & t\equiv0 & t\equiv2 & s\equiv0 & s\equiv2 \\ \hline
 D_{119} & [-48,48]_4 & [-186,186]_4 & [-184,184]_4 & [-46,46]_4 \\
 D_{120} & [-48,48]_4 & [-182,182]_4 & [-180,184]_4 & [-46,50]_4
\end{array}
\]
For $D_{119}$ the two additional sum labels are $118$ and $120$, so the
sum label $120$ occurs twice. For $D_{120}$ the additional difference
labels are $-200,76,124$ and the additional sum labels are $-236,-182,186$.
Each queen $(x,y)$ in the appendix contributes $t=y-x$ and $s=x+y-236$. The corner of $D_{120}$ supplies $t=0$ and $s=-236$.

It suffices to check the even-even squares on empty rows and columns.
At such a square $t\equiv s\pmod4$.
For $D_{119}$ these squares satisfy $|t|+|s|\le236$, since this sum
equals $2\max\{|x-118|,|y-118|\}$. An unoccupied difference label
divisible by four has absolute value at least $52$. Its square
therefore has $|s|\le184$, within the prescribed sum progression.
An unoccupied difference label congruent to two has absolute value at
least $190$, which gives $|s|\le46$ in the other sum progression.

For $D_{120}$ the corner leaves only $x,y\in\{2,4,\ldots,236\}$ to
check. Now $|t|+|s-2|\le234$. If $t\equiv0\pmod4$ is unoccupied then
$|t|\ge52$, so $s\in[-180,184]_4$. If $t\equiv2\pmod4$ is unoccupied
then $|t|\ge186$, so $s\in[-46,50]_4$. This proves domination for both
placements. All four line families of $D_{120}$ have 120 distinct labels,
proving independence. The only attacking pair in $D_{119}$ is
$(153,203),(181,175)$, on the line $s=120$.

\begin{figure}[htbp]\centering
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\begin{tikzpicture}[x=0.023cm,y=0.023cm]
 \draw[black!45,line width=0.3pt] (-0.5,-0.5) rectangle (237.5,237.5);
 \draw[black!60,line width=0.5pt] (153,203) -- (181,175);
 \foreach \x/\y in {1/75,3/165,5/179,7/173,9/51,11/193,13/159,15/81,17/87,19/49,21/31,23/117,
25/107,27/73,29/127,31/209,33/55,35/221,37/19,39/157,41/151,43/69,45/47,49/171,
51/13,53/191,57/227,63/197,65/7,67/53,69/195,71/37,73/11,75/233,77/219,79/1,
81/231,83/33,85/125,87/135,89/35,91/115,93/97,95/123,97/105,99/143,101/133,103/91,
105/141,109/89,111/25,113/215,115/99,117/207,119/29,121/137,123/21,125/211,127/147,131/95,
133/145,135/103,137/93,139/131,141/113,143/139,145/121,147/201,149/101,151/111,153/203,155/5,
157/235,159/17,161/3,163/225,165/199,167/41,169/183,171/229,173/39,179/9,183/45,185/223,
187/65,191/189,193/167,195/85,197/79,199/217,201/15,203/181,205/27,207/109,209/163,211/129,
213/119,215/205,217/187,219/149,221/155,223/77,225/43,227/185,229/63,231/57,233/71,235/161} \fill[black!78] (\x,\y) circle[radius=0.82pt];
 \foreach \x/\y in {47/153,55/169,59/213,61/67,107/237,129/23,175/61,177/177,181/175,189/59,237/83} \draw[draw=black,fill=white,line width=0.52pt] (\x,\y) circle[radius=1.52pt];
\end{tikzpicture} &
\begin{tikzpicture}[x=0.023cm,y=0.023cm]
 \draw[black!45,line width=0.3pt] (-0.5,-0.5) rectangle (237.5,237.5);
 \foreach \x/\y in {1/151,3/57,5/163,9/187,11/165,13/95,15/77,17/191,19/121,21/203,23/113,25/29,
27/105,29/71,31/97,33/23,35/201,37/67,39/41,41/79,43/189,47/65,49/27,51/17,
53/175,55/61,59/13,61/3,63/193,65/227,67/237,69/55,71/205,73/199,75/185,77/7,
79/217,83/123,85/179,87/229,89/195,91/5,93/129,95/103,97/145,99/111,101/219,103/147,
105/85,107/139,109/223,111/83,113/89,115/213,117/101,121/137,123/25,125/149,127/155,129/15,
131/99,133/153,135/91,137/19,139/127,141/93,143/135,145/109,147/233,149/43,151/9,153/59,
155/115,159/21,161/231,163/53,165/39,167/33,169/183,171/1,173/11,175/45,177/235,179/225,
183/177,185/63,187/221,189/211,191/173,195/49,197/159,199/197,201/171,203/37,205/215,207/141,
209/167,211/133,213/209,215/125,217/35,219/117,221/47,223/161,225/143,227/73,229/51,233/75,
235/181,237/87} \fill[black!78] (\x,\y) circle[radius=0.82pt];
 \foreach \x/\y in {0/0,7/81,45/169,57/107,81/157,119/69,157/131,181/207,193/119,231/31} \draw[draw=black,fill=white,line width=0.52pt] (\x,\y) circle[radius=1.52pt];
\end{tikzpicture} \\
\small $D_{119}$ & \small $D_{120}$ (independent)
\end{tabular}
\caption{The two covers of $Q_{238}$. Filled dots occur in half-turn pairs.
Open circles mark the remaining queens, including the corner in $D_{120}$.
The segment in $D_{119}$ joins its only attacking pair.}\label{fig:placements}
\end{figure}

\paragraph{Finding the permutations.}
In coordinates $(X,Y)=(x-118,y-118)$, Weakley's parameters for
$D_{119}$ are $(k,e,d)=(119,69,1)$~\cite[Theorem~18]{Weakley}. The
prescribed differences and sums specify an exact-cover problem. A queen
uses one column, one row, one difference label and one sum occurrence.
As illustrated in Figure~\ref{fig:placements}, we searched for eleven individual queens with the remaining 108 queens
in half-turn pairs $(X,Y),(-X,-Y)$. Similarly, the odd-coordinate
permutation of $D_{120}$ consists of nine individual queens and 55
pairs about $(119,119)$ in board coordinates. In each search a candidate
pair consumes the line occurrences of both its members.

To constrain the last matching, one may shift the coordinate origin to
$(h,g)$. A queen with coordinates $(X,Y)$ then contributes
\[
 |X-h|+|Y-g|
   =\max\bigl\{|(Y-X)-(g-h)|,\, |(Y+X)-(g+h)|\bigr\}.
\]
The sum on the left is fixed by the remaining row and column labels.
For diagonal magnitudes $a,b$ on the right and a threshold $m$, the
quantity $m+(a-m)_++(b-m)_+-\max(a,b)$ is nonnegative, where
$(u)_+=\max(u,0)$. Choosing a threshold for each compatible pair of
residue classes fixes the sum of these nonnegative quantities from the
four line multisets. We imposed these sums as integer constraints in the
matching search. The appendix permutations alone certify domination by $D_{119}$ and independent domination by $D_{120}$.

\paragraph{Domination numbers.}
The lower bound $\gamma(Q_{238})\ge119$ gives equality for $D_{119}$.
Call a dominating set \emph{orthodox} if it occupies all rows of one parity
and all columns of one parity, with the two parities chosen independently.
Neuhaus proved that a half-size dominating set is orthodox when
$n\equiv6\pmod8$ and $n\ge96$~\cite[Satz~4.25]{Neuhaus}. At size
$n/2$ on an even board, orthodoxy puts every queen at the intersection
of the prescribed row and column parities, making the set
monochromatic. Weakley's classification of independent monochromatic
half-size covers allows only $n=2,10$~\cite[Proposition~19]{Weakley}.
Consequently $i(Q_{238})\ge120$, and $D_{120}$ attains the bound.

Row and column zero of $D_{119}$ are empty. Deleting them and
subtracting one from each surviving coordinate gives a 119-queen cover
of $Q_{237}$. In the other direction, adjoining row and column 238 and
placing a queen at their common corner gives a 120-queen cover of
$Q_{239}$. The lower bounds of Finozhenok and Weakley~\cite{FW} give
$\gamma(Q_{237})=119$ and $\gamma(Q_{239})=120$, also as in
Weakley's neighbour relation~\cite[Proposition~15]{Weakley}.

\section{Diagonal profiles and the finite exclusion}\label{sec:weights}

On an even board a monochromatic half-size cover is orthodox
\cite[Proposition~13]{Weakley}. Conversely, an orthodox cover of this size
has exactly one queen in each prescribed row and exactly one in each prescribed column. All queens therefore have the same colour. By Kong's
Theorem~2.3, an orthodox cover for $n\ge400\,001$ has size strictly greater
than $(\tfrac12+\tfrac1{80\,000})n-2$, which already exceeds $n/2$
\cite{Kong}. Thus a finite check suffices.

Weakley's Theorem~17 gives precisely $4,12$ when $4\mid n$, and a single
queen covers $Q_2$. Write $n=2k$ with $k\ge3$ odd. Place the upper right square at $(k,k)$ with precisely the odd rows and columns
occupied~\cite[Definition~14]{Weakley}. Both occupied coordinate lists are
\[
 I_k=\{2-k,4-k,\ldots,k\}.
\]
Every member occurs exactly once in each. By Theorem~18 and the discussion following Proposition~19 of \cite{Weakley}, there are odd
integers $1\le d,e\le k$ satisfying
\begin{equation}\label{eq:weakley}
        d^2+(k-1)e^2=\frac{k(k^2+2)}3 .
\end{equation}
In Weakley's notation $s_i$ and $d_i$ are the smallest magnitudes of a missing
sum and difference label in residue $i$ modulo four, for $i=0,2$.
His equations give $\{s_0,s_2\}=\{k-e,k+e\}$ and $d_{2-i}=s_i+2$.
Index each group by $r=s_i$. Since $e$ is odd, $(k+e)-(k-e)=2e\equiv2\pmod4$,
so the two values of $r$ lie in distinct even residues modulo four and the
two groups below are disjoint. In the group indexed by $r$, every
difference $t=y-x$ in $T_r$ and every sum $s=x+y$ in $S_r$ below must occur.
\[
 T_r=\{2-r,6-r,\ldots,r-2\},\qquad
 S_r=\{4-r,8-r,\ldots,r-4\}.
\]
A progression with lower endpoint greater than its upper endpoint is empty.
The sum multiset in the group is $S_r$ together
with the one additional occurrence $a_r\in\{k-d,k+d\}$ congruent to
$r\bmod4$. Indeed the coordinates are odd, so $t$ and $s$ have opposite
even residues modulo four. Thus pairing a difference in $T_r$ with a sum
requires that sum to come from the same group. An additional occurrence
may duplicate a required sum. Since $|T_r|=r/2$ and the two groups
account for all $k$ queens, each difference occurs once. A profile
therefore prescribes the two coordinate lists $I_k$, the differences
and the sums. A placement must match these four lists occurrence by
occurrence so that $t=y-x$ and $s=y+x$ at every queen.

\paragraph{Enumerating the profiles.}
For $C=k(k^2+2)/3$ the inequalities $1\le d^2\le k^2$ require
\[
       C-k^2\ \le\ (k-1)e^2\ \le\ C-1.
\]
For each odd $3\le k\le200\,000$ we enumerate odd $e$ in this interval
using integer square roots, retaining $C-(k-1)e^2$ exactly when it is an
odd square. There are 57 triples. Table~\ref{tab:profiles} gives the
number in each range and the outcome of the weight tests.

\begin{table}[htbp]\centering
\begin{tabular}{@{}rrl@{}}\toprule
Board order $n$ & Profiles & Orders surviving the weight tests\\\midrule
$6$--$99$           & 6 & $6,10,18,30,38$\\
$100$--$999$        & 8 & $130,238$\\
$1000$--$9999$      & 14 & none\\
$10\,000$--$99\,999$    & 15 & none\\
$100\,000$--$400\,000$  & 14 & none\\\bottomrule
\end{tabular}
\caption{Odd $k=n/2$ satisfying \eqref{eq:weakley}. At 870 the weight
test uses a separate integer certificate.}\label{tab:profiles}
\end{table}

\paragraph{A line-weight test.}
Give each prescribed line occurrence a weight. The profile fixes their
total, while a lower bound on the four weights at each queen gives a
minimum total for any placement. A profile with too little weight is
therefore impossible. We bound the two queens supplying the additional
sum occurrences separately.

Use the row function $F$ and the two diagonal functions $P_S,P_L$ of
Kong \cite[Lemma~5.1 and Appendix~A]{Kong}, in units where the required
weight is $10^6$. Their knot ordinates are integers in these units.
In order of increasing $r$, write $P_r=P_S,P_L$, with
respective domain endpoints $b_r=0.424,1.578$. The pointwise inequality
used here is
\begin{equation}\label{eq:pointwise}
 F(u)+F(v)+P_r(u-v)+P_r(u+v)\ge10^6
 \quad(0\le v\le u\le1,\ u+v\le b_r).
\end{equation}
For completeness, the checker verifies it directly from the published knot
tables. The lines on which $u,v,u-v,u+v$ attain a knot subdivide the
domain into polygons, and include all domain edges. On each polygon the
left side is affine. Intersecting the knot lines and evaluating at the
resulting vertices uses rational arithmetic throughout.

Choose the shift $c=0$, except that $c=1$ at $n=726$. Choose the least
positive integer $H$ for which $|x-c|\le H$ for $x\in I_k$ and
$|t|,|s-2c|\le H b_r$ for $t\in T_r,s\in S_r$, with each bound imposed
on its own family. The integer weights are
\[
 R(x)=\left\lceil F(|x-c|/H)\right\rceil,\quad
 D_r(t)=\left\lceil P_r(|t|/H)\right\rceil,\quad
 U_r(s)=\left\lceil P_r(|s-2c|/H)\right\rceil .
\]
Designate one queen per group as supplying its additional sum occurrence.
Every other queen supplies a required sum. At such a queen, let $u,v$ be
$|x-c|/H,|y-c|/H$ in decreasing order. The two magnitudes
$|t|/H,|s-2c|/H$ are $u-v,u+v$ in some order. Consequently its two
orthogonal and two diagonal weights sum to at least $10^6$ by
\eqref{eq:pointwise}, also after rounding upwards.

Give the additional sum occurrence weight zero. Its queen still costs
at least
\[
 E_r=\min_{\substack{t\in T_r\\
            x=(a_r-t)/2\,\in I_k\\ y=(a_r+t)/2\,\in I_k}}
             \bigl(R(x)+R(y)+D_r(t)\bigr).
\]
If the minimum is over the empty set, the profile is impossible. Two
queens on the same sum line can be assigned separately to its ordinary
and additional occurrences. Counting all slots with multiplicity therefore
gives the necessary inequality
\begin{equation}\label{eq:weight}
 2\sum_{x\in I_k}R(x)
 +\sum_r\left(\sum_{t\in T_r}D_r(t)+\sum_{s\in S_r}U_r(s)\right)
 \ \ge\ (k-2)10^6+\sum_r E_r .
\end{equation}
Of the 57 profiles, 49 violate \eqref{eq:weight}. For example, at order
726 its left side minus its right side is $-2254$. At 870 this difference
is $58\,276$, and we use the following certificate.

\paragraph{The certificate for order 870.}
Here $(k,e,d)=(435,251,309)$. Give each of the $435$ slots in
each of the four families an integer weight, distinguishing an additional
sum occurrence from a required occurrence of the same label. The four integer lists are given in
\file{data/frame/q870_monochromatic_line_weights.txt} of \cite{software}.
We verify two properties. For each choice of a difference
slot $t$ and a sum slot $s$ whose intersection $((s-t)/2,(s+t)/2)$ lies in
$I_k^2$, the sum of the four incident weights is nonnegative. The sum of
the weights of all slots is $-22\,547$. A placement using every slot once
would make this negative total the sum of $435$ nonnegative contributions.
This excludes the profile.

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
The seven orders surviving both weight tests appear in
Table~\ref{tab:profiles}. At 38 the only profile is $(19,11,11)$.
When $d=e$ the additional sums lie at the first missing absolute indices,
so they are distinct from the required sums. Rows, columns and differences
are already distinct. Weakley's Proposition~19 permits an independent
monochromatic half-size cover only at $n=2,10$, and thus excludes 38
\cite[discussion following Proposition~19]{Weakley}. Weakley gives covers
at $2,4,6,10,12,18,30,130$ \cite[Proposition~21]{Weakley}. The placement in
Section~\ref{sec:construction} supplies the remaining order 238.
\end{proof}

\section{Interpolation on empty rows and columns}\label{hb:half-bound-mod16}

Let $C$ and $R$ denote the indices of the columns and rows containing no queen.
At every square outside $C\times R$ the row or column already dominates the square.
For $(x,y)\in C\times R$, domination is exactly the alternative
$y-x\in D$ or $y+x\in S$, where $D,S$ are the occupied difference and sum labels.
We count labels with multiplicity unless we specify a set of distinct labels.
On each parity class $(x\bmod2,y\bmod2)$ of $C\times R$, only queens of the corresponding square colour can contribute a diagonal label.

The perimeter of a $c$-by-$r$ Cartesian grid, $c,r\ge2$, has $2c+2r-4$
targets, and a diagonal contains at most two of them. Hence diagonal
coverage requires at least $c+r-2$ distinct lines. The same bound holds
when one side contains a single coordinate, since each line meets it at
most once. A more precise version for a nearly saturated square will
also be useful.

\begin{lemma}\label{hb:radius-boundary}
Let $g\ge2$. If $g$ column coordinates and $g$ row coordinates form a grid
covered by at most $2g-1$ diagonals, the axes have the same span. Their
multisets of distances from the respective midpoints of the spans agree.
\end{lemma}
\begin{proof}
If one span were larger, the two extreme lines on that axis would require
$2g$ separate diagonal labels. Let the common half-span be $A$. For
$0\le r<A$, let $a_r,b_r$ count the interior columns and rows at distance $r$
from their respective midpoints. The horizontal sides have $2a_r$ targets
of this radius and the vertical sides have $2b_r$. A line through an open
side either reaches another open side at this same radius or has only one
boundary target. Hence these targets require at least $2\max(a_r,b_r)$ lines.
The corners require at least two further lines. Both sums
$\sum a_r,\sum b_r$ equal $g-2$, so any mismatch forces at least
$2+2(g-1)=2g$ lines.
\end{proof}

\subsection{Diagonal coverage on a Cartesian grid}\label{hb:half-bound-mod16:diagonal-coverage-on-a-cartesian-grid}

\begin{lemma}[Grid bound and equality]\label{hb:grid-bound}
Let $C,R$ be nonempty finite sets of real coordinates. Suppose each point of $C\times R$ shares a diagonal with one of $g$ points $(u_s,v_s)$. Put $a=\lceil |C|/2\rceil$ and $b=\lceil |R|/2\rceil$. Then

\[a+b\le g+1.\]

If equality holds and $|C|=2a$, the mean of $C$ equals the mean of the $g$ coordinates $u_s$, counted with multiplicity. The transposed statement holds for $R$.

\end{lemma}
\begin{proof} The polynomial

\[P(x,y)=\prod_{s=1}^g\big((y-v_s)^2-(x-u_s)^2\big)\]

vanishes on the grid. For a finite set $Z$ let $L_Z$ take the coefficient of degree $|Z|-1$ in the interpolation polynomial on $Z$. On the monomials of degree below $|Z|-1$ it gives zero, and on those of degrees $|Z|-1$ and $|Z|$ it gives $1$ and $\sum_{z\in Z}z$, respectively. The last identity follows by reducing $t^{|Z|}$ modulo $\prod_{z\in Z}(t-z)$.

If $g\le a+b-2$, choose $i+j=g$ with $0\le i<a$ and $0\le j<b$. Take subsets of $C,R$ of sizes $2i+1,2j+1$. Applying their interpolation functionals successively to $P$ gives zero. Since $P$ has degree $2g$, the result is also the coefficient of $x^{2i}y^{2j}$ in $(y^2-x^2)^g$, namely $(-1)^i\binom gi\ne0$. This proves the bound.

Now let $g=a+b-1$ and $|C|=2a$. Restrict $R$ to any $2b-1$ elements. Write $U=\sum_su_s$ and $V=\sum_sv_s$. The terms of degrees $2g$ and $2g-1$ in $P$ are $(y^2-x^2)^g$ and $2(xU-yV)(y^2-x^2)^{g-1}$. The two interpolation functionals annihilate all terms with $x$-degree below $2a-1$ or $y$-degree below $2b-2$. The degree-$2g$ term is even in $x$, so $x^{2a-1}y^{2b-1}$ has coefficient zero. Only $x^{2a}y^{2b-2}$ and $x^{2a-1}y^{2b-2}$ contribute, giving

\[\binom ga\sum_{x\in C}x=2\binom{g-1}{a-1}U.\]

Dividing gives $\sum_{x\in C}x/(2a)=U/g$, as claimed.
\end{proof}

\begin{lemma}[Single-repeat column congruence]\label{hb:single-repeat-congruence}
Suppose $k$ queens occupy $k-1$ columns of $\{0,\ldots,2k-1\}$, with one
column $w$ holding two queens and the remaining $k-2$ occupied columns
singly occupied. Then the $k+1$ empty columns and the $k$ queen column
occurrences cannot share a common mean $t$.
\end{lemma}
\begin{proof}
If they share the mean $t$, then $kt$ and $(k+1)t$ are both integers, so
$t$ is an integer. Summing the $k+1$ empty column coordinates once and the
$k$ queen column coordinates with multiplicity counts every board column
once together with one extra copy of $w$, giving
\[
 (2k+1)t=k(2k-1)+w.
\]
Since $k(2k-1)\equiv1\pmod{2k+1}$, this forces $w\equiv-1\pmod{2k+1}$,
impossible for $0\le w\le2k-1$.
\end{proof}

\subsection{Power sums on a grid}\label{hb:grid-moments}

For a finite set $Z$ with $b$ coordinates, write $L_Z$ for the coefficient
of degree $b-1$ in the remainder modulo $\prod_{z\in Z}(T-z)$.
If $P$ vanishes on $C\times R$, then $L_CL_R(P)=0$. For sets or multisets
put $p_j(Z)=\sum_{z\in Z}z^j$ and define
\[
 H_i(Z)=[t^i]\prod_{z\in Z}(1-zt)^{-1},\qquad
 E_i(Z)=[t^i]\prod_{z\in Z}(1-zt).
\]
Division by the monic polynomial gives $L_Z(T^{b-1+i})=H_i(Z)$ for
$i\ge0$. Set $H_i(Z)=0$ for $i<0$. The remainder identity holds for multisets as well, since division by
the same monic product counts its roots with multiplicity. In particular,
if $\prod_{z\in Z}(x-z)$ divides $P(x,y)$ for each $y$ in a set $R$,
then $L_ZL_R(P)=0$, even when $Z$ has repeated coordinates. The logarithms of the two series are respectively
$\sum_{j\ge1}p_jt^j/j$ and its negative.

Suppose the diagonal lists $D,S$, of sizes $d_0,s_0$, cover $C\times R$. Form
$P=\prod_{d\in D}(y-x-d)\prod_{s\in S}(y+x-s)$. Write
$e=d_0+s_0-|C|-|R|+2$. Give $p_j$ weight $j$, adding weights in a
product. For example,
\[
 H_2=(p_1^2+p_2)/2,\qquad E_2=(p_1^2-p_2)/2.
\]
The degree $d_0+s_0$ of $P$ exceeds the first total degree
$|C|+|R|-2$ seen by $L_CL_R$ by $e$. A monomial multiplier of degree
$w-e$ brings this excess to $w$. Each degree spent on a diagonal label
or left over on a coordinate axis contributes one unit of weight.
Thus for $0\le a\le w-e$, applying $L_CL_R$ to $x^a y^{w-e-a}P$ gives
\begin{equation}\label{hb:moment-equation}
 \sum_{i+j+d+s=w} H_i(C)H_j(R)E_d(D)E_s(S)
 [z^{|C|-1-a+i}](1-z)^{d_0-d}(1+z)^{s_0-s}=0 .
\end{equation}
Terms with $d>d_0$ or $s>s_0$ are omitted. To compare two such identities,
suppose the four list sizes agree in the two identities and all corresponding power sums below degree $w$ match. The only differences that
can contribute in~\eqref{hb:moment-equation} are the single moments
$p_w$ of the four lists. Their coefficients in $H_w,E_w$ are respectively
$1/w,-1/w$. In particular, put $j=|C|-1-a$ and write $\Delta$ for
the first value less the second. Multiplying the difference by $w$ gives
\begin{align*}
0={}&\Delta p_w(C)[z^{j+w}](1-z)^{d_0}(1+z)^{s_0}
 +\Delta p_w(R)[z^j](1-z)^{d_0}(1+z)^{s_0}\\
 &-\Delta p_w(D)[z^j](1-z)^{d_0-w}(1+z)^{s_0}
 -\Delta p_w(S)[z^j](1-z)^{d_0}(1+z)^{s_0-w}.
\end{align*}
Omit the difference-label term for $w>d_0$ and the sum-label term for $w>s_0$.

To prove a reflection symmetry, we compare the identities for a grid and
its reflected image. Once the lower power sums agree, their contributions
cancel, leaving linear equations for the differences of the power sums
at degree $w$. If these equations give agreement through the size of a
coordinate or label multiset, Newton's identities identify its monic root
polynomial with that of its image. The two multisets therefore agree,
including multiplicities. We use the same comparison for transposed grids.

Two low-degree identities on a $g\times g$ square grid recur throughout
the proofs.

\begin{lemma}[Low-degree square-grid identities]\label{hb:square-moments}
Let $X,Y$ be sets of $g$ real coordinates, and suppose $g$ points
$(u_i,v_i)$ cover $X\times Y$ diagonally. Put $a=\sum_{x\in X}x$,
$b=\sum_{y\in Y}y$, $U=\sum u_i$, $V=\sum v_i$, and $J=\sum u_iv_i$.
\begin{enumerate}
\item\label{sq:odd} If $g\ge1$ is odd, then
\[
 (g+1)(U-a)^2+g\sum_{x\in X}x^2-a^2
  =(g+1)(V-b)^2+g\sum_{y\in Y}y^2-b^2.
\]
\item\label{sq:even} If $g\ge2$ is even, then
\[
 gJ-UV=(g-1)(a-U)(b-V).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For $g=1$, write $X=\{x\}$ and $Y=\{y\}$. Diagonal coverage gives
$(u_1-x)^2=(v_1-y)^2$. This proves the odd identity since its two
variance terms vanish. Now assume $g\ge2$.
Put $P(x,y)=\prod_{i=1}^g\big((y-v_i)^2-(x-u_i)^2\big)$ and $L=y^2-x^2$.
Write $K=\sum u_i^2$ and $M=\sum v_i^2$. The three highest homogeneous
parts of $P$ are
\[
 L^g,\qquad 2(Ux-Vy)L^{g-1},\qquad
 (M-K)L^{g-1}+\bigl(2(U^2-K)x^2-4(UV-J)xy+2(V^2-M)y^2\bigr)L^{g-2}.
\]
For~\ref{sq:odd}, translate each axis to its grid mean so that $a=b=0$,
and write $Q_X=\sum x^2$, $Q_Y=\sum y^2$. Then $L_X$ takes values
$1,0,Q_X/2$ on degrees $g-1,g,g+1$, and likewise for $L_Y$. Set
$s=(g-1)/2$. Applying $L_XL_Y$ to $P$ and dividing by
$(-1)^s\binom{2s}{s}$ gives $g(Q_Y-Q_X)/(g+1)+V^2-U^2=0$, so
$(g+1)U^2+gQ_X=(g+1)V^2+gQ_Y$. Restoring the translations gives the claim.

For~\ref{sq:even}, apply $L_XL_Y$ to $P$ directly and divide by
$(-1)^{g/2}\binom{g}{g/2}$. The degree-$2g$ term contributes $ab$, the
degree-$(2g-1)$ term contributes $-bU-aV$, and in degree $2g-2$ only the
mixed term contributes, giving $g(UV-J)/(g-1)$. Equating the sum to zero
yields the identity.
\end{proof}

\subsection{Binomial duality, recurrence and linear independence}\label{hb:binomial-toolbox}

\begin{lemma}[Perimeter-tight coefficient test]\label{hb:binomial-duality}
Suppose a $c\times r$ Cartesian grid ($c,r\ge2$) is covered diagonally by
$d$ difference and $s$ sum labels with $d+s=N:=c+r-2$. Then
\[
 [u^{c-1}](1-u)^d(1+u)^s=0,
\]
and equivalently $[u^d](1-u)^{c-1}(1+u)^{r-1}=0$, via the binomial
duality
\begin{equation}\label{eq:binomial-duality}
 \binom{N}{d}[u^{c-1}](1-u)^d(1+u)^{N-d}
  =\binom{N}{c-1}[u^d](1-u)^{c-1}(1+u)^{r-1}.
\end{equation}
In particular:
\begin{enumerate}
\item if $c=r$, then $d$ must be odd;
\item if $|c-r|=1$, no such cover exists (hence $d+s\ge c+r-1$);
\item if $|c-r|=2$, then $d=s$ and $d$ must be even;
\item if $|c-r|=3$ and $p=\min(c,r)-1$ is even, no such cover exists.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $P=\prod_{t\in D}(y-x-t)\prod_{u\in S}(y+x-u)$. Its degree is
$N=c+r-2$, so $L_CL_R(P)=0$ extracts the coefficient of $x^{c-1}y^{r-1}$ in
its top homogeneous part $(y-x)^d(y+x)^s$, namely
$[u^{c-1}](1-u)^d(1+u)^s$. Expanding both sides of
\eqref{eq:binomial-duality} gives the common sum
$\sum_i(-1)^i\frac{N!}{i!(d-i)!(c-1-i)!(r-1-d+i)!}$.

Put $p=\min(c,r)-1$. Up to replacing $u$ by $-u$ (which multiplies the
coefficient by $(-1)^d$), $(1-u)^{c-1}(1+u)^{r-1}$ equals
$(1-u^2)^p(1+u)^{|c-r|}$. For $|c-r|=0$ its odd coefficients vanish and
its even coefficients are nonzero. For $|c-r|=1$ every coefficient of
$(1-u^2)^p(1+u)$ is nonzero. For $|c-r|=2$ the odd coefficients of
$(1-u^2)^p(1+2u+u^2)$ are $2(-1)^j\binom{p}{j}\ne0$, while the even
coefficient at $2j$ is $(-1)^j\big(\binom{p}{j}-\binom{p}{j-1}\big)$,
which vanishes only when $2j=p+1$, i.e.\ $d=s$ is even. For $|c-r|=3$ the
coefficients of $(1-u^2)^p(1+3u+3u^2+u^3)$ at $2j$ and $2j+1$ vanish only
when $4j=p+1$ or $4j=3(p+1)$, respectively; both right sides are odd when
$p$ is even.
\end{proof}

\begin{lemma}[Binomial recurrence and linear independence]\label{hb:binomial-recurrence}
Let $d,s\ge1$ and $1\le r\le s$, put $N=d+s-r$, and define
\[
 c_j=[z^j](1-z)^d(1+z)^s,\qquad
 b_j=[z^j](1-z)^d(1+z)^{s-r},\qquad
 e_j=c_j-c_{j-1}=[z^j](1-z)^{d+1}(1+z)^s.
\]
Set $\mathcal{L}(u)_j=(j+1)u_{j+1}+(N-j+1)u_{j-1}-(s-d-r)u_j$.
\begin{enumerate}
\item\label{bin:op} For every integer $j$, $\mathcal{L}(b)_j=0$,
$\mathcal{L}(c)_j=r e_j$, and $\mathcal{L}(c_{\cdot+r})_j=-r e_{j+r+1}$.
In particular $(b_j)$ has no two consecutive zeros in $[0,N]$.
\item\label{bin:sym} When $d=s=g$, set $f_j=[z^j](1-z)^{g-r}(1+z)^g=(-1)^j b_j$.
Then $r f_j=(j+1)f_{j+1}+(N-j+1)f_{j-1}$ for all $j$, and
$(f_j,f_{j+2})\ne(0,0)$ for every $j\in[0,N-1]$.
\item\label{bin:indep} When $d=s=g$ and $j\in[2,N-2]$ satisfies
$j+r\equiv0\pmod2$, the vectors $(f_k)$ and $(c_{k+r})$ are linearly
independent on $\{j-2,j,j+2\}$. By reversal $k\mapsto N-k$, when
$j\in[2,N-2]$ is even, $(f_k)$ and $(c_k)$ are linearly independent on
$\{j-2,j,j+2\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~\ref{bin:op}, write $B(z)=(1-z)^d(1+z)^{s-r}$, $C(z)=(1-z)^d(1+z)^s$,
and $E(z)=(1-z)C(z)$. For any Laurent series $U(z)=\sum u_j z^j$,
$\mathcal{L}(u)_j$ is the coefficient of $z^j$ in
$(1-z^2)U'(z)+(Nz-(s-d-r))U(z)$. Logarithmic differentiation gives
$(1-z^2)B'(z)=((s-d-r)-Nz)B(z)$ and $(1-z^2)C'(z)=((s-d)-(d+s)z)C(z)$, so
the operator annihilates $B(z)$ and maps $C(z)$ and $z^{-r}C(z)$ to
$rE(z)$ and $-r z^{-r-1}E(z)$, respectively. Since $N-j+1>0$ for all
$j\le N$, two consecutive zeros of $(b_j)$ in $[0,N]$ propagate downward
to $b_0=1$, a contradiction.

For~\ref{bin:sym}, replacing $z$ by $-z$ gives $f_j=(-1)^j b_j$ and the
stated recurrence. At $j=N-1$, direct expansion gives
$f_{N-1}=(-1)^{g-r}r\ne0$. If $0\le j\le N-2$ and $f_j=f_{j+2}=0$, then
the recurrence at $j+1$ gives $r f_{j+1}=0$, hence $f_{j+1}=0$, yielding
two consecutive zeros in $[0,N]$.

For~\ref{bin:indep}, set $v_k=c_{k+r}$. Since $0<j-2+r<j+2+r\le2g$ and
$j+r$ is even, all three values $v_{j-2},v_j,v_{j+2}$ are nonzero, and
$(f_{j-2},f_j)\ne(0,0)$ by~\ref{bin:sym}. Iterating the recurrence
for $f$ twice at $j$ yields
\[
 r^2 f_j=(j+1)(j+2)f_{j+2}
  +\bigl((j+1)(N-j)+j(N-j+1)\bigr)f_j
  +(N-j+1)(N-j+2)f_{j-2}.
\]
If $f_k=\lambda v_k$ on $\{j-2,j,j+2\}$, then $\lambda\ne0$. Substituting
$v_{j+2}/v_j=-(N-j)/(j+r+2)$ and $v_{j-2}/v_j=-(j+r)/(N-j+2)$ gives
\[
 r^2=r\left(\frac{(j+1)(N-j)}{j+r+2}-(N-j+1)\right)<0,
\]
since $j+1<j+r+2$ and $N-j\ge2$, a contradiction. Finally,
$f_{N-k}=(-1)^{g-r}f_k$ and $c_{(N-k)+r}=c_{2g-k}=(-1)^g c_k$, so
reversing the index transfers independence to $(f_k)$ and $(c_k)$ when
$j$ is even.
\end{proof}

\subsection{Boundary and endpoint symmetry lemmas}\label{hb:boundary-toolbox}

\begin{lemma}[Two-radius symmetry]\label{hb:two-radius-symmetry}
Let $H$ be a finite real multiset, $c\in\mathbb{R}$, and $e>0$. If the
multisets $\{|u-c+e|:u\in H\}$ and $\{|u-c-e|:u\in H\}$ coincide, then
$H=2c-H$ as multisets.
\end{lemma}
\begin{proof}
Translate $H$ by $-c$ so that $c=0$. For every integer $j\ge1$,
$\sum_{v\in H}\big((v+e)^{2j}-(v-e)^{2j}\big)=0$. The leading odd power
in $(v+e)^{2j}-(v-e)^{2j}$ is $4je\,v^{2j-1}$, with $4je>0$. Induction
shows that every odd power sum of $H$ vanishes, and Newton's identities
give $H=-H$.
\end{proof}

\begin{lemma}[Zero-in-hull endpoint structure]\label{hb:zero-in-hull}
Let $k=2m\ge2$ and $M=2k-1$. Suppose $k$ queens occupy $k$ distinct rows
of $\{0,\ldots,M\}$, with empty row set $R$. Write $x$ for the shifted
column coordinate and $y$ for the original row index. Suppose that the
multiset of the queens' $k$ differences $y-x$ and the multiset of their
$k$ sums $y+x$ coincide, and denote this multiset by $L$.
Let $X=\{0\}\cup(\pm U)$, where $U\subset(0,\infty)$ has size $m$.
Suppose the queens' diagonals cover $X\times R$ in these coordinates.
Then $L=R$, $\{0,M\}\subseteq R$, $U\subseteq R\cap(0,M)$, there is a unique $u\in U$ with $u>M/2$,
\[
 R=\{0,M\}\cup U\cup(M-U)=M-R,
\]
and $R=H\cup(u+H)$, where $H=R\cap[0,M/2)$ has size $m$ and satisfies
$H=(M-u)-H$.
\end{lemma}
\begin{proof}
At column $x=0$ the only possible label for row $y$ is $y$ itself.
Thus all $k$ distinct members of $R$ occur in $L$. Since $L$ has $k$
occurrences, $L=R$ with each label occurring once. Each queen row is the average of its two labels and thus
lies in $[\min R,\max R]$; because every board row is either occupied or
in $R$, the endpoints $0,M$ belong to $R$. Coverage of $U\times\{0,M\}$
by $L=R\subseteq[0,M]$ gives $U\subseteq R$ and $M-U\subseteq R$.
If $M\in U$, the only rows that can be covered at column $M$ are $0,M$.
This forces $R=\{0,M\}$, so $k=2$ and $M=3$. The occupied rows are $1$ and $2$,
and neither is the average of two labels in $\{0,3\}$. Hence $M\notin U$.

For any $u\in U$ with $u>M/2$, coverage at column $u$ maps every
$y\in R\cap[0,M/2)$ to $y+u\in R\cap(M/2,M]$ and every
$y\in R\cap(M/2,M]$ to $y-u\in R\cap[0,M/2)$. Hence $u$ equals the
difference of the means of those two halves of $R$, so at most one such
$u\in U$ exists. Since $M$ is odd, $U\cap(M-U)$ consists of pairs
$\{x,M-x\}$ with $x>M/2$, and therefore has size at most two. On the
other hand $\{0,M\}\cup U\cup(M-U)\subseteq R$ has size
$2+2m-|U\cap(M-U)|\le2m$, forcing $|U\cap(M-U)|=2$ and equality. Thus
$R=M-R$, a unique $u\in U$ exceeds $M/2$, and $R=H\cup(u+H)$ with
$H=R\cap[0,M/2)$ of size $m$. Applying $r\mapsto M-r$ to $R=H\cup(u+H)$
yields $H=(M-u)-H$.
\end{proof}
\section{Orders congruent to six modulo eight}\label{sec:six}

\begin{proposition}\label{thm:six}
For $n\equiv6\pmod8$, a half-size cover exists precisely at $6,30,238$.
Every such cover is monochromatic and contains an attacking pair.
\end{proposition}
At $n\ge96$, Neuhaus's orthodoxy theorem supplies the structural part of
the proposition~\cite[Satz~4.25]{Neuhaus}. We give an independently
replayable proof at order 30 and treat the three orders immediately below
his cutoff before collecting the small cases.

\subsection{Half-size covers at order 30}\label{sec:thirty}

Every dominating set of $15$ queens on $Q_{30}$ is monochromatic, and
$i(Q_{30})=16$. Neuhaus reported a CPLEX computation showing that every
such set is orthodox \cite[pp.~61--62]{Neuhaus}, hence monochromatic.
We give independently checkable certificates for monochromaticity and the
independent lower bound by exhaustive frame enumeration and SAT refutation.
The matching independent upper bound is given in \cite[Proposition~21]{Weakley}.

On $\{0,\ldots,2k-1\}^2$, let $X,Y$ be the sets of empty columns and
rows of a dominating $k$-set, and let $T,S$ be the sets of occupied diagonal
labels $y-x,x+y$, respectively. The deficit tuple
$(d_R,d_C,d_T,d_S)$ records $k$ minus the number of occupied lines in each
family. Thus $|X|=k+d_C$ and $|Y|=k+d_R$. The frame is the rectangle
bounded by the extreme indices of $X$ and $Y$. Its spans are the differences
of its extreme coordinates.

\paragraph{Deficit exclusions.}
Howe et al.~\cite{Howe} use interpolation on the full board for an even-$k$
coordinate identity; here Lemma~\ref{hb:grid-bound} on $X\times Y$
immediately excludes five odd-$k$ deficit tuples. Suppose $k$ is odd.
\begin{itemize}
\item For $(0,2,0,0)$, $|X|=k+2$ and $|Y|=k$, so
$\lceil|X|/2\rceil+\lceil|Y|/2\rceil=k+2>k+1$, excluded by
Lemma~\ref{hb:grid-bound}; transposition excludes $(2,0,0,0)$.
\item For $(0,0,1,1)$, pairing the $k-1$ differences and $k-1$ sums gives
$g=k-1$ virtual points covering the $k\times k$ grid, violating
$\lceil k/2\rceil+\lceil k/2\rceil=k+1\le g+1$.
\item For $(0,1,0,0)$, $|X|=k+1$ (even) and $|Y|=k$ attain equality in
Lemma~\ref{hb:grid-bound} with $g=k$. Hence the $k+1$ empty columns and
the $k$ queen column occurrences share a common mean, contradicting
Lemma~\ref{hb:single-repeat-congruence}; transposition excludes
$(1,0,0,0)$.
\end{itemize}

\paragraph{The longer span.}
Suppose the column span $w=b-a$ exceeds the row span. Each diagonal meets
at most one target on the two extreme columns $a,b$. The $2(k+d_R)$
targets require distinct diagonals, and at most $2k-d_T-d_S$ are
available. Equality follows, with $d_R=d_T=d_S=0$, and each target
receives exactly one diagonal. Let $j$ be the number
of difference diagonals reaching column $a$. The counts of difference and
sum diagonals at $a$ are $j,k-j$, and those at $b$ are $k-j,j$.
Let $B$ be the sum of the queens' row indices. The two diagonal families
have total label sum $2B$, since every label occurs once. Each occupied
row also occurs once, so $B+\sum_{y\in Y}y=k(2k-1)$. Summing the labels
at the targets and substituting this row identity gives
\[
 2B=2\sum_{y\in Y}y+w(2j-k),\qquad
 w(2j-k)=4B-2k(2k-1).
\]
For odd $k$ this forces $w\equiv2\pmod4$. Transposing covers the case
of a longer row span.

\paragraph{Certificate replay.}
We set $k=15$. The even-board census of \cite{Davies74} enumerates the
four frame margins and four deficits, applies the perimeter, side and
corner-capacity bounds, and keeps one representative under the dihedral
symmetries. The routine \file{canonical_surviving_even} in
\file{code/frame/even_census.py} returns $2070$ tuples. Applying the five
odd-$k$ deficit exclusions and the span congruence leaves $366$.
For each tuple we use the even-board domination encoder
of \cite{Davies74}. Proposition~2.1 of that paper gives the corner-capacity
census bound, and its Section~2 gives the perimeter and side waste identities
and the reduction by board symmetry. On square frames the encoder also
enforces the colour-specific waste balances and square-profile bounds of
\cite[Section~5, Proposition~5.1]{Davies74}. Within each frame it retains
a lexicographically least row and column occupancy vector under the
symmetries fixing both the frame and its deficit tuple~\cite[Lemma~2.5]{Davies46}. Its variable $q_{xy}$ asserts that a queen occupies
$(x,y)$. We append, for $p=0,1$, the clause
\[
 \bigvee_{x+y\equiv p\ (\mathrm{mod}\ 2)} q_{xy}.
\]
Both colours must then occur. Board symmetries preserve this pair of
clauses. CaDiCaL refuted all $366$ formulas, and \file{drat-trim}
verified every proof.

For the independent check, all four deficits must be zero, since every
queen occupies a different line in each family. There are $625$ such
canonical tuples, of which $161$ satisfy the span restriction. The encoder
without the two colour clauses yields $161$ verified refutations.
Thus $i(Q_{30})>15$, using
the classical lower bound $\gamma(Q_{30})\ge15$. The replay script
\file{code/frame/check_q30_independent.py} regenerates and verifies the
independent check by default and the two-colour check with
\file{--bichromatic}.

Replay environments and formula digests are given in Appendix~\ref{app:verification}.

\subsection{The orders 78, 86 and 94}\label{sec:gaps}

We prove that none of these three orders admits a nonorthodox dominating
set of size $n/2$. Weakley excludes monochromatic half-size covers at all
three orders, and an orthodox half-size cover on an even board is necessarily
monochromatic, since its queens occupy just the prescribed rows and columns.
The independent upper bounds in \cite[Proposition~21]{Weakley} therefore give
\[
  \gamma(Q_{78})=i(Q_{78})=40,\qquad
  \gamma(Q_{86})=i(Q_{86})=44,\qquad
  \gamma(Q_{94})=i(Q_{94})=48 .
\]

Put $n=4z-2$ and $m=z-1$, so $z\in\{20,22,24\}$ and $m+z=n/2$.
Suppose there is a nonorthodox half-size cover. Call a row or column
\emph{empty} if it contains no queen. Every intersection of an empty row
and an empty column requires diagonal coverage by a queen of its own colour.
Write $t=y-x$ and $s=y+x$ for the two diagonal labels at $(x,y)$.

First we use the spacing alternative and a residue count to force two
reflected runs of empty lines on each distinguished axis. We then enumerate
the diagonal covers of their grid. Compatibility with the complementary
empty lines and the parity counts leave a single progression of minority
labels. That progression restricts the remaining empty rows and columns
to a finite list of frames. First moments and sums of squares exclude
every frame on the list.

\subsubsection{The residue grids and the spacing of the empty lines}

Neuhaus's Proposition~4.19 supplies a choice of row and column parities
whose extreme empty lines bound a square with lossless diagonal coverage.
Lemma~4.6(i),(iv) gives $z$ empty lines on each of these axes and $z-1$
queens of their grid's colour, as summarized at the start of
his Section~4.4~\cite{Neuhaus}. Each minority queen covers four
distinct boundary targets, and each boundary target is covered once.
In integer coordinates centred on this square, write $C,R$ for the two
sets of indices. They have the same parity and form the distinguished
grid $C\times R$. Its targets have the colour
of the $m$ minority queens. The other $z$ queens have the opposite colour.
Write $C',R'$ for the empty columns and rows of the complementary parities.
Each axis has at least $n/2$ empty lines in total, hence
$|C'|,|R'|\ge m$.

\begin{lemma}[Spacing alternative]\label{lem:spacing}
Let $n\in\{78,86,94\}$ and suppose a nonorthodox half-size cover has
distinguished grid $C\times R$ as above. At least one of the following holds.
\begin{enumerate}
\item\label{spacing:runs} For some integer $a\ge1$,
  $C=R=H_a:=\{\pm(a+2j):0\le j<z/2\}$.
\item\label{spacing:six} The minority queens occupy at least $m-2$ distinct
  labels divisible by six in each diagonal family. On each axis the
  distinguished indices avoid multiples of three, with exactly $z/2$ in
  each of the two remaining residue classes of their parity modulo six.
\end{enumerate}
\end{lemma}
\begin{proof}
The distinguished square has lossless coverage and $m=z-1$ is odd.
Neuhaus's Lemma~4.13 gives $C=R=-C$ with $0\notin C$.
His Lemmas~4.14, 4.15 and~4.17 apply for $n\ge74$. They give either
two reflected runs of length $z/2$ at spacing two or six, or alternating
gaps $2,4$ or $4,2$ \cite[pp.~85--86]{Neuhaus}.
At spacing two the disjoint runs have the same parity, so their intervals cannot overlap. Reflection interchanges the negative and positive runs, giving $H_a$. In the other three configurations
the two main diagonals have label zero, and the opening of the proof of
Lemma~4.18 gives the $m-2$ multiples of six in each family.
At spacing six, separated runs would have span at least $6(z-2)+2>n-1$. The runs therefore interlace, and disjoint interlaced runs of step six have different residues modulo six.
For alternating gaps each successive pair of gaps sums to six, so the
two residues again occur $z/2$ times each. In either case reflection
interchanges the residues, so neither is a multiple of three
\cite[proof of Lemma~4.18, p.~86]{Neuhaus}.
\end{proof}

Neuhaus excludes the modulo-six configurations for $n\ge96$ in
Lemma~4.18. For the three orders here we exclude
case~\ref{spacing:six} of Lemma~\ref{lem:spacing} by the following finite count.

At least $m-4$ minority queens have both diagonal labels divisible by six.
For each family at most two queens can lie outside the $m-2$ specified
labels. For a queen counted in both families, both coordinates are divisible
by three. Every column whose index is divisible by three must be occupied.
Otherwise it belongs to $C'$ and its intersections with $R'$ must receive
minority diagonal coverage. In this column the two families of labels
divisible by six meet a single row residue modulo six, since $x\equiv-x
\pmod 6$. This accounts for at most $\lceil n/6\rceil$ of these targets.
The other minority diagonals account for at most four more. The values of
$m-\lceil n/6\rceil$ are $6,6,7$, respectively, each exceeding four. The
same argument applies to rows.

Let $D_i,S_i$ be the numbers of occupied majority difference and sum
labels of residue $i\in\{1,3,5\}$ modulo six. A queen can contribute
two labels to $D_3+S_3$ only when both its coordinates are divisible by
three. The board has at most $\lceil n/3\rceil$ columns divisible by
three, and the number of queen occurrences beyond the first in occupied
columns is at most two by \cite[Proposition~4.1]{Neuhaus}. At least $m-4$
of the queens in these columns belong to the minority. Consequently
\begin{equation}\label{gap:cap}
  D_3+S_3\le z+\lceil n/3\rceil+2-(m-4)=\lceil n/3\rceil+7 .
\end{equation}

Translate both axes by three if necessary to make the distinguished
columns even. This preserves both diagonal residues modulo six.
There are $c=z/2$ distinguished columns in each of residues $2,4$.
Write $r_1,r_5$ for the numbers of empty odd rows of the indicated
residues. Then $r_1+r_5\ge m$ and $r_1,r_5\le\lceil n/6\rceil$.
The four target grids have the following available majority diagonal counts.
\[
\begin{array}{cc|cc|cc}
x\bmod6 & y\bmod6 & \text{columns} & \text{rows}
   & \text{differences} & \text{sums}\\ \hline
2&1&c&r_1&D_5&S_3\\
2&5&c&r_5&D_3&S_1\\
4&1&c&r_1&D_3&S_5\\
4&5&c&r_5&D_1&S_3
\end{array}
\]

By Section~\ref{hb:half-bound-mod16} and Lemma~\ref{hb:binomial-duality},
a grid with $c,r\ge2$ covered by $d$ difference and $s$ sum labels
satisfies $d+s\ge c+r-2$, and at equality requires
\begin{equation}\label{gap:coefficient}
  [u^{c-1}](1-u)^d(1+u)^s=0 .
\end{equation}

For each allowable $r_1,r_5$, enumerate all nonnegative triples
$(D_1,D_3,D_5)$ and $(S_1,S_3,S_5)$ of sum $z$ each. These sums suffice
because unused capacity can be filled with additional labels of residue
one or five without changing $D_3+S_3$ or losing coverage.
Retain a pair of triples exactly when each of the four grid counts passes
the perimeter and coefficient tests. The code
\file{code/frame/check_neuhaus_mod6_gaps.py} obtains
\[
\begin{array}{c|rrr}
n&78&86&94\\ \hline
\text{minimum retained }D_3+S_3&34&38&42\\
\text{upper bound in \eqref{gap:cap}}&33&36&39
\end{array}
\]
The lower bound exceeds the upper bound at each order, forcing
case~\ref{spacing:runs} of Lemma~\ref{lem:spacing}.

\subsubsection{The minority diagonal labels}

Return to coordinates centred on the distinguished square, so that
$C=R=H_a$ as in Lemma~\ref{lem:spacing}.
Put $h=a+z-2$. Both $-h$ and $h$ belong to each board axis, so
$2h\le n-1$ and every board coordinate has absolute value at most $n-1-h$.

For any target grid form a bipartite graph whose two vertex classes are
the difference and sum labels. Each target $(x,y)$ gives an edge
$(y-x,y+x)$. Occupied labels must meet every edge. We enumerate required
label sets by choosing a difference label $t$ on an uncovered edge.
One branch requires $t$. The other requires every sum label adjacent to
$t$. Discard a branch as soon as the required labels in either family
outnumber the available queens. Stop at a leaf when every edge is met.
Any actual cover contains the required labels along some path to a leaf,
by following the branch that requires $t$ exactly when the cover occupies
$t$. This assertion allows both repeated labels and labels in addition to
those required at the leaf.

Apply this recursion to $H_a\times H_a$ with budget $m$ in each family.
Over $1\le a\le z$ the resulting leaf counts are $48,53,58$ for
$n=78,86,94$, respectively. At every leaf the two required label sets
are identical and invariant under negation, consistent with
Lemma~\ref{lem:quarter-sharp-square} for $g=m$. Call this set $L$. It has
$m$ elements, so each minority queen occupies one of these labels in
each family and every label occurs exactly once in that family.

The complementary grid $C'\times R'$ also requires minority coverage.
Each of $C',R'$ has at least $z/2$ distinct absolute values, since it
contains at least $z-1$ signed indices and $z$ is even. A column radius
$u$ and row radius $v$ can occur together only if $|u-v|\in L$ or
$u+v\in L$, by the sign symmetry and the equality of the two label sets.
Call $L_0=\{2-z,4-z,\ldots,z-2\}$ the central candidate. For each $L\ne L_0$, the checker chooses $z/2$ distinct
column radii of parity opposite to $a$ from $[0,n-1-h]$. After each
choice it intersects the sets of possible row radii for the chosen
columns. A branch with fewer than $z/2$ row radii cannot extend.
At each order there is one central leaf per $a$. Only one other leaf
passes the radius test. It has $a=1$ and all its labels are divisible by
four. These assertions are checked in
\file{code/frame/check_compact_minority.py}.

At that exceptional leaf every minority queen has both coordinates even,
since $2x=s-t$ and $2y=s+t$. Each majority queen has one even
coordinate. Thus there are $2m+z$ even coordinate occurrences. On each
axis exactly $z$ of the $2z-1$ odd lines are empty, so at least $z-1$
queen coordinates are odd and at most $z$ are even. The two axes allow
at most $2z$ even occurrences, whereas $2m+z=3z-2>2z$.
This leaves $L=L_0$.

\subsubsection{The complementary empty lines and diagonal moments}

Every $x\in C'$ and $y\in R'$ now satisfies
$\bigl||x|-|y|\bigr|\le z-2$. On each axis the complementary radii
have the same parity and there are at least $z/2$ of them, so their span
is at least $z-2$. Write $u_-,u_+$ and $v_-,v_+$ for the column and row
radius endpoints. Adding $u_+-v_-\le z-2$ and $v_+-u_-\le z-2$
shows that both spans are exactly $z-2$, and equality in each inequality
gives $u_-=v_-$. Thus $C'$ and $R'$ are both contained in $H_b$ for the
same $b\ge0$ opposite in parity to $a$. If $b>0$, $H_b$ has $z$ positions,
so at most one position per axis is omitted. The surviving signed span is
at least $2(b+z-2)-2$ and at most $n-1$. If $b=0$, $H_b$ has just $z-1$
positions and all must be present on both axes.

Enumerate $a,b$ within these bounds, including every allowed choice
of no omission or one omission from each complementary set.
Transposing the board exchanges the two omissions, so it suffices to
enumerate unordered pairs, with a common sentinel denoting no omission.
For each resulting frame, use the same vertex-cover recursion on
\[
   (H_a\times R')\cup(C'\times H_a)
\]
with budget $z$ per family. These are precisely the targets requiring
majority diagonal coverage. Let $T,S$ be the required label sets at a
leaf.

The frame specifies the complete empty set $E$ separately on each axis.
The possible board intervals $[j,j+n-1]$ on that axis have
$\max E-n+1\le j\le\min E$. For each interval its complement of $E$
contains either $n/2$ or $n/2-1$ occupied lines. In the first case each
occurs once among the queen coordinates. In the second case enumerate
every occupied line as the repeated line. Combine the two axes
independently. This includes every possible pair of coordinate
multisets, even when the same queen supplies repeats on both axes.

For each such pair let $X_1,Y_1$ be the sums of the column and row
coordinates and $X_2,Y_2$ their sums of squares. With diagonal occurrences
counted with multiplicity over all queens,
\begin{equation}\label{gap:moments}
  \sum t=Y_1-X_1,\qquad \sum s=Y_1+X_1,\qquad
  \sum t^2+\sum s^2=2(X_2+Y_2).
\end{equation}
Subtract one copy of $L_0$ in each minority family and one copy of every
label in $T,S$ in the respective majority families. The residual counts
are $z-|T|$ and $z-|S|$. The remaining labels are odd, may repeat and
have absolute value at most $2(n-1-h)$. If more than two occurrences
remain across the two families, the verifier tries each odd label in this range for one
occurrence and subtracts its contributions. A single occurrence in a
family is determined by its residual sum. For two remaining occurrences
in the same family, with residual sum $p$ and joint residual square sum $q$, their
squared difference is $2q-p^2$. An integer square root therefore gives
both labels up to exchange, and the verifier checks their parity and
range. This tests every possible completion of \eqref{gap:moments}.

The integer enumeration in \file{code/frame/check_compact_even_frames.cpp}
gives the following counts. A leaf is counted for its own frame and
branch, before testing board intervals and moments.
\[
\begin{array}{r|rrr}
 n & \text{frames up to transposition} & \text{majority leaves}
     & \text{leaves admitting the moments}\\ \hline
 78 & 48{,}520 & 19{,}892 &0\\
 86 & 69{,}839 & 25{,}974 &0\\
 94 & 97{,}512 & 33{,}184 &0
\end{array}
\]
Every hypothetical nonorthodox cover would reach a leaf admitting the
moments. The last column completes the exclusion at all three orders.

\subsection{Completion of the progression}\label{sec:completion}
\begin{proof}[Proof of Proposition~\ref{thm:six}]
Let $n\equiv6\pmod8$. For $n\ge96$, Satz~4.25 of Neuhaus
\cite{Neuhaus} forces a half-size cover to be orthodox. At equality it is
therefore monochromatic, and Theorem~\ref{thm:mono} leaves only $n=238$.
For $n<96$ the three largest orders are excluded in Section~\ref{sec:gaps}.
For clarity, the established values in the remaining range are
\[
\begin{array}{c|rrrrrrrrr}
 n &6&14&22&30&38&46&54&62&70\\ \hline
 \gamma(Q_n)&3&8&12&15&20&24&28&32&36
\end{array}
\]
The placement at 30 was already recorded in \cite{OW,Neuhaus}. Weakley gives
explicit coordinates and the small values in \cite[Proposition~21]{Weakley}. For 38 see Neuhaus's computation~\cite[Section~2.4, pp.~16--17]{Neuhaus} and the checked refutations of \cite{Hint}. For 46
see \cite{Davies46}, for 54 and 62 see \cite{Chan}, and for 70 see
\cite{Dubiel,Davies74}. This proves the asserted equivalence.

It remains to characterize the covers at the three equality orders.
The small-board enumeration reported in \cite[discussion preceding
Conjecture~4]{Weakley} gives monochromaticity at 6. Section~\ref{sec:thirty}
does so at 30, and Neuhaus gives it at 238. Since Weakley's Proposition~19
permits independent monochromatic half-size covers only at 2 and 10,
every half-size cover at these three orders contains an attacking pair,
so $i(Q_n)>n/2$ at each of them. At every other order in this progression,
$i(Q_n)\ge\gamma(Q_n)>n/2$.
\end{proof}

\section{Boards of order 2 modulo 8}\label{sec:odd-body}\label{sec:odd-half}\label{hb:odd-body}

Write $n=4m+2$ and $k=2m+1$. In this section $m$ is even. We prove
that a set of $k$ queens of both colours cannot dominate $Q_n$.
The three arithmetic obstructions arise successively. Coordinate means force
$4\mid m$. At $m\equiv4\pmod8$, the empty coordinate sums on the two
axes disagree modulo four, although the diagonal moments require them to
agree. Finally, when $8\mid m$, reflection gives two nested square grids.
The same diagonal labels on these squares must satisfy incompatible
square-sum bounds. At order 2 a single queen has just one colour. At order 18 the
small-board search reported immediately before Weakley's Conjecture~4
gives monochromaticity~\cite{Weakley}. At the sole remaining order below
the thresholds used here, $\gamma(Q_{34})=18$~\cite{Hint} (also \cite[Theorem~1.4]{Davies46}),
so no half-size cover exists. In particular the proof below covers
$n=66$ ($m=16$) and, together with Weakley's profile equation~\eqref{eq:weakley}
and upper bound~\cite[Proposition~21]{Weakley}, gives $\gamma(Q_{66})=34$ without the earlier
order-specific SAT search. The residue step uses the fixed enumeration in
Appendix~\ref{hb:odd-half-quarters}.

\subsection{The two possible parity profiles}\label{odd:profiles}
For this first count put $h=m/2$, so $k=4h+1$, and label each board axis from $0$ to $2k-1$. Suppose $k$ queens of both colours dominate the board. Let $C_0,C_1$ be the two parity classes of empty columns, and $R_0,R_1$ those of empty rows. Each axis has at least $k$ empty lines.

All four sets are nonempty. For example, if all empty columns have one parity, they consist of all $k$ columns of that parity, and all queens occupy the other parity. Both row parities must then have an empty row, since otherwise all queens have the same row parity too. On each of two empty rows of opposite parity, the $k$ empty-column targets require at least $\lceil k/2\rceil$ queens of their own colour. The two rows require opposite colours, so this exceeds $k$ queens. Transposition handles the row case.

Write $c_i=|C_i|$, $r_j=|R_j|$, $a_i=\lceil c_i/2\rceil$, and $b_j=\lceil r_j/2\rceil$. The grid $C_i\times R_j$ needs diagonal coverage entirely from queens of its colour. Label the parity classes so the less numerous colour covers the two grids with $i\ne j$. If $g$ is its size, the grid bound gives

\[4h+2\le a_0+a_1+b_0+b_1\le 2(g+1).\]

The lower bound holds because $a_0+a_1$ and $b_0+b_1$ are each at least $\lceil k/2\rceil=2h+1$. Since $g\le2h$, all inequalities are equalities. The colours have $2h$ and $2h+1$ queens. In particular

\[a_0+a_1=b_0+b_1=a_0+b_1=a_1+b_0=2h+1.\]

Thus $a_i=b_i$. The majority grids give $2a_i\le2h+2$. After interchanging both sets of labels, write $H$ for the index with $a_H=b_H=h+1$, and $L$ for the index with $a_L=b_L=h$. Equality in the grid bound holds on $C_H\times R_H$ and on both minority grids.

On each axis, the two numbers of empty lines, in the order $(H,L)$, must therefore be one of

\[ (2h+1,2h),\qquad (2h+2,2h-1),\qquad (2h+2,2h). \]

The fourth combination would have only $4h$ empty lines.

\paragraph{Coordinate sums.}

Suppose first that an axis has the third profile, say the column axis. The grid lemma applied to $C_H\times R_H$ and $C_H\times R_L$ shows that both queen colours have the same mean column coordinate $t$, the mean of $C_H$. The grid $C_L\times R_H$ gives the same mean for $C_L$. There are $k+1$ empty columns and $k-1$ occupied columns, with one column repeated, contradicting Lemma~\ref{hb:single-repeat-congruence}. Transposition excludes the third profile on the row axis as well.

Each axis now has exactly $k$ empty lines, so no occupied row or column repeats. Let $p$ count minority queens whose column has the parity of $C_H$ and whose row has the parity of $R_L$. Let $q$ count the other minority queens, whose column and row have the parities of $C_L$ and $R_H$. Then $p+q=2h$. The number of queens in the high column parity minus the number in the high row parity equals $p-q$, since the majority queens contribute equally to these counts. It also equals $(k-c_H)-(k-r_H)=r_H-c_H$. This difference is even and has absolute value at most one, so it is zero. Hence $p=q=h$. In particular exactly $h$ minority queens have odd column coordinates.

The sum of the minority column coordinates is even in either remaining column profile. In the first, $|C_L|=2h$, and equality on $C_L\times R_H$ makes this sum equal to $\sum_{x\in C_L}x$. That sum is even because its $2h$ terms all have the same parity. In the second profile, $|C_H|=2h+2$, and equality on both grids using $C_H$ gives both colours a common integer mean as above. The minority sum is $2h$ times that integer. Since precisely $h$ terms of the minority sum are odd, $h$ must be even. This excludes $n\equiv10\pmod{16}$.

\subsection{A restriction on the two axes}\label{hb:odd-case-ledger}

We are left with $4\mid m$. By the parity count the two axes have the same
profile. The profile with $m+2$ high lines is excluded in
Appendix~\ref{hb:odd-half-frames:the-cross-grids}. The larger square is
covered without loss on its perimeter, and reflection would place two
empty rows at distance at least $2k$ in a grid with only $2m$ minority
diagonal occurrences. Hence each axis has $m+1$ high and $m$ low lines.
Reflect each axis if necessary to make the high lines even. Write $C_H,C_L$
for the high and low empty columns, and $R_H,R_L$ for their row counterparts.

Let $E_i$ be the sum of all empty indices on axis $i$ in board coordinates
and $W=k(2k-1)$ the sum of all board indices on one axis. Translate each
axis to its minority queen mean. The low coordinates then sum to zero, by
Lemma~\ref{hb:grid-bound}. Denote the sum of the translated high coordinates
by $h_i$, the sum of the translated majority queen coordinates by $a_i$,
and put $d_i=a_i-h_i$. Since each occupied line holds one queen,
$d_i=W-2E_i$. Applying~\eqref{hb:moment-equation} on the two cross grids,
the high square, the low square and the full empty grid gives
\[
        |h_x|=|h_y|,\qquad |d_x|=|d_y|\qquad (m\ge8).
\]
The quadratic identities first give $d_x^2-h_x^2=d_y^2-h_y^2$.
If $|h_x|\ne|h_y|$, the fourth moments force one axis to share the
coordinate mean of the two colours. Reflection in that axis extends the
empty grid by one column. Its boundary forces $|h_x|=k$ on the shared
axis and $|h_y|\ge3k$ on the other. The fifth-moment identity and the
board square sum then give a quadratic with negative discriminant.
Appendix~\ref{hb:odd-half-frames} gives these identities and their derivation.

For $n=16l+2$, $l\ge2$, write $h=m/2$ and let $c_j,r_j,d_j,s_j$ count
the empty columns, empty rows, difference occurrences and sum occurrences
in residue $j$ modulo four. In every odd residue all four counts are $h$.
For odd $l$ the two high classes of size $h+1$ lie in opposite residues
on the two axes. For even $l$ they lie in the same residue.
These conclusions follow from the sixteen residue grids and their coordinate
margins by a fixed calculation in Appendix~\ref{hb:odd-half-quarters}.

When $l$ is odd, the two low coordinate sums are both $0\pmod4$ and the two
high sums differ by $2\pmod4$. Thus $E_x-E_y\equiv2\pmod4$. The odd
integers $d_x,d_y$ agree modulo four and differ modulo eight, so they can
be neither equal nor negatives of one another. This contradicts
$|d_x|=|d_y|$ and excludes $n\equiv18\pmod{32}$.

It remains to take $n\equiv2\pmod{32}$ with $m\ge16$. Here $d_x,d_y$
have the same odd residue modulo four, so $d_x=d_y$ and $E_x=E_y$.
If $h_x=h_y$, comparison of the grids with their transposes identifies
the two empty axes in board coordinates. Both colours' difference
multisets are symmetric. If $h_x=-h_y\ne0$, comparison with the
transposed and negated grids gives
\[
 R_H=2k-2-C_H,\qquad R_L=2k-2-C_L,\qquad E_x=k(k-1).
\]
The minority sums form a multiset symmetric about $2k-2$ in board
coordinates. For the details of the two comparisons see
Appendices~\ref{hb:odd-half-frames:identical-row-and-column-sets-in-the-equal-sum-case}
and~\ref{hb:odd-half-frames:opposite-centred-high-sums}.

\subsection{Two nested squares at \texorpdfstring{$n\equiv2\pmod{32}$}{n = 2 mod 32}}\label{hb:remaining-odd-half}

For a board column $c$ and row $r$, put
\[
 r^*=\begin{cases}
 r & \text{if the empty axes agree},\\
 2k-2-r & \text{in the reflected alternative}.
 \end{cases}
\]
The empty $c$ and $r^*$ coordinates form the same set $X_0$.
The minority difference multiset is invariant under negation. Each odd
residue modulo four in each slope still has $h=m/2$ occurrences, since
the temporary row reflection interchanges and relabels the two diagonal families.
Let $t$ be the mean of the low coordinates of $X_0$. Use $x=c-t$ and
$y=r^*-t$, and write $X=X_0-t=H\cup L$, with $H,L$ the translated
high and low classes. Comparing the two originally odd row classes
against the originally even column classes proves
$L=-L$, and gives one common symmetric multiset for the two minority
diagonal families. The comparison starts with equality of the two label
variances, then lifts through all power sums
(Appendix~\ref{hb:remaining-odd-half:symmetry-of-the-low-coordinates}).
The reflection in $t$ pairs odd raw board indices, so $t$ is integral.

\paragraph{The physical centre.}\label{hb:remaining-odd-half:the-centre-of-the-full-square}

The common symmetric minority diagonals cover $(H\cup(-H))\times L$. The perimeter bound gives $|H\cup(-H)|\le m+2$. If the hull has size $m+2$, its grid with $L$ requires all $2m$ minority lines, so the labels are distinct within each family. The \HBref{hb:concentric-axes:the-two-possible-spacings}{spacing and interval argument} then excludes this hull. Hence $H=-H$, and its odd cardinality implies $0\in H$. Since the high board indices were even, $t$ is even. The centred low coordinates are odd. At $x=0$, the $m$ low rows force all members of $L$ into the common minority label set of size $m$. Thus each minority family uses precisely $L$, once per label.

In the reflected alternative, $X_0$ has mean $k-1$ by the axis reduction. Since $X=X_0-t$ is symmetric about zero, $t=k-1$. Undoing the transformation leaves the physical empty rows and columns identical, both symmetric about $k-1$. The physical minority families in these centred axes are still $L$, since undoing the reflection interchanges the two symmetric label sets.

In the alternative in which the original rows and columns were identical, we obtain the same centre as follows. In coordinates about $t$, the physical difference multiset is symmetric. On the full symmetric empty square both zero diagonal labels are necessary, since otherwise the $k$ targets on that main diagonal would require $k$ distinct lines of one colour. Keep only the distinct sum labels paired with their negatives, including zero. The square is still covered, by central reflection and symmetry of the differences. At most $k-2$ sum labels remain, since their cardinality is odd and all $k$ physical sums total $2k(2k-1-2t)\ne0$. The perimeter requires $2k-2$ lines, so exactly $k-2$ remain and all $k$ differences are distinct. If $e=2k-1-2t$, the two dropped sum occurrences have mean $ke$ and lie in $[e-(2k-1),e+(2k-1)]$. Consequently $|e|=1$ since $e$ is odd and $k>2$. Since $t$ is even and $k$ odd, $t=k-1$.

\paragraph{The two square sums.}\label{hb:remaining-odd-half:two-square-sum-identities}

In both cases we now use the physical column and row, measured from $k-1$,
for every coordinate and diagonal label. The board axes are $[1-k,k]$,
and both empty coordinate sets are $X=H\cup L=-X$. On this symmetric square retain only distinct paired labels in both families. The targets with labels $(d,s),(d,-s),(-d,s),(-d,-s)$ all occur. Both families retain zero. The sum family loses at least two occurrences since its total is $2k$, and neither family has more than $k$ occurrences. The perimeter then forces exactly $k$ distinct paired differences and $k-2$ distinct paired sums. In particular all the odd labels $L$ are retained. Remove one occurrence of each retained sum. The two remaining occurrences $u,v$ are even, since the minority uses every odd label of $L$ exactly once. They total $2k$ and each is at most $2k$, so both are nonnegative and
\[U=u^2+v^2\le4k^2.\]

Write $H_2,L_2$ for the square sums of the corresponding coordinate sets. Write $P,Q$ for the square sums of the retained \emph{even} sums and the even differences, respectively. On the full square there are $k-2,k$ retained labels. On $H\times H$ there are $m-1,m+1$ even labels. All these label sets sum to zero. Apply Lemma~\ref{lem:shifted-axes} to the two squares, reflecting one axis to place the smaller label family in the difference role. It gives
\[
 Q+L_2=\frac4{k+1}(H_2+L_2)+\frac{k}{k-2}(P+L_2),\qquad
 Q=\frac4{m+2}H_2+\frac{m+1}{m-1}P.
\]
The two orthogonal coordinate lists of the queens are both the complement of $X$ in the board axis. Put $B_2=k(2k^2+1)/3$, the square sum of that axis. The board identity gives $P+Q+2L_2+U=4(B_2-H_2-L_2)$. Eliminating $P,Q$ yields
\begin{equation}\label{eq:odd-two-squares}
U=4B_2-\frac{6(3m+2)}{(m+1)(m+2)}H_2
         -\frac{6(2m+1)}{m+1}L_2.
\end{equation}

The full perimeter is covered exactly once. Its maximum radius $a$ cannot belong to $L$, because at $(0,a)$ both retained minority diagonals would cover that boundary point. Thus $a$ is even, $a\le k-1=2m$ and $a>\max L$. For every positive $l\in L$, the target $(a,l)$ forces $a-l\in L$, since its other absolute label $a+l$ is too large. Thus the $m/2$ positive odd members of $L$ form complementary pairs about $a/2$. Their even cardinality excludes a fixed point. In each pair $(r,a-r)$ take $r<a/2$. The largest square sum is bounded by replacing $a$ by $2m$ and taking the $m/4$ smallest possible odd integers $r$, since $r^2+(2m-r)^2$ decreases on $[0,m]$. Similarly the $m/2$ positive high coordinates are distinct even integers at most $2m$. Consequently
\[
\begin{aligned}
 L_2&\le2\sum_{j=0}^{m/4-1}\big((2j+1)^2+(2m-2j-1)^2\big)
     =\frac{m(19m^2-4)}{12},\\
 H_2&\le2\sum_{j=0}^{m/2-1}(2m-2j)^2=\frac{m(m+1)(7m+2)}3 .
\end{aligned}
\]
Inserting these bounds into \eqref{eq:odd-two-squares} gives
\[
U-4k^2\ge
\frac{m(14m^4-57m^3-22m^2+12m+8)}{6(m+1)(m+2)}>0.
\]
For the present $m\ge16$, $m(14m-57)>22$ makes the numerator positive.
This contradicts $U\le4k^2$, completing the proof for all boards of order
$2$ modulo $8$.
\section{Colour balance and boards of order four times an odd number}
\label{sec:quarters-body}

Write $n=4m$ and suppose that $2m$ queens of both colours dominate.
For each axis, its \emph{parity profile} lists the numbers of even and
odd empty lines, in either order. We first determine the queen counts
of each colour. The two possible parities of $m$ then lead to
different empty-line profiles.

\begin{lemma}\label{lem:quarter-count}
There are $m$ queens of each colour.
\end{lemma}
\begin{proof}
The grid bound restricts an unequal split to $2h$ and $2h+2$, with
$m=2h+1$, $h$ even. The minority queens would have to cover two
rectangles of empty coordinates, of sizes $(2h+2)\times 2h$ and
$2h\times(2h+2)$. Each boundary has $8h$ cells and the minority
has only $4h$ diagonal occurrences. Consequently every one of its
lines meets both boundaries twice. Pairing those hits forces the
positive diagonal magnitudes, about the two bounding midpoints, to be
\[
                  \delta,\,3\delta,\,\ldots,\,(2h-1)\delta.
\]
If the two larger radii are equal, the empty axes coincide. Deleting
a corner queen then gives a cover of $Q_{4m-1}$ with $2m-1$ queens,
contrary to Weakley's odd-board classification for $4m>12$.
For unequal radii, the board parity and width leave two spacings. At unit spacing the
main-diagonal targets on common empty indices require symmetric label
pairs whose sums contradict the queen coordinate sums. At spacing three the
majority would need at least $4h-4$ diagonal labels divisible by
three, whereas its occupied columns allow at most
$2+\lceil(8h+4)/3\rceil$. The small orders and the perimeter and
spacing arguments are proved in Appendix~\ref{hb:unequal-colours}.
\end{proof}

\begin{theorem}\label{thm:odd-quarter}
If $m>1$ is odd, every dominating set of $2m$ queens on $Q_{4m}$ is
monochromatic.
\end{theorem}
\begin{proof}
Assume a bichromatic cover exists. On an empty parity grid each axis
has at most $m+1$ coordinates by the grid bound. The parity of the
number of queens on odd rows and columns, together with the mean
identity at equality, now fixes the profiles up to transposition.
They are $(m,m)$ on the rows and $(m+1,m-1+e)$ on the columns,
where $0\le e\le2$ counts additional occupied column occurrences.
All $2m$ occupied rows are distinct, as are the labels in each
diagonal family. The larger column class and both queen colours have
one integral mean column $t$. The occupied rows have mean $(4m-1)/2$;
the two empty row classes have equal variances. These assertions
follow from the two interpolation identities in
Appendix~\ref{hb:balanced-colours}.

Take $t$ as column origin and reflect the empty columns across it.
On the grids with $m+1$ columns, reflection preserves diagonal
coverage because the two diagonal label sets of the relevant colour
coincide in these coordinates. The bound on the resulting grid
permits at most $2m+2$ empty or reflected columns. The argument now
splits according to $m$ modulo four.

For $m\equiv3\pmod4$, reduction modulo four gives a square of even
side $g+1$ covered by $g$ differences and $g$ sums, where $g$ is
odd. The sharp-square lemma identifies the two axes in coordinates
centred at their means and makes them centrally symmetric. Applying
it to the residue grids gives reflection of all the empty rows about
the board midpoint. The completed rectangular grid then has
$2m+2$ columns and $2m$ rows. Each of the $4m$ diagonal occurrences
hits its boundary twice. On its two extreme sides the successive
positive labels differ by twice the smallest positive label. Distinctness of the occupied rows bounds the label spacing and forces the full label set to be the $2m$ consecutive
half-integers from $-m+1/2$ to $m-1/2$. Each occupied row lies
between these endpoints, and the $2m$ rows are distinct. Thus the
occupied rows and both label families have the same square sum.
Summing $(y-x)^2+(y+x)^2=2(x^2+y^2)$ over the queens gives
$\sum x^2=0$, contrary to their occupied column count. The square
and rectangle arguments, including the small case $m=3$, appear in
Appendices~\ref{hb:sharp-squares} and~\ref{hb:wide-frames}.

For $1<m<17$ with $m\equiv1\pmod4$, the board orders are
$n=20,36,52$. Their domination numbers are $11$~\cite[Proposition~21]{Weakley},
$19$~\cite{Hint,Davies46}, and $27$~\cite{Chan}, respectively. We may therefore assume
$m\ge17$. In particular this includes order $68$ ($m=17$), where the bichromatic exclusion below,
the monochromatic exclusion of Theorem~\ref{thm:mono}, and Weakley's upper
bound~\cite[Proposition~21]{Weakley} give $\gamma(Q_{68})=35$. The completed grid again has $2m+2$ columns. Let $A>a$
be the outer radii of its two column parities. The extreme-side matches and the two row-parity classes force the full
row span to be $A+a$ and each row-class span to be strictly less than $2a$. In the
remaining case translate the lowest empty row to zero. Write $T$ for
the signed centres of the regular row pairs measured from the frame
midpoint $D/2$, where $D=A+a$. The common labels and the empty rows in
the translated coordinates are
\[
 \begin{aligned}
 R&=\{0,D\}\cup(T+a)\cup(T+A),\\
 L&=\{a,A\}\cup T\cup(T+D),
 \end{aligned}
\]
where the $m-1$ members of $T$ have distinct nonzero magnitudes
below $a$. The second-moment identities give
$m\mid(A-a)^2$ with $0<A-a<m$. This is impossible for squarefree $m$, in particular for $m=17$. Otherwise choose a prime $p$ for which
$v_p(A-a)<v_p(m)$. The grids in residues modulo $p$ force a
progression in each nonzero residue and hence
$A+a=3m$, $A-a=p$, $m=p^2$. The two available diagonal residues
modulo $3p$ are incompatible with the two row residues at this
last possibility. Appendix~\ref{hb:odd-quarter-frames} gives the
span alternatives and this residue argument.
\end{proof}

\begin{lemma}\label{lem:even-quarter-profile}
If $m$ is even, each parity has $m$ empty rows and $m$ empty
columns. Every occupied row and column holds one queen. Each of the
four combinations of row and column parity contains $m/2$ queens.
\end{lemma}
\begin{proof}
If a column parity class has more than $m$ members, each row parity
class has at most $m$ by the grid bound. Since at least $2m$ rows are
empty, both row counts equal $m$. The same bound gives at most
$m+2$ columns in the larger class. A class of size $m+2$ forces a
reflected rectangle whose two outer column radii determine its
boundary hits. The signed choices of those hits satisfy five
arithmetic alternatives, all excluded in
Appendix~\ref{hb:eight-unequal}. For a class of size $m+1$, the
other column count is $m-1$, $m$ or $m+1$. The first violates the
parity of the sum of the column indices of the queens. The last
gives a reflected rectangle centred at the board midpoint. The
middle case gives a single repeated column, where third-moment
identities recover the column or row reflection. The same appendix
excludes these last two cases. Transposition completes the empty-row
count. The $m$ occupied lines in each parity, together with the
$m$ queens of each colour, give the four equal cell counts.
\end{proof}
\section{Boards of order divisible by eight}
\label{sec:all-eight}\label{hb:weakley-conjecture-4}

\begin{theorem}\label{thm:all-eight}
If $8\mid n$, then $\gamma(Q_n)\ge n/2+1$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:mono} excludes a monochromatic half-size cover.
The values at $n=8,16$ are $5,9$, respectively
\cite[Proposition~21]{Weakley}. Write $n=4m=8h$, with $h\ge3$,
and suppose that $2m$ queens of both colours dominate.
By Lemma~\ref{lem:even-quarter-profile}, each axis has $m$ empty lines
of each parity, and every occupied row and every occupied column
contains exactly one queen. Each of the four coordinate parity classes
contains $h$ queens, so each colour has $m$. The four grids formed by empty columns and empty rows
are therefore $m\times m$. The diagonal labels of each colour
cover two of them.

Take the board midpoint as origin. Let $a$ be the sum of the empty even
columns less the sum of the empty odd columns, and define $b$ similarly
for rows. An equality of parity means on either axis already leads to
a contradiction. If exactly one of $a,b$ is zero, Appendix~\ref{hb:eight-balanced:equal-parity-means-on-exactly-one-axis}
shows that reflection about the board midpoint would preserve a class of a single parity.
If both vanish, Appendix~\ref{hb:even-square-variance:equal-parity-class-means-on-both-axes}
shows that one queen colour shares both empty-axis means and the other differs on
both axes. The centred-colour lemma in Appendix~\ref{hb:centred-even-square:the-colour-sharing-both-coordinate-means}
then forces a corner queen whose deletion would attain the lower bound on $Q_{4m-1}$.

We can thus assume $ab\ne0$. Translate each axis to its overall empty
mean and scale both by $2/a$. Write $X_i,Y_i$ for the empty columns
and rows of original index parity $i$. The sums of $X_0,X_1$ are
$1,-1$, and those of $Y_0,Y_1$ are $t,-t$, where $t=b/a$.
The even-colour queens cover $X_i\times Y_i$ diagonally, and the
odd-colour queens cover $X_i\times Y_{1-i}$. By the mixed moment identity
their respective pairs of column and row sums have the form
\[
 (u,-tu),\qquad (v,tv).
\]
The weight-three interpolation identities on the four parity grids give
\[
 (t^2-1)(u-v)(u+v)=0
\]
(Appendix~\ref{hb:eight-means}). Call a colour \emph{matched} if its
parameter $u$ or $v$ is $1$ or $-1$. This means that its queen-column
mean equals the mean of an empty column parity class. In physical
coordinates the sum of a queen colour's columns has parity $h$, while
each empty parity set has even sum. A matched colour therefore requires
even $h$.

\emph{Neither colour is matched.}
On each grid the queen means differ from the grid means on both axes.
The variance identity of Appendix~\ref{hb:even-square-variance} therefore equates
the row and column variances there. All four variances agree. By Lemma~\ref{lem:midpoint-reflection}
the full empty means and both queen-colour means lie at the board midpoint.
For the rest of this case restore unit board spacing and use $(n-1)/2$
as the origin on each axis. Coordinates are half-integers, and column and
row parities refer to the original board indices.
The lemma identifies opposite empty parity classes by negation, so the full
empty sets $X,Y$ are symmetric. It also identifies each colour's difference
multiset with the other's sum multiset, all symmetric under negation.
Each slope therefore has the same symmetric multiset, with $m$ labels
of each parity, counted with multiplicity. Since $ab\ne0$, the two opposite
class means on each axis are nonzero. The rectangle lemma in
Appendix~\ref{hb:eight-symmetric-rectangle} now gives $X=Y$.
On this square the difference zero is required, since otherwise the
$2m$ targets $(x,x)$ would need $2m$ sums of one colour.
Symmetry gives even multiplicity at zero, and the perimeter requires
$4m-2$ distinct lines. Thus the two copies of zero are the only
repetition in either slope. On a square formed from a single empty
parity set there are now $m-1$ distinct even differences and $m$
distinct odd sums. Appendix~\ref{hb:odd-eighth-orders:excluding-equal-spans} proves that the
labels so obtained form an arithmetic progression which permits fewer
than $2m$ occupied rows.

\emph{Both colours are matched.}
Transposition sends $(t,u,v)$ to $(1/t,-u,v)$ after renormalizing
the column parity sums. We can arrange $v=-u=\pm1$. The colours'
column means now agree with the respective empty column parity means,
and both colours have the same row mean as one empty row parity.
The two column centres average to the board midpoint, since the empty
and occupied columns partition the board axis and have the same
overall mean. The other empty row parity has a different mean since
$b\ne0$. Appendix~\ref{hb:centred-even-square:complementary-matched-axes} excludes this arrangement.

\emph{Exactly one colour is matched.}
Here $u^2\ne v^2$, so $t=\pm1$. Reflecting the ordinate changes
the sign of $t$ while the parity sets retain their names. Interchanging
the row parity names exchanges the colour parameters and changes the
sign of $t$. Interchanging both pairs of parity names and reversing
the sign of the common scale negates $u,v$. Hence we may take $t=u=1$.
The reflection in Appendix~\ref{hb:aligned-anti-reflection} identifies the empty axes,
in translated coordinates, as $K\cup F$ and $K\cup(-F)$, with
$K=-K$ and $F$ of nonzero mean. Completing $F$ to $F\cup(-F)$ adds
one or two coordinates. In the first case $F$ is an arithmetic
progression too long for the board. In the second a cubic identity
forces the exceptional index to be the last index in the progression.
The occupied-column count then contradicts the integrality of the
two physical centres (Appendix~\ref{hb:aligned-frame}).
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:weakley}
and~\ref{thm:classification}]
The four cases in the introduction exhaust the even orders. Each excludes a
bichromatic half-size cover for $n>4$, proving Theorem~\ref{thm:weakley}.
Theorem~\ref{thm:mono} gives the equality orders for these boards.
A single queen dominates $Q_2$ and two suffice on $Q_4$.
\end{proof}

\section{Consequences for the domination sequence}\label{sec:sequence}

Write $a(n)=\gamma(Q_n)$, the sequence
\href{https://oeis.org/A075458}{A075458}. Throughout this section $(x,y)$ denotes the column followed by the row.

\paragraph{Independent placements through 240.}
Weakley's Proposition~21 supplies the independent upper bounds through $120$~\cite{Weakley}.
For the $60$ even orders from $122$ to $240$, Table~\ref{tab:sequence-independent}
supplies nine placements, $D_{120}$ supplies one at $238$, and the repository
supplies the other $50$. Each uses $n/2+1$ queens. Theorem~\ref{thm:weakley}
and Weakley's Proposition~19 give the matching independent lower bound outside
$\{2,10\}$, with $i(Q_4)=3$ handled separately. Outside the nine ordinary
equality orders, Theorem~\ref{thm:classification} and $a(n)\le i(Q_n)$ now
give $a(n)=n/2+1$ as well. These are the first two assertions of
Corollary~\ref{cor:finite}.

Table~\ref{tab:sequence-independent} gives nine orders at which
$i(Q_n)=a(n)=n/2+1$. Start with the indicated independent placement in
Neuhaus's Appendix~B or Kong's Appendix~B~\cite{Neuhaus,Kong} and make
the deletions and additions in its row of the table.
The columns and rows of the resulting board both range over the
integer interval $I$. The coordinates are centred on the original odd
board. To use Neuhaus's
\href{https://github.com/stefanneuhaus/queens-domination-solutions/tree/d0773ff20979af17d78cc2180bf219f96196f278/phd_thesis_appendix}{coordinate files},
read each zero-based pair $(u,v)$ as $(x,y)=(v-h,u-h)$, where
$h=(m-1)/2$ for the original board $Q_m$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rllll@{}}
\toprule
$n$ & Source board (placement) & $I$ & Remove & Add\\
\midrule
140 & $Q_{141}$ (12) & $[-69,70]$ & $(-70,-70)$ & $(-69,-69)$\\
144 & $Q_{145}$ (14) & $[-71,72]$ & --- & ---\\
146 & $Q_{145}$ (14) & $[-72,73]$ & $(2,2)$ & $(73,73),(72,-68)$\\
160 & $Q_{161}$ (18) & $[-79,80]$ & --- & ---\\
162 & $Q_{161}$ (18) & $[-80,81]$ & $(14,14)$ & $(81,81),(80,-52)$\\
176 & $Q_{177}$ (23) & $[-87,88]$ & --- & ---\\
178 & $Q_{177}$ (23) & $[-88,89]$ & $(6,6)$ & $(89,89),(88,-76)$\\
\midrule
220 & $Q_{221}$ (Kong) & $[-109,110]$ & --- & ---\\
222 & $Q_{221}$ (Kong) & $[-110,111]$ & $(4,4)$ & $(111,111),(92,-84)$\\
\bottomrule
\end{tabular}
\caption{Independent placements obtained by changing the board of a
published odd-order placement.}\label{tab:sequence-independent}
\end{table}

For example, Kong's $Q_{221}$ placement avoids all four boundary lines,
so deleting a boundary row and column preserves every queen and every
attack on the remaining board. At order 222, replacing $(4,4)$ by
$(111,111)$ leaves 20 uncovered squares, all on $x+y=8$. Adding
$(92,-84)$ covers that diagonal. For a direct check of all nine placements
let $X,Y,D,S$ be their sets of column, row, difference and sum labels,
respectively. In each case $|X|=|Y|=|D|=|S|=n/2+1$, the size of the
placement, so it is independent. On
$(I\setminus X)\times(I\setminus Y)$, the number of squares satisfying
both $y-x\notin D$ and $x+y\notin S$ is zero in each case. This checks
domination. The lower bound follows from Theorem~\ref{thm:classification}.

Thus the nine orders in Table~\ref{tab:sequence-independent} together with
$D_{120}$ on $Q_{238}$ account for ten even orders in $[122,240]$.
For each of the $50$ remaining even orders in $[122,240]$, namely
\[
 \begin{aligned}
  &122,124,126,128,130,132,134,136,138,142,148,150,152,154,156,158,164,166,168,170,\\
  &172,174,180,182,184,186,188,190,192,194,196,198,200,202,204,206,208,210,212,214,\\
  &216,218,224,226,228,230,232,234,236,240,
 \end{aligned}
\]
the repository~\cite{software} provides an explicit independent placement of
$n/2+1$ queens in \file{data/frame/q<n>_independent_<n/2+1>.json}.
Every placement occupies all $n/2$ even columns and all $n/2$ even rows,
together with one additional queen on an odd column and an odd row (for
example, on $Q_{194}$ the odd queen lies at $(93,101)$ and $88$ of the $97$
even queens form $44$ half-turn pairs about $(97,97)$).
In every case the four label sets $X,Y,D,S$ each have $n/2+1$ distinct
elements (certifying independence), and the diagonal labels contain four
contiguous progressions modulo four. Every odd--odd square outside the
additional queen's row and column has its difference or sum in the
corresponding progression. The additional queen covers its own row and column.

\paragraph{Ordinary covers by corner extension.}
If a placement dominates $Q_m$,
adjoining a row and a column and putting a queen at their common corner
gives
\[
 a(m+1)\le a(m)+1.
\]
In particular, suppose $m$ is odd and $a(m)=(m+1)/2$. If $m+1$ lies
outside the nine orders in Theorem~\ref{thm:classification}, that theorem
gives the matching lower bound, so $a(m+1)=(m+1)/2+1$.

\paragraph{Every even order through 134.}
The orders attaining $a(n)=n/2$ in this range are 2, 4, 6, 10, 12, 18, 30 and 130.
At every other even order in this range, $a(n)=n/2+1$. Weakley's Proposition~21
\cite{Weakley} supplies the upper bounds through 122 and at 126 and 132.
Neuhaus gives $a(134)=68$~\cite[Appendix~C]{Neuhaus}. We
give the placements at 124 and 128 below.

On $Q_{124}$, take Neuhaus's 61-queen placement on $Q_{121}$
\cite[Appendix~B, placement~8]{Neuhaus} and retain its centred coordinates
on the larger board $[-60,63]^2$. Of the 132 uncovered squares, 66 are
attacked by $(62,-38)$ and the other 66 by $(32,62)$. Adding those two
queens gives $a(124)=63$.

On $Q_{128}$, start with the 65-queen placement on $Q_{129}$ from
\cite[p.~17]{OW}. Delete the boundary lines $x=64$ and $y=64$, removing
$(62,64)$ and $(64,-36)$, and place a queen at $(62,-36)$. There remain
49 uncovered squares. Of these, 14 lie on $y-x=2$ and 36 on $x+y=28$,
with their intersection $(13,15)$ counted twice. A queen at the
intersection gives $a(128)=65$. The complete placements in zero-based
coordinates are \file{data/frame/q124_63.json} and
\file{data/frame/q128_65.json}.

\paragraph{Larger even orders.}
Neuhaus gives $a(4k+1)=2k+1$ for $33\le k\le49$ and for $k=53,55$.
He also gives $a(m)=(m+1)/2$ for $m=143,163,183$
\cite[\S3.6 and Appendix~C]{Neuhaus}. The corner extension therefore
gives $a(n)=n/2+1$ for
\[
 n=134,138,\ldots,198 \quad\text{(step four)},\qquad
 n=144,164,184,214,222 .
\]
Neuhaus had already determined the terms $134,142,\ldots,198$ in steps
of eight, as well as 214 and 222. Two corner extensions of the 119-queen
placement on $Q_{238}$ similarly give $a(240)\le121$, and
Theorem~\ref{thm:classification} gives equality.

The repository also includes $26$ reflected-pair ordinary placements of size
$n/2+1$ in \file{data/frame/q<n>_<n/2+1>.json} covering the ten orders
$136,148,152,156,168,172,180,188,192,196$ and sixteen orders in $[200,236]$.
At $n\in\{202,226,230,234\}$, deleting the corner queen $(n-1,n-1)$ and its
row and column leaves a dominating set of $n/2$ queens on $Q_{n-1}$.
Together with the odd-board lower bound~\cite{FW} and Section~\ref{sec:construction},
this gives $a(m)=(m+1)/2$ for $m\in\{201,225,229,233,237,239\}$, completing
the proof of Corollary~\ref{cor:finite}.

\paragraph{Boards of either parity.}
For odd $n$, Finozhenok and Weakley~\cite{FW} show that $(n-1)/2$
queens suffice exactly at 3 and 11. Combining their result with
Theorem~\ref{thm:classification} gives, for every positive integer $n$,
\[
 a(n)=\lfloor n/2\rfloor
 \quad\Longleftrightarrow\quad
 n\in\{2,3,4,6,10,11,12,18,30,130,238\}.
\]
Thus 238 is the largest order of either parity at which at most $n/2$
queens can dominate. For independent domination the corresponding list
is $2,3,10,11$. The two odd orders have independent minimum
covers~\cite[Appendix~C.2]{Neuhaus}. The even orders follow from
Theorem~\ref{thm:weakley}, Weakley's Proposition~19~\cite{Weakley} and $i(Q_4)=3$.
Korsky's asymptotic lower bound
$a(n)\ge(1/2+c)n$ for some $c>0$~\cite[Theorem~1.1]{Korsky} implies
that each fixed value of $a(2k)-k$ occurs only finitely often.

\paragraph{Acknowledgment.} The GPT-6.2-Astra model in OpenAI Codex assisted with the arguments, the
search for placements, the verification programs and the preparation of
the manuscript.

\appendix
\section{Coordinate certificates for the two placements at order 238}\label{app:coordinates}

Number the columns and rows from $0$ to $237$. In each table, the
entry $r_i$ specifies the queen $(2i+1,r_i)$, for $0\le i<119$.
Each line gives the initial index followed by 17 consecutive row
coordinates. Each row-coordinate sequence is a permutation of
$1,3,\ldots,237$.

\noindent\begin{minipage}{\linewidth}\textbf{The 119-queen placement $D_{119}$.}
\begin{center}
\small\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}r|*{17}{r}@{}}
$i$ & \multicolumn{17}{c}{$r_i,\ldots,r_{i+16}$} \\ \hline
0 & 75 & 165 & 179 & 173 & 51 & 193 & 159 & 81 & 87 & 49 & 31 & 117 & 107 & 73 & 127 & 209 & 55 \\
17 & 221 & 19 & 157 & 151 & 69 & 47 & 153 & 171 & 13 & 191 & 169 & 227 & 213 & 67 & 197 & 7 & 53 \\
34 & 195 & 37 & 11 & 233 & 219 & 1 & 231 & 33 & 125 & 135 & 35 & 115 & 97 & 123 & 105 & 143 & 133 \\
51 & 91 & 141 & 237 & 89 & 25 & 215 & 99 & 207 & 29 & 137 & 21 & 211 & 147 & 23 & 95 & 145 & 103 \\
68 & 93 & 131 & 113 & 139 & 121 & 201 & 101 & 111 & 203 & 5 & 235 & 17 & 3 & 225 & 199 & 41 & 183 \\
85 & 229 & 39 & 61 & 177 & 9 & 175 & 45 & 223 & 65 & 59 & 189 & 167 & 85 & 79 & 217 & 15 & 181 \\
102 & 27 & 109 & 163 & 129 & 119 & 205 & 187 & 149 & 155 & 77 & 43 & 185 & 63 & 57 & 71 & 161 & 83 \\
\end{tabular}
\end{center}

\end{minipage}\par\medskip
\noindent\begin{minipage}{\linewidth}\textbf{The independent 120-queen placement $D_{120}$.}
Add the corner queen $(0,0)$ to the 119 queens in this table.
\begin{center}
\small\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}r|*{17}{r}@{}}
$i$ & \multicolumn{17}{c}{$r_i,\ldots,r_{i+16}$} \\ \hline
0 & 151 & 57 & 163 & 81 & 187 & 165 & 95 & 77 & 191 & 121 & 203 & 113 & 29 & 105 & 71 & 97 & 23 \\
17 & 201 & 67 & 41 & 79 & 189 & 169 & 65 & 27 & 17 & 175 & 61 & 107 & 13 & 3 & 193 & 227 & 237 \\
34 & 55 & 205 & 199 & 185 & 7 & 217 & 157 & 123 & 179 & 229 & 195 & 5 & 129 & 103 & 145 & 111 & 219 \\
51 & 147 & 85 & 139 & 223 & 83 & 89 & 213 & 101 & 69 & 137 & 25 & 149 & 155 & 15 & 99 & 153 & 91 \\
68 & 19 & 127 & 93 & 135 & 109 & 233 & 43 & 9 & 59 & 115 & 131 & 21 & 231 & 53 & 39 & 33 & 183 \\
85 & 1 & 11 & 45 & 235 & 225 & 207 & 177 & 63 & 221 & 211 & 173 & 119 & 49 & 159 & 197 & 171 & 37 \\
102 & 215 & 141 & 167 & 133 & 209 & 125 & 35 & 117 & 47 & 161 & 143 & 73 & 51 & 31 & 75 & 181 & 87 \\
\end{tabular}
\end{center}

\end{minipage}\par

\section{Computational checks and certificate replay}\label{app:verification}
\paragraph{Scope of the checks.}
The coordinate checks test domination square by square and test independence
by comparing all four families of line labels. The finite exclusions use
exhaustive enumeration, exact integer and rational arithmetic, and SAT
refutations checked by DRAT-trim. The symbolic programs verify the stated
coefficient identities, determinants, factorizations and resultants.
The mathematical proofs in Sections~\ref{sec:weights}--\ref{sec:all-eight}
and their appendices show why the enumerations exhaust the finite cases
and why the reflection and boundary arguments apply at every remaining
order.

\paragraph{Replaying the paper.}
Use the Git checkout accompanying this manuscript~\cite{software}. From its root, with Python
3.11 or later, a C++20 compiler, and a virtual environment activated, run
\begin{verbatim}
python -m pip install -r requirements-half-bound.txt
python scripts/verify_half_bound.py
\end{verbatim}
The default run checks the repository placements, arithmetic, finite
enumerations and symbolic identities. The SAT replay verifies 527
refutations for the two order-30 claims and $1\,150$ supplementary
cross-checks at orders 88, 104 and 120. To regenerate and verify all
$1\,677$ refutations, run
\begin{verbatim}
sh scripts/get_tools.sh
python scripts/verify_half_bound.py --sat
\end{verbatim}
Each invocation writes a JSON manifest to \file{verification/half-bound.json}.
The \file{--manifest} option selects a separate path for each run.
The manifest records the revision, dependencies, and outcome of each
check, including skipped inputs. For the SAT runs it also gives formula
counts, aggregate CNF digests and checked proof sizes. A failed check
gives a nonzero exit status. The individual checks are described below.
\subsection{Placements, profiles and the finite cases}
The coordinate files for orders 124, 128 and 238 and the order-870 line
weights are in \file{data/frame} of the repository~\cite{software}.
Run the following commands from the repository root. The first four
Python checks use only the standard library, with assertions enabled.
The fifth check uses a C++20 compiler with 128-bit integer support.
{\small
\begin{verbatim}
python3 code/frame/check_q238_witness.py --neighbors
python3 code/frame/check_even_monochromatic_orders.py
python3 code/frame/check_neuhaus_mod6_gaps.py
python3 code/frame/check_compact_minority.py
c++ -std=c++20 -O3 code/frame/check_compact_even_frames.cpp -o /tmp/qframe
/tmp/qframe
\end{verbatim}
}
For the order-30 proofs, install the PySAT version pinned in
\file{requirements.txt} and build the pinned upstream CaDiCaL and DRAT-trim
binaries with \file{scripts/get_tools.sh}. The proof checker verifies the
refutation of each freshly generated formula \cite{DRAT}.
{\small
\begin{verbatim}
python code/frame/check_q30_independent.py --bichromatic
python code/frame/check_q30_independent.py
\end{verbatim}
}
The script \file{code/frame/construct_q238.py}, with its default options
or with \file{--independent}, can also construct placements using PySAT.
For the upper bounds at order 238 the only inputs needed are the two permutations in
Appendix~\ref{app:coordinates}.

\paragraph{Sequence witnesses.}
To check these placements separately, run
\begin{verbatim}
python3 code/frame/check_even_sequence_witnesses.py
\end{verbatim}
This checks the placements at orders 124, 128 and 240, the $50$ repository
independent placements for even orders in $[122,240]$, and the $26$
reflected-pair ordinary placements together with the four odd-order
predecessors $Q_{201},Q_{225},Q_{229},Q_{233}$.
To replay the nine independent constructions in
Table~\ref{tab:sequence-independent}, both the individual checker and
the paper-wide driver accept \file{--neuhaus-dir} for the
\href{https://github.com/stefanneuhaus/queens-domination-solutions/tree/d0773ff20979af17d78cc2180bf219f96196f278/phd_thesis_appendix}{directory of Neuhaus's coordinate files}
and \file{--kong-json} for
\href{https://github.com/YixiangKong/q221-queen-domination/blob/db39360417574c8ff1b3dc39952a7740a35b408f/data/q221_111_queens.json}{Kong's 111-queen coordinate file}.

\paragraph{Order 30.} We replayed both checks with four workers, PySAT 1.9.dev24 and
CaDiCaL 3.1.0. The bichromatic proofs totalled $60\,509\,371$ bytes on
macOS 27.2.1 (arm64, CPython 3.12.13, Apple Clang 21.0.0) and
$60\,525\,866$ bytes on Ubuntu 24.04.5 (x86-64, CPython 3.12.3,
GCC 13.3.0). The independent proofs totalled $38\,577\,417$ bytes on
both. The script hashes each DIMACS formula with SHA-256, then hashes
the concatenated 32-byte digests in census order. Both replays gave
\begin{center}\small
\begin{tabular}{@{}ll@{}}
Bichromatic & \texttt{fd5bac46922cec09ae2990c5723ce579c11074ed0bd1e34c39975d85c45abd2e}\\
Independent & \texttt{75d6ab9f2ed8e79701263e3cdc624d3a39ebcf88fdabcea61912c3d244169f26}
\end{tabular}
\end{center}

\subsection{Symbolic identities in the all-order argument}
The scripts below verify the coefficient identities by exact arithmetic.
Run them from the repository root with Python and SymPy (version 1.14.0
was used for the symbolic calculations). These scripts accompany the
LaTeX sources of this paper. The residue enumeration in \file{check_odd_half_quarters.py} uses only the Python standard library. In particular the determinant and polynomial factorizations
in the final aligned frame can be checked with the last two commands.
The reflection-coefficient script checks the cubic and quintic transpose
determinants in Appendix~\ref{hb:odd-half-frames}, the two cubic ratios
in Lemma~\ref{lem:quarter-wide} and the quintic ratio difference in
Appendix~\ref{hb:even-square-variance}.
\begin{small}
\begin{verbatim}
python3 code/frame/check_odd_half_moments.py
python3 code/frame/check_odd_half_quarters.py
python3 code/frame/check_odd_half_symmetry.py
python3 code/frame/check_wide_block_moments.py
python3 code/frame/check_single_repeat_moments.py
python3 code/frame/check_reflection_coefficients.py
python3 code/frame/check_eight_grid_means.py
python3 code/frame/check_eight_grid_reflection.py
python3 code/frame/check_eight_symmetric_rectangle.py
python3 code/frame/check_even_square_one_repeat.py
python3 code/frame/check_aligned_anti_reflection.py
python3 code/frame/check_aligned_frame_hole.py
\end{verbatim}
\end{small}

\paragraph{Finite cross-checks.}
The radius model in the accompanying proof notes for $n=8h$ with $h$
odd gives a separate check at orders $88,104,120$. The reduction uses
uniform counts of empty rows and columns modulo four, then represents
the symmetric empty axes by paired radii. For each choice of the two
spans, a Boolean variable selects each eligible radius index. The formula
enforces the residue counts, distinct projections, diagonal coverage of
each pair of empty coordinates, and the sum-of-squares identity for the
board. The $276$, $378$ and $496$ resulting formulas, respectively, are
unsatisfiable and all $1\,150$ DRAT proofs verify. These checks are
additional to the all-order argument in Section~\ref{sec:all-eight}.
The radius derivation is in \file{paper/bichromatic-odd-eighth-orders.md}.
With PySAT and the two solvers installed, run
\begin{verbatim}
python code/frame/check_odd_eighth_frames.py
\end{verbatim}

\paragraph{Lean~4 formalization.}
The pure Lean~4 core development in \file{lean/HalfBound} uses no Mathlib,
\texttt{sorry} or \texttt{native\_decide}. The grid bound and mean identity
are proved for natural board coordinates. The square-moment, binomial and
perimeter calculations use integer arithmetic, as do the boundary and
two-radius results (with doubled centres where needed) and the fraction-free
variance identity of Lemma~\ref{lem:even-square-variance}. For
Lemma~\ref{hb:zero-in-hull}, Lean proves the combinatorial conclusion about
the reflected rows and their two halves assuming integral radii and the
occupied-row hull condition. The proof in Section~\ref{hb:boundary-toolbox}
derives these hypotheses from the queen labels and uses the occupied row
averages to exclude the endpoint $M\in U$.

At board level, Lean proves the five odd-$k$ deficit exclusions and the
longer-span congruence of Section~\ref{sec:thirty}, the unequal-colour
split (Lemma~\ref{hb:unequal-split}), the bichromatic exclusion for
$n\equiv10\pmod{16}$, and the oriented empty-line profiles and moment
identities of Lemma~\ref{lem:quarter-profiles}.

Lean checks all nine monochromatic half-size placements, the independent
placement at order~238, the two neighbouring covers at 237 and 239, all $50$
repository independent placements for even orders in $[122,240]$, and the four
odd-order optimal covers at $201,225,229,233$.
The theorem \texttt{indep\_upper\_240} takes Weakley's independent upper
bounds through $120$ (\texttt{hW120}) and the nine Neuhaus/Kong adaptations
in Table~\ref{tab:sequence-independent} (\texttt{hNK}) as hypotheses.
The Python replay checks the nine adaptations from their published coordinates.
With these inputs, Lean assembles the independent upper bound at every positive
even order through $240$ outside $\{2,10\}$.
For Section~\ref{sec:weights} it enumerates the 57 profiles through
$n=400\,000$, proves the 49 line-weight exclusions, checks the order-870
certificate and derives independence for the order-38 profile.

The formal proof of Theorem~\ref{thm:mono} combines these finite results
with the stated hypotheses from Weakley and Kong in \texttt{External}.
For Theorems~\ref{thm:weakley} and~\ref{thm:classification}, Lean checks the
case split using \texttt{External} and the remaining section results supplied
as hypotheses in \texttt{Internal}. Its classification is stated as the
existence of a cover of exactly $n/2$ queens. For positive even $n$, the
lower bound $\gamma(Q_n)\ge n/2$ makes this equivalent to $\gamma(Q_n)=n/2$.
From the repository root, run
\begin{verbatim}
bash lean/check_half_bound.sh
\end{verbatim}

\section{General reflection and boundary-descent lemmas}\label{hb:general-lemmas}

This appendix collects the reflection and boundary-descent results used
across multiple congruence classes in Appendices~\ref{app:odd-details}--\ref{hb:aligned-anti-reflection}.

\subsection{Even-sided squares and wide rectangles}\label{hb:sharp-squares:diagonal-coverage-of-an-even-sided-square-grid}

\begin{gridlemma}[Reflection on an even-sided square]\label{lem:quarter-sharp-square}
Let $g$ be positive and odd. Let $X,Y$ be sets of $g+1$ real coordinates
and $D,S$ multisets of $g$ real diagonal labels each. Suppose every $(x,y)\in X\times Y$ has $y-x\in D$ or
$y+x\in S$. After translating the axes by their respective means and
translating the labels accordingly,
\[
 X=Y=-X,\qquad D=S=-D.
\]
\end{gridlemma}

Neuhaus obtained symmetry of the empty coordinates for a square arising
under his board hypotheses~\cite[Lemma~4.13]{Neuhaus}. Here the two
diagonal sets are arbitrary, so the lemma also applies within a single
residue class.

\begin{proof}
The perimeter requires $2g$ distinct lines, so every label occurs once in its family. Pair the difference and sum labels arbitrarily to obtain $g$ points.
Their coordinate means equal the corresponding grid means by
Lemma~\ref{hb:grid-bound}. After translation all four sets have mean zero.
For odd $r$ from $3$ through $g$, assume inductively that every lower odd
power sum of all four sets vanishes. Write $N=2g-r$,
$c_j=[z^j](1-z^2)^g$, and $f_j=[z^j](1-z)^{g-r}(1+z)^g$. Applying
\eqref{hb:moment-equation} at weight $r$ with $0\le a\le r$ and $j=g-a$,
every product of lower moments must contain a vanishing odd power sum, so
multiplying by $r$ leaves
\begin{equation}\label{eq:hb:sharp-squares:1}
 c_{j+r}p_r(X)+c_jp_r(Y)-f_j\big(p_r(D)+(-1)^jp_r(S)\big)=0.
\end{equation}
On the odd indices $j=g,g-2,\ldots,g-r+1$, the vectors $(f_j)$ and
$(c_{j+r})$ are linearly independent: for $r=3$, writing $g=2s+1$,
direct binomial expansion gives
\[
 \frac{f_g}{f_{g-2}}=-\frac{2s-3}{2s+1}\ne-\frac{s}{s+2}=\frac{c_{g+3}}{c_{g+1}}
\]
for every $s\ge1$; for $r\ge5$, the list contains an interior triple
$\{j-2,j,j+2\}\subset[0,N]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep})
gives independence. At odd $j$, $c_j=0$, so \eqref{eq:hb:sharp-squares:1}
forces $p_r(X)=0$ and $p_r(D)=p_r(S)$. Under $j\mapsto N-j$ these odd
indices become the even indices in \eqref{eq:hb:sharp-squares:1}, with
$f_{N-j}=f_j$ (since $g-r$ is even) and $c_{N-j}=-c_{j+r}$ (since $g$ is
odd), giving $p_r(Y)=0$ and $p_r(D)=-p_r(S)$. By induction all odd power
sums through $g$ vanish, so Newton's identities make all four sets
invariant under negation.

To see that $D=S$, reflect $x$ to $-x$; this covers the same grid with
$D$ and $S$ interchanged. Inductively compare \eqref{hb:moment-equation}
for the original and reflected inputs at each even $r=2,4,\ldots,g-1$:
after cancellation of lower moments and multiplication by $r$,
\[
 (1-(-1)^j)f_j\big(p_r(D)-p_r(S)\big)=0,\qquad j=g-a,\quad 0\le a\le r.
\]
The interval $[g-r,g]$ contains two odd indices two places apart (in
$[0,N-1]$ when $r\ge2$), so some odd index has $f_j\ne0$ by
Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}). Hence $p_r(D)=p_r(S)$
for all $r\le g$, and Newton's identities give $D=S$.

Finally the spans of $X$ and $Y$ coincide, as otherwise the two opposite
sides separated by the larger span would require $2(g+1)$ distinct lines,
exceeding the $2g$ available. Both axes have extrema $\pm A$ for the same
$A$, and the $4g$ boundary targets force every line to hit two targets.
For any $x\in X$ with $|x|<A$, the line covering $(x,A)$ meets a vertical
side at height $\pm x\in Y$. Since $Y=-Y$, we obtain $X=Y$.
\end{proof}

\begin{gridlemma}[Reflection on a wide rectangle]\label{lem:quarter-wide}
Let $g\ge2$ be even. Suppose $X,Y$ have $g+2,g$ distinct real
coordinates, respectively, and that $g$ difference labels $D$ and $g$
sum labels $S$ cover $X\times Y$ diagonally. Write $t$ for the mean of
$X$. Then
\[
 X=2t-X,\qquad S=D+2t.
\]
\end{gridlemma}
\begin{proof}
Translate the column axis by $t$ so that $p_1(X)=0$, and compare
$(X,Y,D,S)$ with its column reflection $(-X,Y,S,D)$ via
\eqref{hb:moment-equation} at weight $r$ ($1\le r\le g$), assuming all
lower moments agree. Put $j=g+1-a$ ($0\le a\le r$), $N=2g-r$,
$c_j=[z^j](1-z^2)^g$, and $f_j=[z^j](1-z)^{g-r}(1+z)^g$. For every odd
$j\in[g+1-r,g+1]$, subtracting the two identities and multiplying by
$r/2$ gives
\begin{equation}\label{eq:hb:wide-frames:1}
 \mathbf{1}_{r\text{ odd}}\,c_{j+r}p_r(X)-f_j\big(p_r(D)-p_r(S)\big)=0.
\end{equation}
At $r=1$, $p_1(X)=0$ and $f_{g+1}=(-1)^{g/2}\binom{g-1}{g/2}\ne0$, giving $p_1(D)=p_1(S)$. For even
$r\ge2$, the odd indices $g-1,g+1$ satisfy $(f_{g-1},f_{g+1})\ne(0,0)$ by
Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}) (with $g-1\in[0,N-1]$),
giving $p_r(D)=p_r(S)$.

For odd $r\ge3$, the vectors $(f_j)$ and $(c_{j+r})$ are linearly
independent on the odd indices in $[g+1-r,g+1]$: for $r=3$, writing
$g=2h$, direct expansion gives
\[
 \frac{f_{g+1}}{f_{g-1}}=-\frac{h-3}{h}\ne-\frac{h-1}{h+2}=\frac{c_{g+4}}{c_{g+2}};
\]
for $r\ge5$, the interval contains an interior odd triple
$\{j-2,j,j+2\}\subset[0,N]$ and
Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) applies. Thus
$p_r(D)=p_r(S)$ for every $1\le r\le g$, and $p_r(X)=0$ for every odd
$r$ in that range. Newton's identities applied to the two $g$-element
label multisets give $D=S$. Their label terms therefore cancel at every weight. At $r=g+1$, comparing at $j=g-1$ ($a=2$) leaves only
$c_{2g}p_{g+1}(X)=0$ with $c_{2g}\ne0$. All odd moments of $X$ through
$g+1$ vanish, so $X=-X$ in the translated frame. Returning to board coordinates gives $X=2t-X$ and $S=D+2t$.
\end{proof}

\begin{gridlemma}[Augmented column reflection]\label{lem:augmented-column-reflection}
Let $m\ge4$ be even. Let $H,Y\subset\mathbb R$ be sets of sizes
$m+1,m$, respectively, and let $D,S$ be real multisets of size $m$.
Suppose every $(x,y)\in H\times Y$ has $y-x\in D$ or $y+x\in S$. Put
$h=p_1(H)$. If $p_3(H)=h^3$ and $p_j(D)=p_j(S)$ for $1\le j\le3$, then
$D=S$ and $Z=-Z$ as multisets, where $Z=H\mathbin{\dot\cup}\{-h\}$.
\end{gridlemma}
\begin{proof}
The augmentation gives $p_1(Z)=p_3(Z)=0$. Let $F,G$ be the monic
polynomials with roots $D,S$, respectively. For every $y\in Y$ the
polynomial $(x^2-h^2)F(y-x)G(y+x)$ is divisible by $\prod_{z\in Z}(x-z)$
in $x$: coverage gives one factor for each member of $H$, and $x+h$ gives
the extra factor even if $-h\in H$.

For $4\le r\le m$ apply $L_ZL_Y$ to $(x^2-h^2)x^{p-2}y^{r-p}F(y-x)G(y+x)$
for each even $p$ with $2\le p\le r$, and compare with the reflected
input $(-Z,Y,G,F)$. Inductively all lower moments agree, so the summand
from $-h^2$ (weight $r-2$) cancels identically. Putting $j=m+1-p$ (odd,
in $[m+1-r,m-1]$), $c_j=[z^j](1-z^2)^m$, and
$f_j=[z^j](1-z)^{m-r}(1+z)^m$, the difference gives
\[
 \mathbf{1}_{r\text{ odd}}\,c_{j+r}p_r(Z)-f_j\big(p_r(D)-p_r(S)\big)=0.
\]
For even $r$, $(f_{m-3},f_{m-1})\ne(0,0)$ by
Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}), so $p_r(D)=p_r(S)$.
For $r=5\le m$, with $T=m/2$, the determinant
$f_{m-1}c_{m+2}-f_{m-3}c_{m+4}$ divided by $\binom{m}{m/2}^2$ is
\[
 -\frac{5T^2(2T+1)}{4(T+1)(T+2)(2T-3)(2T-1)}\ne0.
\]
For odd $r\ge7$, the interval contains an interior odd triple
$\{j-2,j,j+2\}\subset[0,2m-r]$ and
Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear
independence, so $p_r(Z)=0$ and $p_r(D)=p_r(S)$. Newton's identities give
$D=S$. At $r=m+1$, taking $p=2$ ($j+r=2m$) leaves $c_{2m}p_{m+1}(Z)=0$,
so $Z=-Z$.
\end{proof}

\subsection{Boundary descent on wide rectangles}\label{hb:general-lemmas:wide-descent}

\begin{gridlemma}[Symmetric wide rectangle]\label{lem:symmetric-wide-descent}
Let $k=2m\ge2$ be even, let $X=-X$ and $R=-R$ be real coordinate sets
of sizes $k+2,k$, and let $L=-L$ be a real multiset of size $k$.
Suppose that every $(x,y)\in X\times R$ has $y-x\in L$ or $y+x\in L$.
Put $A=\max X$, $B=\max R$. Then $A>B$. With $\delta=A-B$ and
$P=\{(2j-1)\delta:1\le j\le m\}$, the labels are distinct and
\[
 L=P\cup(-P),\qquad
 R=\{\pm(p-A):p\in P\},\qquad
 X=\{\pm A\}\cup\{\pm(p-B):p\in P\}.
\]
\end{gridlemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.84cm,y=0.84cm,font=\small]
  \draw[thin] (-3.5,-2.5) rectangle (3.5,2.5);
  \node[left] at (-3.6,2.5) {$y=B$};
  \node[left] at (-3.6,-2.5) {$y=-B$};
  \node[below] at (-3.5,-2.6) {$x=-A$};
  \node[below] at (3.5,-2.6) {$x=A$};
  \foreach \x in {-3.5,-1.5,-0.5,0.5,1.5,3.5}
    \foreach \y in {-2.5,-0.5,0.5,2.5}
      \fill[black!65] (\x,\y) circle (1.2pt);
  \draw[dashed] (-1.5,2.5) -- (3.5,-2.5)
    node[pos=0.43,sloped,below] {$x+y=\delta$};
  \draw[thick] (0.5,2.5) -- (3.5,-0.5)
    node[midway,sloped,above] {$x+y=p$};
  \fill (0.5,2.5) circle (2pt) node[above=2pt] {$(p-B,B)$};
  \fill (3.5,-0.5) circle (2pt) node[right=2pt] {$(A,p-A)$};
\end{tikzpicture}
\caption{Boundary hits in Lemma~\ref{lem:symmetric-wide-descent}, with
$A=7/2$, $B=5/2$ and $p=3$. The solid diagonal determines the row $p-A$
and the column $p-B$. The dashed diagonal through the lower right corner
has label $\delta=A-B$. Here $k=4$. The sixteen boundary targets use
both boundary hits of each of the eight diagonals. The figure shows
two of the sum diagonals.}\label{fig:wide-boundary}
\end{figure}

\begin{proof}
If $A\le B$, the two extreme rows contain $2(k+2)$ targets. Among at
most $2k$ distinct diagonals, at most two could meet both rows (only when
$A=B$), covering at most $2k+2$ targets. Hence $A>B$. No diagonal meets
both extreme columns, whose $2k$ targets exhaust all $2k$ diagonal
occurrences. Thus the labels within each family are distinct. The
boundary has $4k$ targets, and each diagonal meets it at most twice.
Every diagonal therefore hits one extreme column and one open horizontal
side, and each boundary target is covered once.

Write $P$ for the positive members of $L$. Since $L=-L$ has even size
and distinct labels, $|P|=m$. A vertical-side hit gives $p\ge\delta$
for every $p\in P$. A tangent diagonal has only one boundary hit, so
$A+B\notin P$ and the upper right corner requires $\delta\in P$.
Consequently $\delta\le p<A+B$ throughout $P$. The line $y+x=p$ hits
the right side at $y=p-A$ and the open top at $x=p-B$
(Figure~\ref{fig:wide-boundary}). Reflecting the lines of labels $\pm p$
gives all the stated row and column projections. Every side target is
accounted for, so each displayed collection has its full cardinality.

Now for every $p\in P$ the point $(\delta-B,p-A)$ belongs to the grid.
Its absolute diagonal labels are $|p-2\delta|$ and $|p-2B|$. The latter
cannot be in $P$: if $p\ge2B$, it is less than $\delta$ by $p<A+B$; if
$p<2B$, membership of $2B-p$ would repeat an interior column in the
formula for $X$, including $p=B$ which would repeat zero. Thus
$|p-2\delta|\in P$. For $p>\delta$ this forces $p\ge3\delta$ and
$p-2\delta\in P$. Descending from the largest member gives
$P=\{\delta,3\delta,\ldots,(2m-1)\delta\}$.
\end{proof}

\begin{gridlemma}[Board exclusion for a symmetric wide frame]\label{lem:wide-board-exclusion}
Let $k=2m\ge4$ be even, and consider $k$ queens on $Q_{2k}$ occupying $k$
distinct rows, with empty row set $R$. Suppose that in coordinates
centred at an integral column origin $t$ and the half-integer board row
midpoint $b=(2k-1)/2$, the queens' difference multiset and their sum multiset both equal
$L=-L$ and cover $X\times R$, where $X=-X\subset\mathbb{Z}$
has size $k+2$ and $R=-R$. Then all $k$ queens lie in column $t$ (hence
no such placement can have fewer than $2k-1$ empty columns).
\end{gridlemma}
\begin{proof}
Lemma~\ref{lem:symmetric-wide-descent} gives $L=\pm P$ with
$P=\{\delta,3\delta,\ldots,(2m-1)\delta\}$, where $\delta=\max X-\max R>0$.
Since $\max X\in\mathbb{Z}$ and $\max R\in\mathbb{Z}+\tfrac12$,
$d=2\delta$ is a positive odd integer. At any queen $(u,v)$, both $v-u$
and $v+u$ are odd multiples of $d/2$, so $2v$ is a multiple of $d$.
Because $d$ is odd, all $k$ distinct occupied board rows lie in a single
residue class modulo $d$. For $d\ge3$ a residue class on $2k$ rows holds
at most $\lceil 2k/3\rceil<k$ rows, so $d=1$.

Thus $L$ consists of the $k$ consecutive half-integers from $-m+1/2$ to
$m-1/2$. Every queen row $v$ is the mean of its two labels and hence lies
in this interval; distinctness of the $k$ occupied rows forces them to
use all of $L$. Since each diagonal family also uses $L$ once, summing
$(v-u)^2+(v+u)^2=2(u^2+v^2)$ over the queens gives $\sum u^2=0$, placing
every queen in column $t$.
\end{proof}

\begin{gridlemma}[Span of a wide rectangle]\label{lem:wide-frame-span}
Let $g\ge2$ be even, let $X=-X,R$ be real coordinate sets of sizes
$g+2,g$, and let $L$ be a real multiset of size $g$. Suppose every
$(x,y)\in X\times R$ has $y-x\in L$ or $y+x\in L$. Let $A>a$ be the two
largest positive elements of $X$, and let $W$ and $b$ be the span and
midpoint of the extrema of $R$. Then $W\le A+a$. If $W<A+a$, then
$R=2b-R$ and $L=2b-L$ as multisets.
\end{gridlemma}
\begin{proof}
Translate $R$ and $L$ together so that $\min R=0$. If $W\ge2A$, at most
two of the at most $2g$ distinct diagonals can meet both extreme rows,
covering at most $2g+2<2(g+2)$ targets there. Thus $2A>W$. As in
Lemma~\ref{lem:symmetric-wide-descent}, the $4g$ boundary targets exhaust
all incidences, so the labels are distinct and every diagonal meets one
extreme column and one open horizontal side. Row $0$ forces label $A$
(since $-A$ is tangent), whose second hit on the open upper side is at
$x=A-W$, so $|A-W|\le a$. Each label is uniquely matched to a row $y$ as
$y+A$ or $y-A$. If $W<A+a$, serving an opposite-column pair at radius $a$
with label $y+\varepsilon A$, $\varepsilon=\pm1$, requires a row at
$y+\varepsilon(A-a)$ or $y+\varepsilon(A+a)$. The latter lies outside
the row interval, whose span is $W$. Covering all $g$ such pairs gives a
permutation of $R$ along edges of length $A-a$. The graph of these edges
is a union of paths, so each cycle is a transposition. Writing $H$ for
the pair midpoints, $R=H\pm(A-a)/2$ and $L=H\pm(A+a)/2$. The upper and
lower open-side hits give the same multiset of absolute interior column
radii, namely $\{|u-c+e|:u\in H\}$ and $\{|u-c-e|:u\in H\}$ with $c=W/2$
and $e=(A+a-W)/2>0$. Lemma~\ref{hb:two-radius-symmetry} gives $H=2c-H$,
hence symmetry of $R$ and $L$ about $c$.
\end{proof}
\section{Moment and spacing calculations for odd half-orders}\label{app:odd-details}\label{hb:odd-half-frames}

This appendix proves the axis and residue restrictions used in
Section~\ref{sec:odd-half}. Throughout $n=4m+2$, $k=2m+1$, and
$4\mid m$. The $m$ queens of the minority colour cover the two cross
grids and the $m+1$ majority queens cover the two grids with matching
parity names. Each occupied row and column is used once.

\subsection{Recovering diagonal labels from a reflected grid}\label{hb:odd-half-frames:recovering-diagonal-labels-from-a-reflected-grid}

\begin{gridlemma}\label{lem:reflected-poly-eq}
Let $m\ge4$ be even, let $H=-H$ have $m+2$ distinct real elements and let $Y$ have $m-1$ distinct real elements. Suppose $F,G$ are monic real polynomials of degree $m$ such that $F(y-x)G(y+x)=0$ on $H\times Y$. Then $F=G$.
\end{gridlemma}

\begin{proof}Reflection in $x$ shows that
\[A(x,y)=F(y-x)G(y+x)-G(y-x)F(y+x)\]
vanishes on the grid. Suppose the first coefficient in which $F$ and $G$ differ is that of degree $m-j$, where $1\le j\le m$. Subtracting $G$ from $F$ in both occurrences shows that the highest homogeneous part of $A$ is a nonzero constant times
\[(y^2-x^2)^{m-j}\big((y+x)^j-(y-x)^j\big).\]

Put $N=2m-j$. For each $0\le a\le m+1$ with $0\le N-a\le m-2$, the coefficient of $x^a y^{N-a}$ must vanish, by interpolating on any $a+1$ columns and $N-a+1$ rows of the grid.

For odd $a$ the coefficient in question is proportional to $f_a=[t^a](1-t)^{m-j}(1+t)^m$. For $j=1,2$ take $a=m+1$: the odd parts of the two corresponding polynomials are $t(1-t^2)^{m-1}$ and $2t(1-t^2)^{m-2}$, whose coefficients at $m+1$ are nonzero. For $3\le j<m$ the admissible odd exponents include $m-1,m+1\in[0,N]$, and $(f_{m-1},f_{m+1})\ne(0,0)$ by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}). When $j=m$, the admissible exponent $m-1$ has coefficient $\binom m{m-1}\ne0$ in $(1+t)^m$. \end{proof}

\subsection{The cross grids}\label{hb:odd-half-frames:the-cross-grids}

The \HBref{odd:profiles}{parity count} gives $m+1$ majority queens and $m$ minority queens, with all occupied rows and all occupied columns distinct. Both axes have the same empty-line profile. Suppose it is $m+2,m-1$, and write $C_H,R_H$ for the larger column and row sets and $C_L,R_L$ for the smaller ones. The majority covers $C_H\times R_H$ diagonally. The minority covers $C_H\times R_L$ and $C_L\times R_H$ diagonally.

The extremes of $C_H\times R_H$ bound a square. Unequal spans would put $2(m+2)$ targets on the longer span's two extreme lines, with each of the $2(m+1)$ majority diagonal occurrences hitting at most one. The square has $4(m+1)$ boundary targets, so every majority diagonal occurrence covers two and every boundary target is covered exactly once. In particular the $m+1$ majority differences and $m+1$ majority sums are each distinct sets, and $m+1$ is odd. Applying Lemma~\ref{lem:quarter-sharp-square} with $g=m+1$ translates each axis to its own mean and gives $C_H=R_H=-C_H$. The centre coordinates are integers since each extreme pair has one parity.

Let $F$ and $G$ be the monic root polynomials of the $m$ minority difference and sum labels, counting multiplicities. Applying Lemma~\ref{lem:reflected-poly-eq} to $C_H\times R_L$ gives $F=G$. Transpose $C_L\times R_H$. Its sum labels are unchanged and its difference labels are negated, so Lemma~\ref{lem:reflected-poly-eq} gives $(-1)^m F(-t)=G(t)$. Both minority label multisets therefore coincide and are invariant under negation. In particular the diagonal coverage of the minority is invariant under reflection of the row coordinate, and covers
\[C_H\times Y,\qquad Y=R_L\cup(-R_L).\]

In the translated coordinates both colours have mean row coordinate zero. Indeed the \HBref{hb:grid-bound}{grid mean identity} applies with equality to both grids using $R_H$, and $R_H$ has even size and mean zero. The occupied rows occur once each, so their coordinates sum to zero. Writing $k=2m+1$ and $s$ for the first board row, the small empty row set consequently has sum
\[\sigma=\sum_{r\in R_L}r=\sum_{r=s}^{s+2k-1}r=k(2s+2k-1).\]
Thus $\sigma$ is odd and $|\sigma|\ge k$. Since $|R_L|=m-1$ is odd and its elements have a common parity, all are odd.

Diagonal coverage of $C_H\times Y$ by $m$ queens gives $(m+2)/2+\lceil |Y|/2\rceil\le m+1$. Hence $|Y|\le m$. The set $Y$ is symmetric and consists of nonzero odd integers. Its size is even and at least $|R_L|=m-1$, so $|Y|=m$. The one element omitted from $Y$ to form $R_L$ is $-\sigma$, and both $\pm \sigma$ belong to $Y$. Those two rows are separated by at least $2k=n$, exceeding the column span of $C_H$. Each minority diagonal therefore covers at most one of the $2(m+2)$ targets in these rows. There are at most $2m$ minority diagonals, a contradiction.

\subsection{Moments of the surviving profile}\label{hb:odd-half-frames:moments-of-the-surviving-profile}

\begin{gridprop}[Second moments of the surviving profile]\label{prop:odd-second-moments}
On each axis use the minority queen mean as origin. The $m$ low empty coordinates on that axis have the same mean by Lemma~\ref{hb:grid-bound}. For $i=x,y$, let $l_i$ be the sum of squares of the translated low coordinates and write $h_i,v_i$ for the sum and the sum of squares of the translated $m+1$ high coordinates. Let $a_i$ be the sum of the translated majority queen coordinates. Then
\[
 l_x=l_y,\qquad v_x+h_x^2=v_y+h_y^2,\qquad
 a_x(a_x-2h_x)=a_y(a_y-2h_y).
\]
In particular the two low empty sets have the same variance, and the minority queens have zero covariance in these coordinates.
\end{gridprop}

\begin{proof} Write $Q_{\min}$ for the sum of $u^2+v^2$ over the translated minority queens. On a cross grid take the varying column set to be the $m+1$ high coordinates on one axis and the row set to be any $m-1$ of the low coordinates on the other axis. Denote these axes by $i,j$. We claim
\begin{equation}\label{eq:odd-second}
 l_j+\frac{Q_{\min}}{m-1}=\frac{m}{m+2}(v_i+h_i^2).
\end{equation}
For a finite coordinate set $Z$, its leading-coefficient interpolation functional on the monomial of degree $|Z|+1$ equals $((\sum Z)^2+\sum Z^2)/2$. For the low set with one element omitted, this value is $l_j/2$ independently of the omission, since the full low set has sum zero. For the high set the value is $(v_i+h_i^2)/2$.

Put $L=y^2-x^2$, and write $U_2,V_2,J$ for the sums of $u^2,v^2,uv$ over the minority, respectively, in the axes of this cross grid. The top three homogeneous parts of the diagonal polynomial are $L^m$, zero, and
\[(V_2-U_2)L^{m-1}+(-2U_2x^2+4Jxy-2V_2y^2)L^{m-2}.\]
The interpolation exponents are $m,m-2$. Divide the resulting coefficient identity by $(-1)^{m/2}\binom m{m/2}$. The degree-$2m$ contribution is $l_j/2-m(v_i+h_i^2)/(2(m+2))$, using $\binom{m}{m/2+1}/\binom m{m/2}=m/(m+2)$. In degree $2m-2$, the mixed term has the wrong parity. The three remaining coefficients give
\[(V_2-U_2)/2+\frac{m}{2(m-1)}U_2-\frac{m-2}{2(m-1)}V_2=\frac{Q_{\min}}{2(m-1)}.\]
This proves \eqref{eq:odd-second}. Interchanging axes shows that $l_i+m(v_i+h_i^2)/(m+2)$ has the same value on both axes.

Apply Lemma~\ref{hb:square-moments}(\ref{sq:odd}) first to the majority and the high grid ($g=m+1$), and then to all queens on the full empty grid ($g=2m+1$). Writing $d_i=a_i-h_i$, these give two more expressions independent of the axis:
\[(m+2)d_i^2+(m+1)v_i-h_i^2,\qquad (2m+2)d_i^2+(2m+1)(v_i+l_i)-h_i^2.\]
Subtract the first expression from the second, then subtract $(2m+1)(l_i+m(v_i+h_i^2)/(m+2))$. After multiplication by $(m+2)/m$ the result is $(m+2)d_i^2-(m-1)v_i-(2m+1)h_i^2$. Subtracting this from the first expression shows that $v_i+h_i^2$ is independent of the axis. Equation \eqref{eq:odd-second} then gives $l_x=l_y$, and the first expression gives equality of $d_i^2-h_i^2=a_i(a_i-2h_i)$.

To see that the minority queens have zero covariance, delete one element of the $m+1$ high coordinates from a cross grid. Both interpolation exponents become $m-1$, which is odd. The top-degree contribution vanishes since the low axis has sum zero, degree $2m-1$ vanishes by centring, and only the mixed term $4JxyL^{m-2}$ contributes in degree $2m-2$. Thus $J=0$ in the translated coordinates.
\end{proof}

\subsection{Fourth moments}\label{hb:odd-half-frames:fourth-moments}

With the same origins, put $d_i=a_i-h_i$ and $B=h_x^2-h_y^2$. Then
\[ B(h_x^2-d_x^2)=0,\qquad B a_xa_y=0. \]
Consequently either $|h_x|=|h_y|$ and $|d_x|=|d_y|$, or $a_i\in\{0,2h_i\}$ on each axis and $a_i=0$ on at least one. On any axis with $a_i=0$, the two colours share the minority coordinate mean. This mean is an integer by their coprime sizes. When the high empty coordinates are even in the original board coordinates, the common mean is odd: in centred coordinates the occupied lines and low empty lines each sum to zero, hence $h_i=k(2s+2k-1)$ is odd for the integral first board index $s$. It sums an odd number of translated high indices, all of the same parity. They are therefore odd, so their common translation from even board indices is odd.

Use~\eqref{hb:moment-equation} at weights $2,3,4$, with
$T=m/2$ and $g$ diagonal occurrences of each slope on a given grid.
We divide each row by $(-1)^{\lfloor g/2\rfloor}\binom g{\lfloor g/2\rfloor}$. Factoring $(1-z^2)^{g-d-s}$ from the coefficient polynomial expresses the remaining binomial ratios as rational functions of $T$.

At weight $w$ the new unknowns, in the order used for elimination, are
\[
 \bigl(p_w(C_H),p_w(R_H),p_w(C_L),p_w(R_L),
       p_w(D_{\rm min}),p_w(S_{\rm min}),p_w(D_{\rm maj}),p_w(S_{\rm maj})\bigr).
\]
Each grid below gives one equation for each monomial multiplier in
\eqref{hb:moment-equation}. On the full grid the coordinate sets and
the diagonal multisets are the respective unions, so their power sums
are sums of the corresponding entries in this vector.
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Grid & Columns $\times$ rows & Occurrences per slope\\\midrule
$C_H\times R_L$ & $(m+1)\times m$ & $m$ (minority)\\
$C_L\times R_H$ & $m\times(m+1)$ & $m$ (minority)\\
$C_H\times R_H$ & $(m+1)\times(m+1)$ & $m+1$ (majority)\\
Full empty grid & $(2m+1)\times(2m+1)$ & $2m+1$ (both colours)\\
$C_L\times R_L$ & $m\times m$ & $m+1$ (majority)\\\bottomrule
\end{tabular}
\end{center}
The table gives the monomial multipliers for the equations used as
pivots, including the weight-five specialization used below. A dash
means that no pivot is taken from that grid. The low majority grid
contributes no pivots.
\begin{center}\small
\begin{tabular}{@{}cllll@{}}\toprule
Weight & $C_H\times R_L$ & $C_L\times R_H$ & $C_H\times R_H$ & Full grid\\\midrule
2 & $y,x$ & $x$ & $1$ & ---\\
3 & $y^2,xy$ & $y^2,xy$ & $y,x$ & $y,x$\\
4 & $y^3,xy^2,x^2y$ & $xy^2,x^3$ & $y^2$ & ---\\
5 & $y^4,xy^3,x^2y^2,x^3y$ & $y^4,xy^3$ & $y^3,xy^2$ & ---\\\bottomrule
\end{tabular}
\end{center}
At weight two the free moments are those of $R_L,S_{\rm min},D_{\rm maj},S_{\rm maj}$.
At weight four they are those of $D_{\rm maj},S_{\rm maj}$. The pivots
determine all eight moments at weights three and five.
The coefficients of the eight unknowns are independent of all lower moments. In the lower moments substitute $d_y^2=d_x^2-h_x^2+h_y^2$ from the preceding section. Elimination at weights two, three and four uses minor determinants
\[
\begin{gathered}
 \frac{T^2}{16(T+1)(2T-1)},\quad
 \frac{-T^5}{729(T+1)(2T-1)^4(4T-1)^2},\\[3pt]
 \frac{T^3(2T+1)^2}{512(T+1)^2(T+2)^2(2T-3)^2(2T-1)^2}.
\end{gathered}
\]
All are nonzero for $T\ge2$. At weight four the $x^2$ equation on $C_H\times R_H$ and the unmultiplied equation on $C_L\times R_L$ give the following residuals, both of which vanish.
\[
-\frac{4(T+1)}{(2T+1)^2}B(h_x^2-d_x^2),\qquad
\frac{4T(T+1)}{(2T+1)^2}B a_xa_y.
\]
These are the two restrictions on $B$ above. We will also use the
weight-four equation from $y^2P$ on the full grid. Denote its residual
after elimination by $\mathcal E_4$ (remainder index 5 in the checker).
The symbolic checker (\file{code/frame/check_odd_half_moments.py}) constructs the displayed system, checks the determinants, and verifies both right sides without specializing $T$.

\subsection{The shared mean and the edge of the board}\label{hb:odd-half-frames:the-shared-mean-and-the-edge-of-the-board}

\begin{gridlemma}[Shared-mean axis]\label{lem:shared-mean-axis}
Suppose $|h_x|\ne|h_y|$, and transpose to put the shared mean on the column axis, so $a_x=0$. There is exactly one such axis. Its common mean, in the board coordinates $0,\ldots,2k-1$, is one of $k-1,k$. The high empty columns together with one additional coordinate outside the board are symmetric about this mean. The low empty columns are already symmetric. When high empty coordinates are even, the common mean is $k$, column zero is high and empty, and the additional coordinate is $2k$.
\end{gridlemma}

\begin{proof} Keep the origin at the minority means. Write $F,G$ for the minority difference and sum root polynomials. In addition to the two fourth-degree expressions above, the $xy$ equation on the high square gives
\[
-\frac{T+1}{2(2T+1)^2}B\big((2T+1)(p_2(D_{\rm maj})-p_2(S_{\rm maj}))+4a_xa_y\big)=0 .
\]
Thus the majority second label moments agree. The minority second label moments agree by zero covariance. The first moments of $F$ and $G$ agree because the minority column sum is zero. Substitution of $d_x=-h_x$, $d_y=\pm h_y$ and $p_2(D_{\rm maj})=p_2(S_{\rm maj})$ into the eight solved third moments gives
\[p_3(C_H)=h_x^3,\qquad p_3(D_{\rm min})=p_3(S_{\rm min}),\qquad p_3(D_{\rm maj})=p_3(S_{\rm maj}).\]
The symbolic checker also verifies these substitutions.

Apply Lemma~\ref{lem:augmented-column-reflection} with $H=C_H$, $Y=R_L$,
$h=h_x$ and the two minority label multisets. The moment identities just
proved give $F=G$ and $Z=-Z$ for $Z=C_H\mathbin{\dot\cup}\{-h_x\}$.

The row and column coordinates of every minority diagonal target can now be reflected in the column axis since $F=G$. In particular $(C_L\cup(-C_L))\times R_H$ is covered. The grid bound gives $|C_L\cup(-C_L)|\le m$, hence $C_L=-C_L$. Also $h_x\ne0$ since it is $2k$ times the board midpoint $\tau$ in the centred coordinates and that midpoint is a half-integer. As $-h_x\in Z$, symmetry puts $h_x$ among the actual high empty columns. The board has radius $k-1/2$, so
\[ (2k-1)|\tau|=|h_x-\tau|\le k-1/2 .\]
Thus $|\tau|=1/2$ and $|h_x|=k$. If the two colours also shared their row mean, the transposed conclusion would give $|h_y|=k$, a contradiction. When the high columns originally have even indices, the common mean is odd as already shown. Of $k-1,k$ only $k$ is odd. It gives $\tau=-1/2$, with original column zero the unmatched high index.
\end{proof}

\subsection{The extended rectangle}\label{hb:odd-half-frames:the-extended-rectangle}

\begin{gridlemma}[Extended rectangle]\label{lem:odd-extended-rectangle}
Suppose $m\ge8$ and $|h_x|\ne |h_y|$. The two diagonal families of each colour coincide in the centred coordinates. On the unshared axis $h_y/k$ is an odd integer of absolute value at least three.
\end{gridlemma}

\begin{proof} Take $x$ as the unique shared-mean axis. We have $a_x=0$, $a_y=2h_y\ne0$. The quantity $d_y=a_y-h_y=h_y$ is integral: it is the difference of the original majority and high coordinate sums, since those sets both have $m+1$ entries. If $t_y$ is the minority row mean, then $mt_y$ and $(m+1)t_y=\sum R_H^{\rm original}-h_y$ are both integers, so $t_y$ is integral as well.

The majority difference and sum moments also agree in degree four. In the coefficient system above, specialize $d_x=-h_x$, $d_y=h_y$ and $p_2(D_{\rm maj})=p_2(S_{\rm maj})$ before eliminating weight five. The selected minor has determinant
\[
\frac{T^6(T-3)(T-1)(2T+1)^2}
{250000(T+1)^2(T+2)^2(2T-3)^4(2T-1)^4},
\]
nonzero for $T=m/2\ge4$. The checker (\file{code/frame/check_odd_half_moments.py}) reduces the $x^3$ equation on the high square to
\[
-\frac{(T+1)h_y}{2(2T-1)(2T+1)}
\big(p_4(D_{\rm maj})-p_4(S_{\rm maj})\big)=0 .
\]
The two majority root polynomials therefore agree in their first four coefficients by the preceding section and Newton's identities.

Write $g=m+1$ for their odd degree. Deleting the unmatched index $h_x$ from $C_H$ leaves a symmetric set of size $g-1$. Its grid with $R_H$, of size $g$, is covered by the majority. If the first differing coefficient of the two label polynomials were at depth $r\ge5$, antisymmetrizing in $x$ would force the odd coefficients of $(1-z)^{g-r}(1+z)^g$ to vanish at $g-4$ and $g-2$. Both exponents lie between $g+1-r$ and $g-2$, the admissible interpolation range on this grid, contradicting Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}). Thus the majority difference and sum multisets agree too.

Both colours' diagonals are now invariant under column reflection. Hence their union covers $X\times R$ with $X=C\cup(-C)$ of size $k+1$ and $R$ the $k$ empty rows. The extreme columns are $\pm k$ and the row span is strictly less than $2k$. The $2k$ targets in the two extreme columns require $2k$ distinct diagonals and exhaust all queen diagonal occurrences. For each empty row $y$, the common full label set has exactly one of $y+k,y-k$. Either choice covers both targets on that row, and these pairs of choices are disjoint for different rows. Consequently the label sum minus the empty-row sum is $k$ times a sum of $k$ signs. The common label sum equals the sum of queen row coordinates; this shows that $d_y=h_y$ is an odd multiple of $k$. Since $|h_x|=k$ and $|h_y|\ne|h_x|$, in fact $|h_y|\ge3k$.
\end{proof}

\subsection{Excluding unequal absolute high sums}\label{hb:odd-half-frames:excluding-unequal-absolute-high-sums}

\begin{gridlemma}\label{lem:odd-signs}Let $n=4m+2$ with $4\mid m$ and $m\ge8$. In the surviving $(m+1,m)$ empty-line profile, a bichromatic half-size cover must satisfy $|h_x|=|h_y|$ and $|d_x|=|d_y|$.\end{gridlemma}

\begin{proof} Retain the conclusions obtained under the contrary assumption, and orient the shared axis so its origin is original column $k$. Write $h_x=-k$ and $h_y=kw$ for the odd integer $w$ with $|w|\ge3$. Let $l=l_x=l_y$, and let $b,f$ denote the square sums of one family of minority and majority labels respectively. The two families coincide within each colour. Set $T=m/2$. The $x^3y$ equation on $C_L\times R_H$ at weight five, in the same specialization, is the following product times $2h_y/(T^2(T+2)(2T-1)^2(4T+1))$:
\[
\big(m(m-1)h_y^2-(m-1)l-(T+1)b\big)
\big(2(2T-1)l+(2T^2-2T+2)b-T(2T-1)f\big)=0 .
\]
All low empty column coordinates have absolute value at most $k$, so $l\le mk^2$. For each low empty row $y$, the target $(-k,y)$ is in $C_H\times R_L$ and requires the unique label $y+\varepsilon_y k$, with $\varepsilon_y\in\{-1,1\}$. These labels are distinct by the extreme-column count above. The $m$ rows account for the entire minority pool. By Cauchy--Schwarz and equality of the low square sums,
\[ b\le l+2k\sqrt{ml}+mk^2\le 4mk^2.\]
Thus $(m-1)l+(T+1)b\le m(3m+3)k^2<9m(m-1)k^2\le m(m-1)h_y^2$. Only the second factor can vanish.

Put $Q=(T+1)(l+b/(2T-1))/T$. The cross-grid second-moment identity gives $v_x=Q-k^2$ and $v_y=Q-k^2w^2$. Since the difference and sum multisets coincide, the sum of $u^2+v^2$ over all queens is $b+f$. Each occupied row and column occurs once. The board midpoints in the centred coordinates are $-1/2$ and $3w/2$, since the sum of all coordinates on the row axis is $a_y+h_y=3kw$. Summing squares of $2k$ consecutive integers on each axis therefore gives
\[
 2Q-k^2(1+w^2)+2l+b+f=\frac{k(4k^2-1)}3+\frac{k(1+9w^2)}2 .
\]
The determinant of this equation and the remaining fifth-weight factor, taken in the order factor then board equation with unknowns $l,b$, is $-2(2T-1)^2$.

Substitute the resulting $l,b$ in the fourth-weight system. To state one of its equations compactly, define
\[
\begin{aligned}
\alpha={}&81(2T+1),\\
\beta={}&-18\bigl(256T^4+(144w^2+560)T^3+(422-6w^2)T^2\\
 &\hspace{5.2em}+(195w^2+133)T+21w^2+15\bigr),\\
V={}&(192w^2-256)T^3+(240w^2-304)T^2+(54w^2-118)T+15w^2-15,\\
\Delta={}&-15552\,T w^2(2T-1)^4 V .
\end{aligned}
\]
With these substitutions the full-grid residual $\mathcal E_4$ is
\[
\frac{T(4T+1)}{18(2T-1)^4(2T+1)(4T-1)}
\frac{(2\alpha f+\beta)^2-\Delta}{4\alpha}.
\]
The checker verifies the scaling, leading and linear coefficients and discriminant over $\mathbb Q(T,w)$. All divisors in these eliminations are nonzero for $T\ge4$. Since $w^2\ge9$, every coefficient of $V$ as a polynomial in $T$ is positive. Thus $\Delta<0$ and the displayed right side cannot vanish. This contradiction proves the lemma.
\end{proof}

\subsection{Identical row and column sets in the equal-sum case}\label{hb:odd-half-frames:identical-row-and-column-sets-in-the-equal-sum-case}

At the remaining orders $n\equiv2\pmod{32}$ orient the two high classes to be even. Write $E_i$ for the total of the empty indices on axis $i$ in the original coordinates and $U_i$ for the low-index sum. The low indices have even total and the high indices are even, so the two $d_i=k(2k-1)-2E_i$ have the same odd residue modulo four. Thus $|d_x|=|d_y|$ implies $d_x=d_y$, hence $E_x=E_y=E$. As $h_i=E-kU_i/m$, either $U_x=U_y$ or $2mE=k(U_x+U_y)$. In the latter case $k\mid E$.

\begin{gridprop}\label{prop:odd-equal-sum}
If $U_x=U_y$, the sets of empty rows and empty columns at each parity coincide in board coordinates. Each colour's difference labels form a multiset invariant under negation.
\end{gridprop}

\begin{proof} Centre the axes at their minority means, which are equal. The first moments of corresponding high and low sets agree, and $a_x=a_y$, so the difference labels of each colour have sum zero. Compare the five grid identities above to their transposes. Transposition exchanges the two high sets and the two low sets, negates the difference labels and preserves the sum labels. We show inductively that this transformation preserves each root multiset's moments.

At weight $r$ let $H,L$ stand for the differences between the corresponding column and row power sums, and $u,v$ for the changes in the minority and majority difference moments (zero at even $r$ and twice the moment at odd $r$). For a grid with $g$ labels per family put $c_j=[z^j](1-z^2)^g$ and $f_j=[z^j](1-z)^{g-r}(1+z)^g$. Given equality of all lower moments, comparison of interpolation with its transpose yields
\[c_{j+r}\,\Delta C+c_j\,\Delta R-f_j\,\Delta D=0,\]
where $(\Delta C,\Delta R,\Delta D)$ is $(H,-L,u)$ for high columns against low rows, $(H,-H,v)$ for the high square, and $(H+L,-H-L,u+v)$ for the full square. Here $j=|C|-1-a$ with $0\le a\le r-2g+|C|+|R|-2$. This is the single-new-moment part of the weight equation in the fourth-moment calculation. When a label family has already been identified by all power sums through its cardinality, its change is zero at every higher weight and its $f_j$ term is dropped.

For even $2\le r\le m$, use the high square $g=m+1$, $j=g-1$. Its equation is $(c_{j+r}-c_j)H=0$. At $r=2$ these coefficients have opposite signs; at higher even $r$ the first has strictly smaller magnitude. Thus $H=0$. The cross grid at $j=m$ then gives $L=0$.

For $r=3$ take the cross grid at $j=m,m-1$, the high square at $j=m$, and the full square at $j=2m$, in this order. After dividing each row by $(-1)^{\lfloor g/2\rfloor}\binom g{\lfloor g/2\rfloor}$, direct binomial expansion gives determinant
\[-\frac{3T^2}{2(2T-1)^2(4T-1)},\qquad T=m/2,\]
with columns $H,L,u,v$. This proves equality at degree three.

For odd $5\le r\le m+1$, first take the high square, $g=m+1$, at odd indices $j$. Its equations have columns $c_{j+r},-f_j$ for $H,v$. At $r=5$ the determinant for $j=g-2,g-4$, with the same binomial normalization, is $-5T(T+1)/(2(2T-1)(2T-3)(T+2))\ne0$. For $r\ge7$ the range contains the three successive odd indices $g-6,g-4,g-2\in[0,2g-r]$, so Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear independence. Thus $H=v=0$. In the cross grid, for $r\le m$, take $j=m-1,m-3$. Both are odd, so $c_j=0$, and $H=0$ already, leaving only $-f_j u=0$. By Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}), $(f_{m-3},f_{m-1})\ne(0,0)$, giving $u=0$. At $r=m+1$ the minority labels are already identified by Newton's identities. Finally $j=m$ in the cross grid gives $L=0$.

Newton's identities identify both pairs of axis sets, as well as the difference multisets and their negatives. The original column and row origins are the same, so the conclusion holds on the board.
\end{proof}

\subsection{Opposite centred high sums}\label{hb:odd-half-frames:opposite-centred-high-sums}

\begin{gridprop}\label{prop:odd-opposite-sum}
Suppose instead that $h_y=-h_x\ne0$ and $d_y=d_x=d$. Write $E$ for the common sum of the empty indices on each original board axis, and $e=E/k$. Then $e=k-1$, and the original empty row and column sets satisfy
\[R_H=2k-2-C_H,\qquad R_L=2k-2-C_L.\]
In particular reflecting the rows about the board midpoint changes the full empty-row set into the full empty-column set translated by one.
\end{gridprop}

\begin{proof} Start in minority-centred coordinates and abbreviate $l=l_x=l_y$, $b=p_2(S_{\rm min})$ and $f=p_2(D_{\rm maj})$. Put
\[\Phi=2(2T-1)l+(2T^2-2T+2)b-T(2T-1)f.\]
In the weight-four calculation, substitute $h_y=-h_x$ and $d_y=d_x$. The sum of the reduced right sides from the $y^2$ and $x^2$ equations on the full empty grid is
\[\frac{8d h_x\Phi}{(2T-1)(2T+1)(4T+1)^2}.\]
Since $d$ is an odd integer, $\Phi=0$. At degree three the same specialization gives
\[
\begin{aligned}
p_3(C_H)+p_3(R_H)=p_3(C_L)+p_3(R_L)
  &=\frac{2d(T+1)\Phi}{T(2T-1)(4T+1)},\\
p_3(S_{\rm min})&=-\frac{2d\Phi}{T(4T+1)} .
\end{aligned}
\]

Compare the minority grid $C_H\times R_L$ to the image of $C_L\times R_H$ under $(x,y)\mapsto(-y,-x)$. This transformation negates the sum labels and preserves the difference labels. The two inputs have matching first and second moments by the high-sum assumption and the second-moment theorem. The displayed equations prove matching third moments.

Suppose inductively that all lower moments agree. For $4\le r\le m$ let $H,L,S$ be the changes in the $r$th moments of the high coordinates, low coordinates, and minority sum labels, respectively. As in the preceding section, put $c_j=[z^j](1-z^2)^m$, $f_j=[z^j](1-z)^{m-r}(1+z)^m$. The cross-grid equations are
\[c_{j+r}H+c_jL-(-1)^j f_j S=0,\qquad m+1-r\le j\le m.\]
At even $r$, $S=0$. Take $j=m-2,m$. The ratios $c_{j+r}/c_j$ at these two indices have different magnitudes by the successive-binomial-coefficient formula, so $H=L=0$. At odd $r\ge5$ use $j=m-4,m-2,m$, all even, where $c_{j+r}=0$. Since $m\le 2m-r$ for $r\le m$, Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear independence of $(f_j)$ and $(c_j)$ on $\{m-4,m-2,m\}$. Thus $S=L=0$; at $j=m-1$ we then have $c_{j+r}\ne0$, giving $H=0$. At $r=m+1$ the two sum-label multisets already agree by Newton's identities. Taking $j=m-1$ in the cross-grid equation gives $H=0$. Hence the two centred high sets, and the two centred low sets, are negatives of one another. The minority sum-label multiset is symmetric as well.

Return to original board indices and write $t_x,t_y$ for the minority means. The empty coordinate sum on axis $i$ is $h_i+kt_i=E$. Hence $t_x+t_y=2E/k=2e$. Since $mt_x,mt_y$ are integers and $\gcd(2m,k)=1$, we get $k\mid E$. The high-coordinate sum on either axis is even, and the sum of $m$ odd low coordinates is even; thus $e$ is an even integer. In board coordinates the reflected row sets are $2e-C_H,2e-C_L$, respectively.

In minority-centred coordinates the full empty grid now has the form $X\times(-X)$, $|X|=k$. It is invariant under $(x,y)\mapsto(-y,-x)$. When a target needs a sum diagonal, its reflected target needs the opposite sum label on account of their common difference. Consequently the grid remains covered after keeping only the distinct sum labels present together with their negatives. Zero must occur among them: otherwise the $k$ points $(x,-x)$ would require $k$ distinct difference labels, all from the single colour of the raw board antidiagonal $x+y=2e$. Each colour has at most $m+1<k$ queens. Thus the retained sum set has odd size. Its size is at most $k-2$, since size $k$ would make the sum of all occurrences zero, whereas it equals $a_x+a_y=2d\ne0$. The square perimeter has $4k-4$ targets, requiring at least $2k-2$ distinct lines. It follows that exactly $k-2$ sum labels were kept and all $k$ difference labels are distinct.

After removing one occurrence of each retained sum label, the two remaining occurrences total $2d$. Each lies in an interval of radius $2k-1$ about $\varepsilon=2k-1-2e$, since these are board sum labels translated by $t_x+t_y=2e$. Moreover $d=k(2k-1)-2E=k\varepsilon$. The mean of the two discarded occurrences is $d$, so $(k-1)|\varepsilon|\le2k-1$. Since $k>2$ and $\varepsilon$ is odd, $|\varepsilon|=1$. Of the possibilities $e=k-1,k$, only $k-1$ is even.
\end{proof}
\subsection{Residues modulo four at orders \texorpdfstring{$16l+2$}{16l+2}}\label{hb:odd-half-quarters}

Let $n=16l+2$, $l\ge2$, and put $h=2l$, $m=2h$ and $k=2m+1$. Suppose $k$ queens of both colours dominate the board. Reflect the axes independently so that the larger parity class of empty rows and columns in each case is even in board coordinates $0,\ldots,n-1$. The \HBref{hb:odd-half-frames:the-cross-grids}{cross-grid reduction} gives $m+1$ high (even) and $m$ low (odd) empty coordinates on each axis. The minority has $m$ queens, the majority $m+1$, and each occupied row and column occurs once.

Write $c_i,r_i,d_i,s_i$ for counts modulo four of empty columns, empty rows, queen difference occurrences and queen sum occurrences. The only possible counts satisfy
\[c_1=c_3=r_1=r_3=d_1=d_3=s_1=s_3=h.\]
Each axis pair in a row of the table may be combined with either label pair in that row. The complementary even counts are determined by the totals $2h+1$.

\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Parity of $l$ & $(c_0-h,r_0-h)$ & $(d_0-h,s_0-h)$ \\\midrule
Even & $(0,0)$ or $(1,1)$ & $(-1,2)$ or $(1,0)$ \\
Odd & $(0,1)$ or $(1,0)$ & $(0,1)$ or $(2,-1)$ \\
\bottomrule\end{tabular}
\end{center}

\paragraph{Finite enumeration.}\label{hb:odd-half-quarters:a-fixed-enumeration-for-all-orders}

On each high-by-low grid there are $2h+1$ high and $2h$ low coordinates. If both axes in a high-by-low grid are confined to single residues there are at most $3h$ useful occurrences, against a perimeter lower bound $4h-1$. The $h$ minority queens of the target column parity can contribute both labels or neither, while the other $h$ can contribute only one: the sum label minus the difference label is twice the column index, which differs by $2$ modulo four from twice the target column index. If just one axis is confined to a single residue, the two disjoint label pools together need at least $6h-3$ occurrences, exceeding $4h$. Thus all residue grids are nonempty. In the high-column and low-row grid write $u=c_0-c_2$ and $v=r_1-r_3$.
Each of the two complementary pairs of diagonal residues covers two opposite cells.
Summing their larger perimeter requirements gives
\[
 4h\ge 4h-3+\tfrac12(|u+v|+|u-v|)=4h-3+\max(|u|,|v|).
\]
Thus the two high counts differ by at most three and the low counts by at
most two, since their difference is even. Transposition gives the bounds
on the other cross grid. Since the high counts total $2h+1$ and the low counts total $2h$, each axis has counts $(h+a,h+b,h+1-a,h-b)$ with $-1\le a\le2$, $-1\le b\le1$.

On any residue cell with $c,r\ge2$ empty coordinates and $d,s$ available occurrences, the perimeter bound requires $d+s\ge c+r-2$. At equality Lemma~\ref{hb:binomial-duality} gives the parity conditions for $|c-r|\in\{0,1,2,3\}$ (noting that $|c-r|=3$ here occurs only with sizes $h-1,h+2$, for which $p=h-2$ is even). All these tests depend only on the offsets of the four counts from $h$.
To bound the label search, every useful pool on a cell needs at least $2h-4$ occurrences. In a colour of size $2h+u$, $u=0$ or $1$, write its two difference counts as $h+v,h+u-v$ and its two sum counts as $h+w,h+u-w$. All four pairings occur. Adding the two bounds involving $h+v$ gives $2v+u\ge-8$; applying the same argument to its complement and to the sums puts $v,w$ in $[-5,6]$.

The checker (\file{code/frame/check_odd_half_quarters.py}) enumerates these offsets. On the minority cells the tests force the odd counts displayed above. In each queen parity block, index the rows of its $2$-by-$2$ table by column residue and its columns by row residue, with the smaller residue first on each axis. The main-diagonal count is the sum of the two entries with matching indices. Both mixed queen parity blocks therefore have $h$ queens with $l$ on the main diagonal of their $2$-by-$2$ residue table. The other two blocks have sizes $h$ (even/even) and $h+1$ (odd/odd). If $d_0=h+v,s_0=h+w$, their main-diagonal counts are $(h+v+w-1)/2$ and $d_0-(h+v+w-1)/2$, respectively. In a block with total $N$, first column and row counts $x,y$, and main-diagonal sum $q$, integrality of the corner requires $x+y+q-N$ even. On each axis the four board residue counts are $(2h+1,2h+1,2h,2h)$. Subtracting the corresponding empty counts gives the occupied margins. Finally equality in Lemma~\ref{hb:grid-bound} on the two cross grids equates each minority coordinate sum to the corresponding low empty sum, which is $0$ modulo four. The checker enumerates the parities of the four free block margins and imposes these equalities. All resulting tests depend only on $l\bmod2$. The representatives $l=2,3$ therefore give the table for every $l\ge2$.
\subsection{Symmetry of the low coordinates}\label{hb:remaining-odd-half:symmetry-of-the-low-coordinates}

Use the identical grid obtained in Section~\ref{hb:remaining-odd-half}
by reflecting the row coordinate if required. On either axis write $A,F$ for the two even residue classes of sizes $h+1,h$ and $B_1,B_2$ for the two odd classes of size $h$. Set $H=A\cup F$ and $L=B_1\cup B_2$. Translate both axes by the mean $t$ of $L$. Residue names below refer to the classes before this translation. For $i=1,2$ write $D_i,S_i$ for the two label multisets covering $A\times B_i$, and put $i'=3-i$. The very same pair $D_i,S_i$ covers $F\times B_{i'}$ since shifting both axis residues by two preserves the label residues. Also $D_2=-D_1$ since the two difference residues are opposites. Translating the axes equally preserves that relation.

For any grid of size $(g+1)\times g$, $g$ even, covered by $g$ labels of each slope, pair the two label lists arbitrarily as coordinates $u=(s-d)/2,v=(s+d)/2$. The mean of $v$ equals the mean of the shorter axis by the \HBref{hb:grid-bound}{grid mean identity}. Also $\operatorname{Var}(D)=\operatorname{Var}(S)$. To see this, centre at the virtual coordinate means and delete any column to obtain a $g\times g$ square of target coordinates. In the leading-coefficient interpolation identity at exponents $(g-1,g-1)$, the top term $(y^2-x^2)^g$ contributes zero since the short axis has sum zero. The degree $2g-1$ term vanishes by centring. The degree $2g-2$ mixed term is $4xy(y^2-x^2)^{g-2}\sum uv$, with nonzero coefficient at those exponents. Thus the covariance is zero, which is the stated equality of variances.

Apply this to $A\times B_i$ and to $H\times L$. The four smaller label variances are equal because $D_2=-D_1$. Put $b=\mathrm{mean}(B_1)$, so $\mathrm{mean}(B_2)=-b$, and let $v=\mathrm{mean}(D_1)$. The complementary difference mean is $-v$ and the sum means are $2b-v,v-2b$. The full two label variances agree. Subtracting the common within-class variance gives $v^2=(2b-v)^2$. Thus $b=0$ or $v=b$.

Reflect the ordinate in zero. If $b=0$, compare each small grid with its own reflection. Otherwise compare $A\times B_i$ with the reflection of $A\times B_{i'}$ and use the corresponding exchange on the grids with column set $F$. Write $\sigma$ for the identity or exchange chosen this way. For the pool $D_i,S_i$ the comparison pool is $-S_{\sigma(i)},-D_{\sigma(i)}$. The row means agree in each comparison, as do the label means by the preceding alternatives. The label second moments agree since their variances agree.

Here are the interpolation details proving agreement in all degrees. For a fixed column set, compare two coverings of a grid by $g$ labels of each family with $g$ row coordinates. Suppose all corresponding moments below degree $r$ agree. Write $Y,U,V$ for the changes in the degree-$r$ power sums of the rows, differences and sums. Put
\[
c_j=[z^j](1-z^2)^g,\qquad f_j=[z^j](1-z)^{g-r}(1+z)^g.
\]
The comparison equations are
\begin{equation}\label{eq:odd-low-compare}
c_jY=f_j\big(U+(-1)^j V\big).
\end{equation}
For $g+1$ columns they hold for $g+1-r\le j\le g$, and for $g$ columns for $g+1-r\le j\le g-1$. Indeed multiply the diagonal polynomial by $x^ay^{r-e-a}$, where $e=1$ or $2$ respectively and $0\le a\le r-e$. Apply the two leading-coefficient interpolation functionals; $j$ is the number of columns minus $1+a$. Products of lower moments cancel. The row contribution uses the term $p_r/r$ in the complete homogeneous symmetric polynomial of degree $r$, while a root polynomial contributes $-p_r/r$. The column set is fixed. This gives \eqref{eq:odd-low-compare}, as in \eqref{hb:moment-equation}.

At degree two, $j=h$ on each $A$ grid shows equality of the row second moments, since $U=V=0$. At degree three, $j=h-1$ gives $U_i=V_i$ in each pool. The corresponding coefficient $f_{h-1}$ is nonzero by expanding $(1-z^2)^{h-3}(1+z)^3$. Comparing $j=h-2$ on the $A$ and $F$ grids for the same pool shows that the two row changes are equal, say $Y$. For even $g$, at $j=g-2,g$ the ratio $f_j/c_j$ for $r=3$ equals
\[q_g=-\frac{g+2}{4(g-1)}.\]
Thus $Y=2q_h U_i$ for either pool and $U_1=U_2=U$. Now compare the full $H\times L$ grid with its ordinate reflection. Its row change is $2Y$ and each label change is $2U$, by addition of the constituent power sums. Equation \eqref{eq:odd-low-compare} gives $2Y=4q_{2h}U$. Since $q_{2h}\ne q_h$, all third-moment changes vanish.

At $4\le r\le h$, apply \eqref{eq:odd-low-compare} on each $A$ grid. Some odd index has $f_j\ne0$ since the range $[h+1-r,h]$ contains two successive odd indices in $[0,2h-r-1]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}) applies. Hence $U=V$. On the even indices the vectors $(f_j)$ and $(c_j)$ are linearly independent: for $r=4$, the ratio $f_j/c_j$ at $j=g$ minus that at $g-2$ is $(g+1)/((g-3)(g-1))\ne0$; for $r\ge5$, the interval contains an interior even triple $\{j-2,j,j+2\}\subset[0,2g-r]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear independence. Thus \eqref{eq:odd-low-compare} forces $U=V=Y=0$ at every remaining degree.

All compared multisets have $h$ roots, so Newton's identities give $B_i=-B_{\sigma(i)}$ and $D_i=-S_{\sigma(i)}$. Consequently $L=-L$ and the two full minority label families agree and are symmetric, using $D_2=-D_1$. Since reflection in $t$ takes odd board indices to odd board indices, $t$ is integral. The minority labels are odd.
\subsection{Exclusion of a symmetric hull with one extra high coordinate}\label{hb:concentric-axes}\label{hb:concentric-axes:the-two-possible-spacings}

Let $m\ge16$ be divisible by eight and suppose $n=4m+2$ admits the cover under consideration. Suppose about integral axis origins that the low sets coincide and are symmetric, the reflected high hulls both have $m+2$ coordinates of the opposite parity, and the $m$ minority labels form one symmetric set for the two families. Suppose the origins on the original two axes have the same parity, so the minority labels are odd. Write $B=\max L$ and $A$ for the radius of one high hull. Apply Lemma~\ref{lem:symmetric-wide-descent} to this hull against the low set $L$. It gives $\delta=A-B>0$ and the following positive minority labels and axis coordinates.
\[
P=\{\delta,3\delta,\ldots,(m-1)\delta\},\qquad
L=\{\pm(p-A):p\in P\},\qquad
H^*=\{\pm A\}\cup\{\pm(p-B):p\in P\}.
\]
In particular $\delta=\min P$ is the same on both axes, and so is $H^*$. Each minority coordinate, half the sum or difference of two odd multiples of $\delta$, is divisible by $\delta$. The $m$ distinct minority columns and $n=4m+2$ give $m\le\lceil n/\delta\rceil$. Since $\delta$ is positive and odd, it is 1 or 3.

If $\delta=3$, the radius $A$ cannot be divisible by three. Otherwise $B$ and all $m+1$ high empty columns would also be divisible by three, besides the $m$ distinct minority columns. The high hull splits equally between residues 1 and 2 modulo three, so both residues occur on both high axes after one omission. Write $d_i,s_i$ for the distinct majority labels by residue modulo three. Sum the four perimeter inequalities on the high-by-high grids with axis residues in $\{1,2\}$. Their right sides total $4(m+1)-8=4m-4$, while the left sides total $\sum(d_i+s_i)+d_0+s_0$. This gives $d_0+s_0\ge2m-6$. A majority queen contributes at most once unless both its coordinates are multiples of three. There are at most $\lceil n/3\rceil-m$ such columns available. Thus $2m-6\le1+\lceil(4m+2)/3\rceil$, impossible for $m\ge16$.

\paragraph{Unit spacing.}\label{hb:concentric-axes:the-interval-case}

Let $\delta=1$. The averages of pairs of positive labels, allowing equal labels, include every integer in $[1,m-1]$. Neither $A$ nor $B$ can be such an average, since this would repeat one of the coordinates in the formulas for $L$ or $H^*$. Hence $B\ge m$. Put $p=A-m\ge1$ and $I=[p,p+m]\cap\mathbb Z$. On each axis the full empty set is $I\cup(-I)$ with one index deleted. Indeed, on the positive side the high hull is $p,p+2,\ldots,A$ and the low set is $p+1,p+3,\ldots,A-1$. The two axes may omit different indices.

The minority coordinates are bounded by $m-1$ in absolute value. Consequently their $m$ distinct columns belong to $[-p+1,p-1]$ together with at most the one deleted point. Hence $2p\ge m$.

Let $K=\{-m,-m+2,\ldots,m\}$ and let $a,b$ count its missing difference and sum labels respectively. There are at most $a$ majority difference occurrences outside $K$, and at most $b$ majority sum occurrences outside $K$. For a missing difference of magnitude $r\le m$, the two squares $I^2,(-I)^2$ supply $2(m+1-r)$ distinct sum labels before the deletions. Removing one column and one row loses at most two. All these sums have magnitude at least $2p+r$. If $r=0$ and $2p=m$, at most two are in $K$, still forcing at least $2m-2>m+1$ majority sums outside $K$. Thus zero cannot be missing. The same argument for a missing sum uses $I\times(-I)$ and $(-I)\times I$, with disjoint positive and negative differences. We obtain
\[
 b\ge 2(m-|d|)\quad (d\in K\text{ missing as a difference}),\qquad
 a\ge 2(m-|s|)\quad (s\in K\text{ missing as a sum}).
\]
If $a>0$, some missing magnitude is at most $m-2\lfloor(a-1)/2\rfloor$. Thus $b\ge2a-4$, which also holds at $a=0$. Likewise $a\ge2b-4$. It follows that $a,b\le4$ and every missing magnitude is at least $m-2$.

We now discard at most eight majority queens. The remaining queens have
bounded diagonal labels, giving an upper bound on their coordinate
square sum. Their distinct columns and rows give a conflicting lower bound.

Let $q_D\le a$ and $q_S\le b$ count the majority queens whose difference or sum label, respectively, lies outside $K$. Let $q$ count the majority queens with at least one label outside $K$. Then $q\le q_D+q_S\le a+b\le8$. Retain all $m$ minority queens and those majority queens whose two labels belong to $K$. These $N=2m+1-q$ queens all have both labels in $[-m,m]$. Among the $m+1-q_D$ majority differences in $K$, all $m+1-a$ present members of $K$ contribute one occurrence each, leaving $a-q_D\ge0$ additional occurrences of square at most $m^2$, while each of the $a$ absent members removes at least $(m-2)^2$. Add the $m$ odd minority differences once each. Discarding from the counted majority differences those belonging to queens whose sum lies outside $K$ can only decrease the square sum. Thus
\[
 \sum t^2\le \sum_{i=-m}^m i^2+a\bigl(m^2-(m-2)^2\bigr)-q_Dm^2
\]
over these $N$ queens, and the same bound with $b,q_S$ holds for $\sum s^2$. Averaging the two bounds via $2(x^2+y^2)=(y-x)^2+(y+x)^2$ and using $a+b\le8$ and $q_D+q_S\ge q$ yields
\[
 \sum(x^2+y^2)\le \sum_{i=-m}^m i^2+16(m-1)-\frac{q}{2}m^2.
\]
On the other hand, distinct integer coordinates on both axes give $\sum(x^2+y^2)\ge N(N^2-1)/6$, using the $N$ closest integers to zero on each axis. Six times the difference between the lower and upper bounds is
\[
 F_q(m)=4m^3+(6-9q)m^2+\bigl(6(q-1)^2-100\bigr)m+(1-q)^3-(1-q)+96.
\]
For $m\ge16$ and $0\le q\le8$, we have $\partial F_q/\partial q=-9m^2+12(q-1)m-3(q-1)^2+1<0$, so $F_q(m)\ge F_8(m)$. Writing $t=m-16\ge0$,
\[
 F_8(m)=4t^3+126t^2+1154t+2352>0.
\]
The checker \file{code/frame/check_odd_half_symmetry.py} verifies the identity $F_q(m)=6(\mathrm{lower}-\mathrm{upper})$, the derivative sign, and the expansion of $F_8(m)$. This contradiction excludes the remaining spacing and thus the enlarged high hull.
\subsection{Square sums with two excess labels}\label{hb:shifted-axes}

\begin{gridlemma}[Square sums with two excess labels]\label{lem:shifted-axes} Let $g\ge5$ be odd, and let $X$ be a set of $g$ real coordinates summing to zero. Suppose that $D,S$ are sets of $g-2,g$ real labels respectively, each summing to zero, and that every $(x,y)\in X\times X$ satisfies $y-x\in D$ or $y+x\in S$. Write $A_2=\sum_{a\in A}a^2$. Then
\begin{equation}\label{eq:odd-one-square}
 S_2=\frac{4}{g+1}X_2+\frac{g}{g-2}D_2.
\end{equation}
\end{gridlemma}
\begin{proof} Let $L$ take the coefficient of degree $g-1$ in the remainder modulo $\prod_{x\in X}(T-x)$. Its values on degrees $g-1,g,g+1$ are $1,0,X_2/2$, since $\sum X=0$. Form the polynomial
\[P(x,y)=\prod_{d\in D}(y-x-d)\prod_{s\in S}(y+x-s).\]
The value of $L_xL_y(x^2P)$ is zero by coverage and interpolation. Each root polynomial has second coefficient zero and third coefficient equal to minus half the square sum of its roots. Put $j=g-3$ and
\[
 c_i=[z^i](1-z)^{g-2}(1+z)^g,\quad f_j=[z^j](1-z)^{g-4}(1+z)^g,\quad b_j=[z^j](1-z^2)^{g-2}.
\]
Multiplying the interpolation identity by two gives
\[
 (c_j+c_{j+2})X_2-f_jD_2-b_jS_2=0.
\]
Indeed the highest homogeneous part of $x^2P$ can contribute only at bidegrees $(g-1,g+1)$ and $(g+1,g-1)$, since $L(T^g)=0$. Its part two degrees lower contributes only at $(g-1,g-1)$.

Write $g=2m+1$, so $b_j=(-1)^{m-1}\binom{2m-1}{m-1}\ne0$. Expanding $(1-z^2)^{2m-1}(1+z)^2$ gives $c_{j+2}=0$ and $c_j/b_j=2/(m+1)$. Expanding $(1-z^2)^{2m-3}(1+z)^4$ gives
\[
\frac{f_j}{b_j}=
\frac{\binom{2m-3}{m-1}-6\binom{2m-3}{m-2}+\binom{2m-3}{m-3}}{\binom{2m-1}{m-1}}
=-\frac{2m+1}{2m-1},
\]
where binomial coefficients with negative lower index are zero. Substitution proves \eqref{eq:odd-one-square}. \end{proof}
\section{Why the two colours occur equally often}\label{hb:unequal-colours}

We prove Lemma~\ref{lem:quarter-count}, with $n=4m$.

Weakley allows the two colour counts $m-1,m+1$ as well as $m,m$ \cite[Proposition~11]{Weakley}. Neuhaus discusses equal counts for $4\mid n$ and $n\ge14$ \cite[Lemma~4.4]{Neuhaus}. The integrality condition $n/8-1/2\in\mathbb Z$ at the end of that argument still allows $n\equiv4\pmod8$. We treat this case explicitly, starting with the parity-grid restriction.

\begin{gridlemma}[Unequal colour counts when four divides $n$]\label{hb:unequal-split}
Suppose a board of order $n=4m$ admits a half-size cover using both colours in unequal numbers. Then $m\equiv1\pmod4$, the colour counts are $m-1$ and $m+1$, and the queens occupy distinct rows and distinct columns.
\end{gridlemma}
\begin{proof}
Partition the empty columns and rows into parity classes $C_0,C_1$ and
$R_0,R_1$. Choose the names so the minority covers the two grids with
different subscripts. Put $c_i=|C_i|$, $r_i=|R_i|$ and set
$a_i=\lceil c_i/2\rceil$, $b_i=\lceil r_i/2\rceil$. If one column parity has no empty column, all $2m$ queens occupy that parity and all $2m$ columns of the opposite parity are empty. Both row parities must have an empty row, since the queens use both colours. Covering the $2m$ empty-column targets in one empty row of each parity takes at least $m$ queens of each colour, contrary to the unequal counts. Thus all four sets are nonempty by transposition.

Write $d\le m-1$ for the minority size. Summing Lemma~\ref{hb:grid-bound} on its two grids gives
\[2m\le a_0+a_1+b_0+b_1\le 2(d+1)\le 2m.\]
Both axes have at least $2m$ empty lines. Since $a_0+a_1=b_0+b_1=m$, each axis has exactly $2m$ empty lines and all $c_i,r_i$ are even. Thus each occupied line holds one queen. Equality also gives $d=m-1$ and $a_0+b_1=a_1+b_0=m$, hence $a_i=b_i$ and $c_i=r_i$.

The two cross parity classes contain equal numbers of minority queens, since the numbers of queens in the index-0 column and row parities agree and the majority contributes equally to both. Thus $m$ is odd and each cross class has $(m-1)/2$ queens. The majority grid bounds $2a_i\le m+2$, together with $a_0+a_1=m$, give $\{c_0,c_1\}=\{m-1,m+1\}$. Apply Lemma~\ref{hb:grid-bound} to the minority grid with $m-1$ empty columns. The sum of the minority column coordinates equals the sum of these $m-1$ empty coordinates, which is even. Exactly $(m-1)/2$ minority queens have odd column coordinate. Therefore $m\equiv1\pmod4$, as required.
\end{proof}

Suppose to the contrary that the two colours occur in unequal positive numbers. Put $k=n/2$. Lemma~\ref{hb:unequal-split} gives $m=2h+1$ with $h$ positive and even. There are $2h$ minority queens and $G=2h+2$ majority queens, with $n=8h+4$. All occupied rows and columns are distinct. On each axis there are $G$ empty indices in one parity class (called high) and $2h$ in the other (low). The minority queens are on the two cross parity classes, with $h$ in each. We exclude the resulting two minority grids by determining their allowed diagonal labels.

\subsection{The two minority rectangles}\label{hb:unequal-colours:the-two-minority-rectangles}

Write $X_H,X_L,Y_H,Y_L$ for the four sets of empty indices. Choose the largest odd distance $d$ between two empty indices, over both axes. Two empty columns at this distance contain one minority-colour target in each of the $k$ empty rows, since the columns have opposite parity. The $4h=k-2$ minority diagonal occurrences must cover all $k$ targets. A line can hit two of them only if their rows are distance $d$ apart, and each such pair offers only one common diagonal for its two minority-colour targets. At least two row pairs must therefore be at distance $d$. Starting with rows gives the transposed assertion. Consequently both axes attain $d$, and both attain it with at least two pairs.

In each axis these pairs can only run from the smallest high index to the largest low index or vice versa. Both distances equal $d$. Thus the midpoints of the high and low intervals on that axis coincide. Each midpoint is integral since both endpoints of either interval have the same parity. Take these midpoints as the coordinate origins. Denote the radii of $X_H,Y_L,X_L,Y_H$ by $A,B,C,D$, respectively. In particular $A+C=B+D=d$.

Consider $X_H\times Y_L$. Its boundary contains $2G+4h-4=8h$ targets. Each of the $4h$ minority diagonal occurrences covers at most two, so all cover two and each target is hit once. If $A<B$, the two horizontal sides need $2G>4h$ labels. If $A=B$, only the two corner-to-corner diagonals can meet both horizontal sides, giving at most $4h+2<2G$ hits there. Therefore $A>B$. Transposing yields $D>C$. Put $\delta=A-B=D-C>0$.

Every minority diagonal hits exactly one vertical side of the wide rectangle and exactly one horizontal side of the tall rectangle. All labels within each family are distinct, and their absolute values are at least $\delta$. The upper right corner of the wide rectangle needs a label of absolute value $\delta$, since its other diagonal is tangent and has no second boundary target.

In fact the occupied minority sum and difference labels are the same set, invariant under negation. To see this, write a line as $y+\sigma x=l$, with $\sigma=\pm1$. At its horizontal-side hit on the tall rectangle its column is

\[x=\sigma\,\operatorname{sgn}(l)(|l|-D).\]

At its second boundary hit on the wide rectangle, on a horizontal side away from the extreme columns, its column is $x'=\sigma\,\operatorname{sgn}(l)(|l|-B)$. Join these two columns by one edge for each occupied line. The vertex sets are $X_L$ and $X_H\setminus\{\pm A\}$. Every vertex has degree two, from its two horizontal-side targets. The underlying simple graph is a subgraph of disjoint paths on the integer line: the parity classes are disjoint, and all edge lengths are $|D-B|>0$. At a leaf the unique edge must be doubled, saturating its neighbour. It follows that every component consists of one doubled edge.

The two labels at a vertex of $X_L$ have opposite signs, since their tall-rectangle hits are on opposite sides. They have equal $\sigma\operatorname{sgn}(l)$ since both go to the same $x'$, hence equal absolute value and opposite slopes. Thus the sum-label set is the negative of the difference-label set. Transposition preserves sum labels and negates difference labels, and exchanges the two rectangles, giving equality of the two label sets as well.

Write their common set as $\pm K$ for a set $K$ of $h$ positive integers of the parity of $\delta$, with $\min K=\delta$. The side-hit formulas and their transposes give

\[
\begin{aligned}
X_H&=\{\pm A\}\cup\{\pm(r-B):r\in K\},&
Y_L&=\{\pm(r-A):r\in K\},\\
Y_H&=\{\pm D\}\cup\{\pm(r-C):r\in K\},&
X_L&=\{\pm(r-D):r\in K\}.
\end{aligned}
\]

Each expression has the full stated cardinality, so none of its displayed coordinates coincide. In particular, every empty index set is symmetric, and the two minority coordinate sums are zero.

In fact the diagonal labels form an arithmetic progression,
\[K=\{\delta,3\delta,\ldots,(2h-1)\delta\}.\]
For any $r\in K$, the target $(\delta-B,r-A)$ lies in $X_H\times Y_L$. Its two absolute diagonal labels are $|r-2\delta|$ and $|r-2B|$. The second cannot belong to $K$. Indeed, $r<A+B=2B+\delta$, since a label of absolute value $A+B$ would be tangent to the wide rectangle and a larger one would miss it. If $r\ge2B$ the second absolute label is therefore smaller than $\delta$. If $r<2B$, membership of $2B-r$ would give a repeated coordinate among $\{\pm(u-B):u\in K\}$. Hence $|r-2\delta|\in K$. For $r>\delta$ this forces $r\ge3\delta$ and $r-2\delta\in K$. Descending from the largest element yields the stated progression.

Both labels of each minority queen are odd multiples of $\delta$, so its two coordinates are multiples of $\delta$. In particular $\delta$ is odd, since the minority occupies both column parities.

\subsection{Excluding equal high radii}\label{hb:unequal-colours:excluding-equal-high-radii}

We use a more general observation. On a board $Q_n$ with $4\mid n$ and $n>12$, a bichromatic half-size cover cannot have identical, centrally symmetric full empty-column and empty-row sets in coordinates centred at integer indices.

Indeed let the common index set be $X=-X$ and write $k=n/2$, which is even. We have $|X|\ge k$. Both main diagonal labels are necessary: without difference zero, the targets $(x,x)$ for all $x\in X$ require at least $k$ distinct sum labels, all from the same colour, of which there are fewer than $k$ queens. Similarly $(x,-x)$ forces sum zero.

For any target with difference and sum $(t,s)$, all four choices $(\pm t,\pm s)$ occur as labels of targets, by transposition and central reflection on $X\times X$. Their coverage requires both signs of $t$ in the difference family or both signs of $s$ in the sum family. Discard every nonzero label whose negative is absent from its family. Each family retains zero and complete pairs, hence at most $k-1$ labels. The grid has $4|X|-4$ boundary targets, forcing at least $2|X|-2$ retained labels in total. Thus $|X|=k$, all occupied rows and columns are distinct, and each family has exactly $k-1$ retained labels, summing to zero. There is exactly one further occurrence among its $k$ queen labels.

Let $U_x,U_y$ be the sums of the board's endpoints along each centred axis. They are odd, and the sums over all board coordinates are $kU_x,kU_y$. All empty indices sum to zero, so these are the queen coordinate sums as well. Thus the two extra label occurrences have values $k(U_y-U_x)$ and $k(U_y+U_x)$. The corresponding board diagonal label intervals have midpoints $e=(U_y\mp U_x)/2$ and radius $n-1$. The extra label is $ne$ in each interval, so $|e|\le1$. The two midpoints have opposite parity. Consequently one is zero and the other is $\pm1$.

The extra label $\pm n$ is at an extreme of its interval and belongs to a unique corner square, which must carry a queen. The other diagonal of that corner has label zero since its label equals the midpoint of the other interval. There are two occurrences of zero in this family. Delete the corner queen and its row and column. The queen's only attacking line into the remaining board was the diagonal already occupied by the other queen, which survives because all occupied rows and columns are distinct. This gives a dominating set of $k-1$ on $Q_{2k-1}$. An odd board admitting $(n'-1)/2$ queens has $n'=3$ or $11$ \cite[Theorem~2]{Weakley}. This proves the observation.

If $A=D$, then $B=C$. The coordinate formulas give $X_H=Y_H$ and $X_L=Y_L$, so the observation excludes this case.

\subsection{Unequal high radii}\label{hb:unequal-colours:unequal-high-radii}

Transpose if necessary so that $A>D$. The full frame has extreme columns $\pm A$, while all its rows have absolute value smaller than $A$. Each diagonal hits at most one target on the two extreme columns. There are $2k$ targets and $2k$ queen diagonal occurrences, so every target is hit exactly once, both label families have distinct labels, and neither contains zero.

Let $j$ difference diagonals reach the left side. The other $k-j$ lines reaching it are sum diagonals. On either side the $k$ target row coordinates sum to zero. Summing all diagonal labels at their hits yields $2\sum_q y_q=2A(2j-k)$. As $\sum_q y_q=kU_y$, we get $(2h+1)U_y=A(j-2h-1)$. In particular $A$ is \textbf{odd}.

\subsection{Excluding unit spacing}\label{hb:unequal-colours:excluding-unit-spacing}

Suppose $\delta=1$, so that $K=\{1,3,\ldots,2h-1\}$. Neither $D$ nor $D-1$ can be the average of two members of $K$ (allowing a repetition): otherwise one of the expressions $\pm(r-D)$ or $\pm(r-C)$ repeats a coordinate. Every integer from $1$ through $2h-1$ is such an average. Also $D>C>0$, so $D\ge2h+1$.

Put $p=A-2h$, $q=D-2h$ and $d'=A-D$. Since $D$ and $B=A-1$ have opposite row parities, $D$ is odd like $A$. Thus $p,q$ are positive odd integers and $d'$ is even. Write $[a,b]_2$ for the integers from $a$ to $b$ with step two. Substituting the explicit $K$ shows that the \emph{positive} empty sets on the high and low parities are

\[
X_H^+=[p,A]_2,\quad X_L^+=[q+1,D-1]_2,\quad
Y_H^+=[q,D]_2,\quad Y_L^+=[p+1,A-1]_2.
\]

All minority coordinates have absolute value at most $2h-1$, by the diagonal labels. The $h$ minority queens in the high row parity require $h$ distinct odd rows outside $Y_H$. Only $q-1$ odd indices with $|y|<q$ are available, so $D\ge3h+1$. The board width gives $A\le4h+1$, hence $d'\le h$. The number of positive indices common to the empty columns and rows is

\[|X_H^+\cap Y_H^+|+|X_L^+\cap Y_L^+|=2h+1-d'\ge h+1.\]

Every common positive index $w$ gives the four targets $(\pm w,\pm w)$. Both main diagonals are absent, so $\pm2w$ must occur in \emph{each} majority diagonal family. There are only $2h+2$ majority queens. All their sum labels and all their difference labels must therefore consist of complete opposite pairs. The minority labels also sum to zero in each family. This would give zero queen coordinate sums on both axes, whereas $\sum x_q=kU_x$ and $U_x$ is odd. Thus $\delta>1$.

\subsection{Excluding larger spacings}\label{hb:unequal-colours:excluding-larger-spacings}

For $h=2,4,6$, the established domination numbers at $n=20,36,52$ are $11$~\cite[Proposition~21]{Weakley}, $19$~\cite{Hint,Davies46}, and $27$~\cite{Chan}, respectively. We can therefore assume $h\ge8$. Since $2h$ distinct minority columns have indices divisible by $\delta$, we have $2h\le\lceil n/\delta\rceil$. For $\delta\ge5$, the upper bound is at most $\lceil(8h+4)/5\rceil<2h$. Only $\delta=3$ remains.

Neither $A$ nor $D$ is divisible by three. If $3\mid A$, for example, all $G$ empty high columns would be multiples of three by the coordinate formula for $X_H$, while at least $2h$ distinct multiples of three are occupied by the minority. These $4h+2$ distinct columns exceed the capacity $\lceil n/3\rceil$. The argument for $D$ uses the high rows. The $G=2h+2$ high empty indices on each axis thus divide equally between residues $1$ and $2$ modulo three, since each coordinate set consists of opposite pairs.

Let $d_i,s_i$ count the distinct majority difference and sum labels of residue $i$ modulo three. Form the four high grids, with columns and rows each restricted to one residue. Each grid has $h+1$ columns and $h+1$ rows. At most two of its $4h$ boundary targets lie on each available diagonal. For equal residues $i$ on both axes we obtain $d_0+s_{2i}\ge2h$, giving one inequality for each $i=1,2$. For the two opposite-residue grids we obtain $d_1+s_0\ge2h$ and $d_2+s_0\ge2h$. Each label family numbers at most $G$, so adding the four inequalities yields $d_0+s_0\ge8h-2G=4h-4$.

A majority queen contributes at most once to $d_0+s_0$ unless both its coordinates are multiples of three. At most $\lceil n/3\rceil-2h$ majority queens can occupy such columns. Hence
\[4h-4\le d_0+s_0\le G+\lceil n/3\rceil-2h
=2+\lceil(8h+4)/3\rceil.\]
This fails for every $h\ge8$, proving Lemma~\ref{lem:quarter-count}.
\section{Empty-line profiles and their moments}\label{hb:balanced-colours}

Let $n=4m$, with board indices $0,\ldots,4m-1$. By Lemma~\ref{lem:quarter-count}, a bichromatic half-size cover has $m$ queens of each colour. First take $m\ge3$ odd.

\begin{gridlemma}\label{lem:quarter-profiles}
Up to interchanging axes and their parity labels, the two classes of empty rows have sizes $(m,m)$, and the two classes of empty columns have sizes $(m+1,m-1+e)$ with $e\in\{0,1,2\}$. Every occupied row contains one queen, and all occupied sum diagonals and difference diagonals contain one queen each. The two colours have the same integer mean column coordinate. The mean row coordinate of all queens is the board midpoint. Reflecting the odd empty rows about that midpoint gives a set with the same first and second power sums as the even empty rows.
\end{gridlemma}

\subsection{Empty lines and their means}\label{hb:balanced-colours:empty-lines-and-their-means}

Write $C_i,R_j$ for the sets of empty column and row indices of parity $i,j$. All four are nonempty by \cite[Lemma~6]{Weakley}. We use the \HBref{hb:grid-bound}{diagonal grid lemma}: if $g$ queens cover $C\times R$ diagonally, then $\lceil|C|/2\rceil+\lceil|R|/2\rceil\le g+1$. At equality, an even-sized nonempty axis set has the same mean as the corresponding queen coordinates.

Each axis has at least $2m$ empty lines. On their full Cartesian grid take $g=2m$. The lemma implies that at most one axis has more than $2m$ empty lines and that the excess is at most two. On each parity grid take $g=m$. The largest parity class on each axis has at least $m$ lines, so its ceiling half-size is at least $(m+1)/2$. The sum of the two largest ceiling half-sizes is at most $m+1$. Thus both equal $(m+1)/2$ and no class exceeds $m+1$ lines.

If there are no repeated rows or columns, each axis has profile $(m,m)$ or $(m+1,m-1)$. The number of queens on odd rows plus the number on odd columns has parity $m$, the number of queens with $x+y$ odd. The profiles must therefore differ between the axes. Transpose so the columns have the larger class. If there are repeated lines, transpose so these are columns. Then both column classes have at least $m$ empty lines. If one row class had $m+1$ empty lines, each colour's grid there would attain equality. Its row mean would equal the mean of those $m+1$ empty rows, an integer because $m$ and $m+1$ are coprime. But the full $2m$-queen grid also attains equality when there are $2m+1$ or $2m+2$ empty columns. The queen row mean then equals the mean of the $2m$ empty rows. All rows are singly occupied or empty, so that mean is $(4m-1)/2$. This proves the claimed profiles.

Write $C_H$ for a column class of size $m+1$. Each colour covers a grid $C_H\times R_j$ of size $(m+1)\times m$. Equality gives both colours the same column mean $t=\sum C_H/(m+1)$, an integer by coprimality. On one such grid, the column span is at least the row span. Otherwise its two extreme rows contain $2m+2$ targets and each diagonal hits at most one. When the column span is greater, the extreme columns contain $2m$ targets and each diagonal hits at most one. At equal spans, the extreme rows contain $2m+2$ targets and only two corner-to-corner diagonals can hit both rows. Thus at least $2m$ distinct diagonals are needed in either case. This applies to each colour and proves the assertion about repetitions on diagonals.

\subsection{Two moment identities}\label{hb:balanced-colours:two-moment-identities}

For one colour write $P(x,y)=\prod_{(u,v)}((y-v)^2-(x-u)^2)$ and $L=y^2-x^2$. Let $A=\sum u$, $B=\sum v$, $K=\sum u^2$, $M=\sum v^2$ and $J=\sum uv$ in the chosen coordinates. The three highest homogeneous parts of $P$ are

\[
  L^m,\qquad 2(Ax-By)L^{m-1},\qquad (M-K)L^{m-1}+T_2L^{m-2},
\]
where $T_2=2(A^2-K)x^2-4(AB-J)xy+2(B^2-M)y^2$.

Use the interpolation functional which takes the leading coefficient of the remainder on the chosen coordinate set. Translate both axes to the queen means of this colour, so $A=B=0$ and $\sum C_H=0$ in translated coordinates. Restrict $R_j$ to any $m-1$ elements. The product functional on $C_H$ and this subset requires exponents at least $m,m-2$, both odd. The top degree can contribute only through $x^{m+1}y^{m-1}$, whose functional vanishes because $\sum C_H=0$. The next degree vanishes identically. In degree $2m-2$ only $4JxyL^{m-2}$ contributes, with nonzero binomial coefficient. Thus $J=0$ in these coordinates: each colour has zero covariance. Since the two colours share their column mean, the entire placement has zero covariance.

In board-centred coordinates let $A_*,B_*,J_*$ be the sums for all $k=2m$ queens. For $e\in\{1,2\}$, we already proved $B_*=0$ above via Lemma~\ref{hb:grid-bound} on the full empty grid. For $e=0$, all occupied rows and columns are singly occupied, so the empty columns and rows sum to $-A_*$ and $-B_*$, respectively. Applying Lemma~\ref{hb:square-moments}(\ref{sq:even}) to the full $k\times k$ empty grid gives $kJ_*-A_*B_*=(k-1)(-2A_*)(-2B_*)=4(k-1)A_*B_*$, i.e.\ $kJ_*=(4k-3)A_*B_*$ (matching the mixed coordinate identity of Howe et al.~\cite[Theorem~4.1]{Howe}). Zero covariance gives $kJ_*=A_*B_*$, hence $4(k-1)A_*B_*=0$. The integer $t$ differs from the half-integer board midpoint, so $A_*\ne0$ and $B_*=0$ in all cases. The $2m$ empty rows also have the board midpoint as their mean.

We record the second identity in the original board coordinates. Put $S_j=\sum_{r\in R_j}r$ and let $V_j$ be the sum of queen row coordinates for the colour covering $C_H\times R_j$. Then

\begin{equation}\label{eq:hb:balanced-colours:1}
(m+1)(V_j-S_j)^2+m\sum_{r\in R_j}r^2-S_j^2=m\sum_{c\in C_H}(c-t)^2.
\end{equation}

To see this, choose any $w\in C_H$ and apply Lemma~\ref{hb:square-moments}(\ref{sq:odd}) to $X=C_H\setminus\{w\}$ and $Y=R_j$ in coordinates with columns centred at $t$. Then $a=\sum X=-(w-t)$, $U=0$, and
\[
 (m+1)(w-t)^2+m\sum_{x\in X}x^2-(w-t)^2
  =m\sum_{c\in C_H}(c-t)^2,
\]
which gives \eqref{eq:hb:balanced-colours:1}.

The row midpoint identity gives $V_0+V_1=S_0+S_1=m(4m-1)$, hence $(V_0-S_0)^2=(V_1-S_1)^2$. Subtracting \eqref{eq:hb:balanced-colours:1} shows that the two row sets have equal variances. The sets $R_0$ and $\{4m-1-r:r\in R_1\}$ have the same size, sum and variance. This proves Lemma~\ref{lem:quarter-profiles}.

\subsection{Refinement modulo four at \texorpdfstring{$n\equiv12\pmod{16}$}{n = 12 mod 16}}\label{hb:balanced-colours:refinement-modulo-four-at-nequiv12pmod16}

Suppose $m=4l-1\ge7$. After reflecting columns if necessary, the class $C_H$ can be chosen even with $t$ even. For $e=0,1$, first make $C_H$ even. There are $m$ queens on odd rows and $m$ queens of each colour. If $p$ is the number in even columns and even rows, the number in even columns and odd rows is also $p$, by subtracting the odd-row total from the even-colour total. Thus the queen count in even columns is even. Exactly $m-1$ even columns are occupied, so for $e\le1$ each is singly occupied. Each colour therefore has $(m+1)/2=2l$ queens in odd columns. Its column sum $mt$ is even. For $e=2$ each column parity class has size $m+1$ and mean $t$. Select the one of the same parity as $t$ and reflect the columns if needed. Again each colour has the same number of queens in odd columns, and that number is even since $t$ is even. There are $m-1$ occupied odd columns and only two excess occurrences on the whole board, so this number is $2l$ per colour. In all cases there are $2l-1$ queens of each colour in even columns.

Let $c_a,r_b$ denote counts of empty coordinates of residues $a,b$ modulo four. A target in the corresponding residue grid can use only differences $b-a$ and sums $b+a$ modulo four. A rectangle with $u,v$ nonempty sides requires at least $u+v-2$ diagonal labels, by its perimeter for $u,v\ge2$ and direct counting for a singleton side. All residue sets are nonempty here. The $m+1$ members of $C_H$ meet both residues because each residue occurs only $m$ times on the board. If the $m$ empty rows of a given parity had only one residue, the two rectangles against $C_H$ would together require at least $(m+1)+2m-4>2m$ labels from their one colour. Their label pools are disjoint. With both row residues present, the same argument against a single-residue small column class would require at least $2(m-1)+m-4>2m$ labels.

In one parity grid let $c,r$ be its side sizes and let $d_c,d_r$ be the signed differences of the two residue counts on each axis. The four residue rectangles draw from two disjoint diagonal pools. Opposite corners of the $2\times2$ array use the same pool. Summing the larger perimeter requirement from each pair gives

\[ c+r-4+\tfrac12\big(|d_c+d_r|+|d_c-d_r|\big)\le2m. \]

Thus $\max(|d_c|,|d_r|)\le2m+4-c-r$. For $C_H\times R_j$ this gives $|d_c|\le2$ by evenness, and $|d_r|\le3$. Also $\sum C_H=(m+1)t$ is divisible by four, so $c_2$ is even and $c_0-c_2$ is divisible by four. Consequently $c_0=c_2=2l$.

Take $j=0$ and put $b=r_2$. Then $2l-2\le b\le2l+1$. The colour here is even, so $V_0$ is even since its column sum is even. Reduce \eqref{eq:hb:balanced-colours:1} modulo 16. Its first term vanishes since $4\mid m+1$ and $V_0-S_0$ is even. Divide the remaining terms by four. Among the $4l$ integers $(c-t)/2$, exactly $2l$ are odd. Among the integers $r/2$ for $r\in R_0$, exactly $b$ are odd. As squares are zero or one modulo four this gives

\[3b-(b\bmod 2)\equiv2l\pmod4.\]

Only $b=2l-1,2l$ survive in the indicated interval. Reflecting the rows makes the same argument apply to the odd row class. The two reflected row sets in Lemma~\ref{lem:quarter-profiles} have equal sums, so their counts of indices $2\pmod4$ agree modulo two. Both counts lie in the same pair of consecutive integers and therefore agree. In particular $(r_0,r_1,r_2,r_3)=(m-b,b,b,m-b)$.

The odd empty column class has at least $2l$ elements in one of its two residues. This is immediate for $e\ge1$. For $e=0$, its size is $m-1$ and its sum is $2m(4m-1)-(3m+1)t\equiv2\pmod4$. This sum is congruent to $c_1+3c_3\equiv c_1-c_3\pmod4$, hence $c_1-c_3\equiv2\pmod4$. The perimeter bound above gives $|c_1-c_3|\le5$, hence the counts are $2l-2,2l$ in some order.

Write $D_a,S_a$ for the numbers of occupied difference and sum diagonals of residue $a$ modulo four. A $(2l)\times(2l-1)$ rectangle has sides differing by one, so Lemma~\ref{hb:binomial-duality} requires at least $4l-2$ diagonal labels.

Use the odd column residue of size at least $2l$. Against either row parity it meets two row residue classes of size at least $2l-1$, so both diagonal pools require at least $4l-2$ labels. Each pool has odd size: each of the $2l-1$ even-column queens of the relevant colour supplies one of its two labels, and every odd-column queen supplies either both or neither. Indeed a queen's sum minus its difference is twice its column coordinate. All labels in a family are distinct. The two pools therefore each have size $4l-1=m$. On odd columns these pools have sizes $D_a+S_{a+2}$ and $D_{a+2}+S_a$. Since $S_a+S_{a+2}=m$, we obtain $D_a=S_a$ for every residue $a$.

On even columns the pools have sizes $2D_a,2D_{a+2}$. For each row parity both pools again contain at least $4l-2$ labels by the same rectangle bound. Thus $\{D_a,D_{a+2}\}=\{2l-1,2l\}$. For each colour use its smaller pool and the row residue class of size $2l$. The corresponding even column residue class has size $2l$, so this $(2l)\times(2l)$ grid has exactly $2l-1$ available diagonals in each family. Its rectangle is a square: unequal spans would make two opposite sides require $4l$ distinct diagonals. Its $8l-4$ boundary targets saturate all $4l-2$ labels, with every line covering two distinct boundary targets and every target covered once.

Pair the $2l-1$ difference labels with the $2l-1$ sum labels in any bijection. Their intersection points have integral coordinates because both labels have the same residue modulo four. The same pool covers the opposite residue cell of its parity grid, of size $(2l)\times(2l-1)$. Both residue cells attain equality in the diagonal grid lemma and both column sets have even size. Each of the two even column residue classes therefore has the mean column coordinate of the same $2l-1$ points. Their union is $C_H$, so both means equal $t$. These squares give the \HBref{hb:sharp-squares}{reflection of the empty rows} used in the \HBref{hb:wide-frames}{exclusion of the full cover}.

\subsection{Four equal parity grids when \texorpdfstring{$m$}{m} is even}\label{hb:balanced-colours:four-equal-parity-grids-when-m-is-even}

Suppose each parity has exactly $m$ empty columns and exactly $m$ empty rows. Then each occupied row and column holds one queen. If $m=2h$, all four coordinate parity classes contain $h$ queens, by the row, column and colour totals.

For $n\equiv8\pmod{16}$, $h$ is odd. In the four-equal-grid case, \textbf{the counts of empty lines in all four residue classes modulo four, on both axes, have the same parity}. Indeed apply Lemma~\ref{hb:square-moments}(\ref{sq:even}) to each $m\times m$ grid with $a=\sum C$, $b=\sum R$, $U=\sum u_i$, $V=\sum v_i$, and $J=\sum u_iv_i$. Here $a,b$ are even on each grid, and $U,V$ are odd because precisely $h$ queens of each colour have odd coordinates on each axis. Expanding $mJ-UV=(m-1)(a-U)(b-V)$ modulo four gives $m(J-UV)\equiv a+b\pmod4$. On the even-square grids $J$ is odd, since the $h$ odd-odd queens contribute one each modulo two. On the odd-square grids $J$ is even. Consequently $a+b$ is $0$ modulo four when the row and column parities agree, and $2$ otherwise. If $c_i,r_i$ count empty columns and rows in residue $i$ modulo four, the two column sums are $2c_2$ and $m+2c_3$ modulo four, and the row sums have the analogous form. Substitution gives $c_2\equiv c_3\equiv r_2\equiv r_3\pmod2$. The other four counts have that same parity since the two counts in each parity class sum to $m$.
\section{Reflected empty rows at orders 12 modulo 16}\label{hb:sharp-squares}

Suppose $n=4m$, $m=4l-1\ge7$, and $2m$ queens of both colours dominate $Q_n$. Number the axes from $0$ to $n-1$. Use the orientation of the \HBref{hb:balanced-colours}{balanced-colour reduction}, so the larger empty column class $C_H$ consists of $m+1$ even indices with even mean $t$.

\begin{gridlemma}\label{lem:quarter-reflected-rows}
There is a set $K=-K$ of $m+1$ nonzero even integers with $C_H=t+K$. For some even integer $b$ and $h\in K$, the even and odd empty rows are respectively
\[
 R_0=b+(K\setminus\{h\}),\qquad R_1=\{n-1-r:r\in R_0\}.
\]
\end{gridlemma}

In particular, reflection in the board midpoint pairs the empty rows exactly. The even empty column pattern and each empty row parity pattern agree up to translation and the deletion of one coordinate.

\begin{proof}\label{hb:sharp-squares:completing-the-second-residue-grid}
For each row parity $j$, the balanced-colour reduction gives $g=2l-1$ difference labels and $g$ sum labels in a common residue modulo four. This pool covers two grids. The first has size $(g+1)\times(g+1)$, the second $(g+1)\times g$. Their column sets partition $C_H$, and their row sets partition $R_j$. Applying Lemma~\ref{lem:quarter-sharp-square} to the first grid and using its known column mean $t$, translate by $(t,b_j)$ so its two axes agree and are invariant under negation. The translated label sets are identical and invariant under negation. They contain zero since $g$ is odd, so $b_j$ is an integer. Its parity is $j$, since the common centred axis consists of even coordinates.

Let $U,V$ be the translated column and row sets of the second grid. Since coverage by the common symmetric label set is invariant under independent sign changes, the same labels cover $(U\cup(-U))\times(V\cup(-V))$. Lemma~\ref{hb:grid-bound} and $|U|=g+1$, $|V|=g$ imply both unions have size at most $g+1$. Thus $U=-U$. At $y=0$ the available labels could cover only $g$ column coordinates, so $0\notin V$. Therefore $V\cup(-V)$ has even size and equals $g+1$ in cardinality. Both completed axes have mean zero. Applying Lemma~\ref{lem:quarter-sharp-square} again gives $U=V\cup(-V)$, so the actual rows omit just one element of $U$.

For both parity classes we have therefore obtained $K=C_H-t=-K$ and $R_j=b_j+(K\setminus\{h_j\})$ for some $h_j\in K$. The two centred column sets each have even cardinality and are invariant under negation, so neither contains zero. All elements of $K$ are even and have absolute value less than $2m$ since $K$ and its negative fit in a board of width $4m-1$.

The balanced-colour reduction gives equal row variances for $R_0$ and $R_1$. For either set, $m$ times the sum of squares about its mean is $m\sum_{u\in K}u^2-(m+1)h_j^2$, so $|h_0|=|h_1|$. The row-sum identity $\sum R_0+\sum R_1=m(4m-1)$ gives
\[
 h_0+h_1=m(b_0+b_1-(4m-1)).
\]
If $h_0=h_1$, the odd integer $m$ divides the nonzero even integer $h_0$ of absolute value less than $2m$, an impossibility. Thus $h_1=-h_0$ and $b_0+b_1=4m-1$.
\end{proof}
\section{Wide-frame applications and orders 12 modulo 16}\label{hb:wide-frames}

\subsection{Consequences for half-size covers}\label{hb:wide-frames:consequences-for-half-size-covers}

Let $n=2k$, $k$ even, with board coordinates $0,\ldots,2k-1$. If a dominating $k$-set has $k+2$ empty columns, it has exactly $k$ empty rows by Lemma~\ref{hb:grid-bound}. Apply Lemma~\ref{lem:quarter-wide} to the entire empty grid. Its column set is symmetric about $t$, and the queen sum labels are the difference labels translated by $2t$. In particular the mean queen column coordinate is $t$.

Write $w_1,w_2$ for the two excess occupied column occurrences (equal if a column contains three queens). Since $2t$ is integral by reflection of the column extrema, summing columns with their multiplicities gives
\[
 w_1+w_2=2k-1+(k+1)j,\qquad j=2t-(2k-1)\in\{-1,0,1\}.
\]
The three choices follow from $0\le w_1+w_2\le4k-2$. If the two empty column parity classes both have odd size, $t$ cannot be an integer. Reflection about an integer would preserve both odd classes and each would have to contain $t$. Thus $j=0$, the empty columns are symmetric about the board midpoint, and the two excess occurrences are also a reflected pair. If the parity classes have different sizes, reflection preserves parity, $t$ is an integer, and $t=k-1$ or $k$.

There is a second application specific to balanced covers on $Q_{4m}$ for even $m$. Suppose an empty column parity class $C_H$ has $m+2$ members. Each empty row parity class has exactly $m$ members, by Lemma~\ref{hb:grid-bound} applied to $C_H$ with each row class and the fact that there are at least $2m$ empty rows. Lemma~\ref{lem:quarter-count} gives $m$ queens of each colour. Applying Lemma~\ref{lem:quarter-wide} to both grids yields the same reflection $C_H=2t-C_H$ and $S=D+2t$ for the queen labels \emph{within each colour}. The centre $t$ is an integer as the extreme columns have the same parity. If $C$ is the full empty column set, the full diagonal label families now cover $(C\cup(2t-C))\times R$. Its row set has $2m$ members, so Lemma~\ref{hb:grid-bound} gives
\[|C\cup(2t-C)|\le 2m+2.\]
Thus at most two reflected columns need to be adjoined even when all occupied columns are distinct.

\subsection{The remaining diagonal labels at orders 12 modulo 16}\label{hb:wide-frames:the-remaining-diagonal-labels-at-orders-12-modulo-16}

Let $n=4m$, $m\equiv3\pmod4$, $m\ge7$. Lemma~\ref{lem:quarter-reflected-rows} gives $C_H=t+K$ with $K=-K$, and the full empty row set is symmetric about the board midpoint $b=(n-1)/2$. Put the origin at $(t,b)$. All $k=2m$ occupied labels in each diagonal family are distinct by Lemma~\ref{lem:quarter-profiles}. In these coordinates the full two families are the same set $L$, and $L=-L$. In particular reflection of the rows about the board midpoint interchanges the diagonal patterns of the two colours exactly.

To see this, work first with one colour. Its $m$ difference and sum labels cover $K\times Y$ with $|Y|=m$. Let $F,G$ be their monic root polynomials. Since $K=-K$, the antisymmetrization $F(y-x)G(y+x)-G(y-x)F(y+x)$ vanishes there. If the first unequal coefficient occurs in degree $m-r$, its top homogeneous part is proportional to
\[(y^2-x^2)^{m-r}\big((y+x)^r-(y-x)^r\big).\]
A polynomial of degree $N$ vanishing on a product grid must have zero coefficient at $x^jy^{N-j}$ whenever the grid contains at least $j+1$ columns and $N-j+1$ rows, by interpolation on subsets of those sizes. Thus the odd coefficients of $(1-z)^{m-r}(1+z)^m$ with $m+1-r\le j\le m$ would vanish. For $r=1,2$ the coefficient at $m$ is nonzero by expansion, since $m$ is odd. For $r\ge3$ the interval includes $m-2$ and $m$, contradicting Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}). Therefore $F=G$ for each colour.

Now let $H$ be the common full root polynomial of degree $k$. Its coefficient of degree $k-1$ is zero. Indeed the mean row coordinate of all the queens is the board midpoint, and the equality of the two label families makes their mean that same row coordinate in the translated frame. Suppose the first odd power of $z$ with a nonzero coefficient in descending order in $H(z)$ is $z^{k-r}$, so $r\ge3$ is odd. Subtract $H(-y+x)H(-y-x)$ from $H(y-x)H(y+x)$. The result vanishes on the full empty-column and empty-row grid because its row set is symmetric. Its top homogeneous part is proportional to
\[(y^2-x^2)^{k-r}\big((y+x)^r+(y-x)^r\big).\]
The grid has at least $k$ rows and $k$ columns. For even $j$ with $k+1-r\le j\le k-1$ the coefficient of $z^j$ in $(1-z)^{k-r}(1+z)^k$ must vanish. For $r=3$, $j=k-2$ gives $-2(-1)^{k/2-1}\binom{k-3}{k/2-1}\ne0$. For $r\ge5$ the range contains two consecutive even indices in $[0,2k-r-1]$, contradicting Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}). Hence $H$ is even. The half-integer row origin makes row reflection interchange the two board colours.

\subsection{Excluding the entire progression}\label{hb:wide-frames:excluding-the-entire-progression}

We prove the case $m\equiv3\pmod4$ of Theorem~\ref{thm:odd-quarter}.

\begin{proof}
At order 12 the monochromaticity of every half-size cover follows from the small-order result recalled immediately before Weakley's Conjecture~4~\cite{Weakley}. Assume now $n=4m$, $m\equiv3\pmod4$, $m\ge7$, and retain the centred coordinates $(t,b)$ and $k=2m$ above. Write $C,R$ for the full empty column and row sets. The high empty column set consists of $m+1$ even coordinates and is invariant under negation. The low set consists of $m-1+e$ odd coordinates, where $0\le e\le2$. The full row set is symmetric and has size $k$.

As the two diagonal families coincide, they also cover $X\times R$, where $X=C\cup(-C)$. Lemma~\ref{hb:grid-bound} gives $|X|\le k+2$. The enlarged low class is symmetric and has even size since it has no zero. Its size is therefore $m-1$ or $m+1$. In the first case $e=0$ and $C=X$ has sum zero. All occupied columns occur once and their sum in centred coordinates is zero as well, since $D=S$. The sum of all board columns would be zero, forcing $t=b$, whereas $t$ is integral and $b$ is a half-integer. Thus $|X|=k+2$. Lemma~\ref{lem:wide-board-exclusion} now forces every queen onto column $t$, contradicting the established empty-column counts.
\end{proof}

\subsection{A reduction for multiples of eight}\label{hb:wide-frames:a-reduction-for-multiples-of-eight}

Let $m$ be even and suppose a mixed half-size cover of $Q_{4m}$ has an empty column parity class of size $m+2$. Use the notation of the second application above, so the column centre $t$ is integral, $k=2m$, $X=C\cup(2t-C)$ in board coordinates, and the two full diagonal families coincide after subtracting $t$ from the column coordinates. Then $|X|=k+2$, and its parity classes have sizes $m+2$ and $m$.

In fact $|X|=k$ would give $C=X$ and $k$ singly occupied columns, making both empty and occupied columns have mean $t$, contrary to the board's half-integer midpoint. Suppose instead $|X|=k+1$. In centred columns write $X-t=\{0\}\cup(\pm U)$ with $m$ positive radii. Lemma~\ref{hb:zero-in-hull} gives $L=R=\{0,2k-1\}\cup U\cup(2k-1-U)=H\cup(u+H)$ for a unique $u\in U$ exceeding $(2k-1)/2$, with $|H|=m$ and $H=(2k-1-u)-H$. If there were a repeated column, $C=X$ would share mean $t$ with the $k$ queen column occurrences, contradicting Lemma~\ref{hb:single-repeat-congruence}. Thus $C-t=(X-t)\setminus\{z\}$ with nonzero $z\in X-t$, and summing all columns gives $z=k(2t-(2k-1))$. Since $U\subset R$ and $2k-1\notin U$, we get $|z|=k$, hence $u=k$. Then $U=(H\setminus\{0\})\cup\{k\}$. As $H=(k-1)-H$ and $k$ is even, $H$ has equal numbers of even and odd indices, and replacing $0$ by $k$ preserves this equality. Thus $\{0\}\cup(\pm U)$ has parity class sizes $m+1,m$, contradicting the class of size $m+2$. The upper bound $|X|\le k+2$ completes the reduction.

For either row parity its grid with the larger column class satisfies the hypotheses of Lemma~\ref{lem:wide-frame-span} after centring the columns.
\section{Comparing the two outer radii at orders 4 modulo 16}\label{hb:odd-quarter-frames}

This appendix finishes Theorem~\ref{thm:odd-quarter}. After reflecting
the full empty-column set, the two largest parity radii $A>a$ satisfy
$m\mid(A-a)^2$ and $0<A-a<m$. The final argument uses the grids
modulo a prime dividing $A-a$.

\subsection{A rectangle with one more column than rows}\label{hb:odd-quarter-frames:a-rectangle-with-one-more-column-than-rows}

\begin{gridlemma}[Reflection with one extra column]\label{lem:one-more-column}
Let $g$ be an odd positive integer. Suppose $X,Y$ are finite real coordinate sets of sizes $g+1,g$, and $D,S$ are sets of $g$ difference and $g$ sum labels covering $X\times Y$ diagonally, with difference $y-x$. After translating $X$ to have mean zero and adjusting the labels,
\[
 X=-X,\qquad D=S.
\]
\end{gridlemma}
\begin{proof}
For $g=1$ the assertions follow immediately from the mean identities. For odd $g\ge3$, pair labels to obtain $g$ points; Lemma~\ref{hb:grid-bound} gives equal sums for $D$ and $S$ in these coordinates. Compare \eqref{hb:moment-equation} for $(X,Y,D,S)$ and $(-X,Y,S,D)$ at weight $r$ ($2\le r\le g$), using $0\le a\le r-1$ and assuming all lower moments agree. For odd $j=g-a$ in $[g-r+1,g]$ we obtain
\[
 \mathbf{1}_{r\text{ odd}}\,c_{j+r}p_r(X)-f_j\big(p_r(D)-p_r(S)\big)=0,
\]
where $c_j=[z^j](1-z^2)^g$ and $f_j=[z^j](1-z)^{g-r}(1+z)^g$. For odd $3\le r\le g$ the odd indices are $g,g-2,\ldots,g-r+1$: for $r=3$ the ratios $f_g/f_{g-2}$ and $c_{g+3}/c_{g+1}$ differ as in Lemma~\ref{lem:quarter-sharp-square}, and for $r\ge5$ Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear independence. For $r=2$, $f_g=2(-1)^{(g-1)/2}\binom{g-2}{(g-1)/2}\ne0$; for even $r\ge4$, $(f_{g-2},f_g)\ne(0,0)$ by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}). Newton's identities yield $X=-X$ and $D=S$.
\end{proof}

\begin{gridlemma}[Span of a $(g+1)\times g$ rectangle]\label{lem:one-more-span}
In the setting of Lemma~\ref{lem:one-more-column} with $g\ge3$, write $K=X=-X$, $L=D=S$, and let $A>a$ be the two largest positive members of $K$. The span $w$ of $Y$ is either $2A$ or $A+a$. If $w=2A$, then $Y$ is a translate of $K$ with one interior member deleted.
\end{gridlemma}
\begin{proof}
Translate $Y$ to have minimum 0. At its two extreme rows $0,w$, each positive column radius gives one opposite-column pair of targets. A single label can cover at most one such pair on each row. If $w>2A$, no label can serve both rows, so the $g+1$ pairs cannot all be covered. At $w=2A$, only the label $A$ can serve two pairs. All $g$ labels must therefore hit an extreme row. For each interior row $y$, a label $y+A$ or $y-A$ is necessary to cover its extreme columns. To hit either extreme row within the column span then requires $y-A\in K$, using $K=-K$. The two endpoints also satisfy this condition.

Suppose $w<2A$. Each $y\in Y$ requires a label $y+A$ or $y-A$. No such label serves two rows, so this gives a bijection between the rows and labels. If $w<A+a$, a label matched to $y$ can serve radius $a$ on at most one row, at distance $A-a$ from $y$. The sign of its $A$-shift determines which possible neighbour it serves. Every row requires a label at radius $a$, giving a permutation of $Y$ all of whose steps have length $A-a$. The graph on the real line joining points a fixed positive distance apart is bipartite on each component, so every cycle of this permutation has even length. This contradicts odd $|Y|$.

Conversely at least one label must serve a pair on both extreme rows. It belongs to $K\cap(w+K)\subseteq[w-A,A]$. Its match on the extreme columns places it outside the open interval $(w-A,A)$, so it is $w-A$ or $A$. In either case $w-A\in K$. Since $w<2A$, this gives $w\le A+a$.
\end{proof}

\subsection{The complete empty-column set after reflection}\label{hb:odd-quarter-frames:the-complete-empty-column-set-after-reflection}

Let $n=4m$, $k=2m$, $M=4m-1$, and suppose a mixed $k$-queen cover exists. We may assume $m\equiv1\pmod4$ and $m\ge17$. Orders $4m$ with $1<m\le13$ in this congruence class are $20$~\cite[Proposition~21]{Weakley}, $36$~\cite{Hint,Davies46}, and $52$~\cite{Chan}, each with ordinary domination number $2m+1$.

Use the \HBref{hb:balanced-colours}{balanced-colour reduction}. The empty row parity sets $R_0,R_1$ have size $m$ each. There are $m+1$ empty columns of the high parity and $m-1+e$ of the low parity, where $e\in\{0,1,2\}$ is the number of excess occupied column occurrences. The high class and both colours of queens have a common integer column mean $t$. Centre the columns at $t$, retaining the original row indices. The one-more-column lemma proves that the high class is symmetric and within each colour the sum and difference label sets coincide. These labels are all distinct within their respective families. Thus the full label set $L$ also covers $X\times R$ where $R=R_0\cup R_1$ and $X$ is the union of the true empty-column set $C$ with $-C$. The grid bound gives $|X|\le k+2$. The high class is unaltered.

The sums $S_j=\sum R_j$ satisfy $S_0+S_1=mM$, and $R_0$ and $R_1$ have equal variances. All occupied rows are distinct and their mean is $M/2$. The mean of the full label set $L$ is therefore $M/2$.

If $|X|=k$, then $C=X$ and $e=0$. All occupied columns are singly occupied and both empty and occupied columns sum to zero about $t$, contradicting $t\ne M/2$. If $|X|=k+1$, then $0\in X$, since $X=-X$. Write $X=\{0\}\cup(\pm U)$ with $|U|=m$ and $U>0$. Lemma~\ref{hb:zero-in-hull} gives $L=R=H\cup(u+H)$ for a unique $u\in U$ exceeding $M/2$, with $|H|=m$ and $H=(M-u)-H$. Since $m$ is odd, the centre $(M-u)/2$ of $H$ is integral, so $u$ is odd.

If $e=1$ here, $C=X$ and both the $k+1$ empty columns and the $k$ queen column occurrences have mean $t$, contradicting Lemma~\ref{hb:single-repeat-congruence}. Thus $e=0$ and $C=X\setminus\{z\}$ with nonzero signed $z$. Summing all columns gives $z=k(2t-M)$. All radii are less than $M$ because $U\subset R$ and $M\notin U$, so $|z|=k$. Hence $u=k$ is even, a contradiction.

We conclude that $|X|=k+2$, with no zero and exactly $m+1$ members in each of its two symmetric parity classes. Let $Z$ be the $2-e$ signed coordinates adjoined to $C$, and $W$ the multiset of $e$ excess occupied column coordinates, all centred at $t$. Summing all columns gives
\[
 \sum Z+\sum W=k(2t-M).
\]
Each term has absolute value at most $(M+|2t-M|)/2$, since even an adjoined coordinate is the negative of a board coordinate. As there are two terms altogether, $|2t-M|\le M/(k-1)<3$. Reflect the board columns if necessary so that $t=k-1$. Thus every radius is at most $k$. If the largest is $k$, then $-k$ is off-board and was adjoined. The other term in the displayed sum must be zero. As $0\notin X$, it is the unique excess occupied occurrence, at the centre column.

\subsection{Comparing the two column radii}\label{hb:odd-quarter-frames:comparing-the-two-column-radii}

Let $A>a$ be the largest radii of the two column parity classes, and let $A'$ be the second-largest radius of the class containing $A$. Each row class is covered against both column classes by the respective common label sets of size $m$. The span lemma shows both row classes have the same span $w=A+A'\le2a$. Their minima have opposite parity and differ, so the two extreme rows of the full frame have opposite parity. Write their midpoint as $c$ and their difference as $W$. Put $B=W/2$.

The full $X\times R$ frame is wide and lossless: $A>B$ since otherwise the two extreme rows would require $2(k+2)$ hits and at most two lines could hit both. The $4k$ boundary targets exhaust the $2k$ lines, each of which hits a vertical side and an open horizontal side. In coordinates centred at $c$ on the row axis, the two corner labels $\pm(A-B)$ are forced since the alternative is tangent at its corner. In particular the positive label $A-B$ hits the upper side at column $A-2B=A-W$. Hence $W-A\in X$. Since $W\ge w>A$ and $W-A$ has the parity opposite to $A$, we have $W\le A+a$.

Whenever $R$ is symmetric about the board row midpoint, so is $L$. Indeed the argument antisymmetrizing the full covering polynomial in Appendix~\ref{hb:wide-frames:the-remaining-diagonal-labels-at-orders-12-modulo-16} uses only $|X|\ge k$, $|R|=k$, this row symmetry, and equality of the two full label families of mean $M/2$. After centring the rows and labels, Lemma~\ref{lem:wide-board-exclusion} forces every queen onto column $t$, contradicting the empty-column count.

\subsubsection{When $w=2a$}\label{hb:odd-quarter-frames:when-w2a}

Write $K$ for the symmetric column class of radius $a$. The equal-span conclusion gives $R_j=z_j+(K\setminus\{h_j\})$, where $|h_j|<a$ and $z_j$ is integral. Equal row variances yield $h_0^2=h_1^2$. Summing both row sets gives $m(z_0+z_1-M)=h_0+h_1$. If $h_1=-h_0$ this implies board reflection and the preceding contradiction. Otherwise $h_0=h_1=h\ne0$ and $m\mid h$. Since $a<A\le2m$, we have $h=\pm m$, so all coordinates of $K$ are odd.

For the grid $K\times R_j$, centre rows at $z_j$. Every label is used at an extreme row, including zero at both. Indeed the two extreme rows supply $m+1$ opposite-column pairs. Only zero serves two pairs, so zero serves both and each of the other $m-1$ labels serves exactly one. For every positive $r\in K$, $r<a$, the upper side needs one of $a\pm r$ and the lower side one of $-a\pm r$. If both $r,-r$ belong to the actual row set, their extreme-column targets force opposite signs in these two choices. At $r=|h|$, the choices either sum to zero or both signs point to the surviving row $-h$, giving sum $-2h$. Thus the colour's label sum is $mz_j$ or $mz_j-2h$, and in the former case the pool is symmetric about $z_j$. Exactly one of the colours has a symmetric pool, since the full label sum is $mM$ and $m(z_0+z_1)=mM+2h$.

Let $z_*$ be that pool's centre. It also covers the other row class, centred at $z'$, on the larger symmetric column set $K_A$ of radius $A$. The pool remains valid when those rows are reflected about $z_*$. The row $z_*$ itself cannot occur, since it would require $m+1$ signed column coordinates in a symmetric pool of $m$ labels. The union with the reflected rows therefore has even size at least $m+1$, and the grid bound gives at most $m+1$. Lemma~\ref{lem:quarter-sharp-square} identifies the completed rows as $z_*+K_A$. The missing row is an endpoint since the true span is less than $2A$.

Reflect the rows if necessary so the missing endpoint is $+A$ in centred coordinates. Setting $s=z_*-z'$, we find
\[
 K=(s+K_A)\setminus\{s+A\}\cup\{h\},\qquad h=A-ms.
\]
Thus $m\mid A$ and $A$ is even, so $A=2m$. Either $s=1$, $h=m$ or $s=3$, $h=-m$. The smallest coordinate on the right is $s-2m$ (as $m\ge17$), so $a=2m-s$. For $s=1$ the larger row centre is $2m+1$, since $z_0+z_1=M+2$. Its upper endpoint is $4m$, outside the board.

For $s=3$, let $P(Z)=\sum_{u\in K_A}Z^u$. Reflection of $K$ about zero gives
\[
 (Z^3-Z^{-3})P(Z)=Z^{2m+3}-Z^{-2m-3}+Z^m-Z^{-m}.
\]
Grouping terms into pairs of exponent difference $3(m+1)$ gives
\[
 K_A=[-2m,m-3]_6\ \cup\ [3-m,2m]_6,
\]
where the subscript is the step. The two progressions cannot overlap since their Laurent coefficients add and $P$ has no repeated coordinate. If $3\mid m$ they do overlap. Otherwise they avoid multiples of three, as do $K$ and $h$. Since $K=-K$, each nonzero residue modulo three contains $(m+1)/2$ of its members.

For each colour consider its coverage of $K\times(K\setminus\{h\})$ in the translated coordinates. Fix a nonzero row residue $y$ and either nonzero column residue. One of the two diagonal labels is zero modulo three and the other is $-y$ modulo three. When the chosen row class has $(m+1)/2$ elements, the perimeter bound needs at least $m-1$ diagonal occurrences from these two residues, so at most one pool member lies in the third residue. The other row class has $(m-1)/2$ elements against $(m+1)/2$ columns; because these side lengths differ by one, Lemma~\ref{hb:binomial-duality} raises the lower bound from $m-2$ to $m-1$, again allowing at most one pool member in the remaining nonzero residue. Hence each colour has at most two labels outside residue zero. At least $m-4$ queens per colour have both centred labels divisible by three and therefore have column coordinate congruent to $t$ modulo three. Together they require $2m-8>\lceil4m/3\rceil+1$ such occurrences, for $m\ge17$. This exceeds the board capacity since the centre column accounts for the sole repeat. This rules out $w=2a$.

\subsubsection{When $w<2a$}\label{hb:odd-quarter-frames:w-less-than-two-a}

Put $D=A+a$ and $C=A-a$. On either row class every label matches exactly one row at radius $A$ and every label of the other colour matches exactly one row at radius $a$, by strictness of the two spans. Thus each colour's labels give a perfect matching between $R_0$ and $R_1$: the two rows of a matched pair differ by $C$ or $D$.

If $W<D$, only distance $C$ occurs. The graph on the real line with edges of length $C$ is a disjoint union of paths on these finite row sets, so its perfect matching is unique. Thus the two colour matchings coincide. For a pair of centre $u$, the two rows are $u\pm C/2$ and the two labels are $u\pm D/2$, because the distances $A,a$ exchange their roles. Write $H$ for the $m$ pair centres, counted with multiplicity. Its extreme midpoint is $c$ since $R=H\pm C/2$. All $|u-c|\le(W-C)/2<D/2$. The upper-side hits of the positive labels and the lower-side hits of the negative labels each give exactly the positive interior column radii, so $\{|u-c+(D-W)/2|:u\in H\}=\{|u-c-(D-W)/2|:u\in H\}$ as multisets. By Lemma~\ref{hb:two-radius-symmetry}, $H$ and $R$ are symmetric about $c$, and $c=M/2$ by the row mean. This gives the wide-frame contradiction above.

It remains that $W=D$. Translate the lower extreme row to zero. The only possible row pair at distance $D$ is then $0,D$. At radius $A$ on row zero the two possible labels are $A,-A$;
the latter is tangent and cannot have its second boundary hit. At radius
$A$ on row $D$ the tangent label $D+A$ is likewise excluded, leaving
$D-A=a$. The label $A$ also serves radius $a$ on row $D$ since $D-a=A$,
and the label $a$ serves radius $a$ on row zero. Thus each of the two
colour matchings pairs row zero with row $D$, exchanging the two radii. Removing those endpoints leaves only edges of distance $C$, again forcing identical matchings on the remaining rows. About the frame midpoint $D/2$, the exceptional pair contributes rows $\pm D/2$ and labels $\pm C/2$. Each other pair has a signed centre $u$, rows $u\pm C/2$ and labels $u\pm D/2$. Here $|u|<a$ since these rows are strictly interior. The horizontal-side hits of the regular labels give the radii $|u|$, alongside the exceptional radius $a$ and the outer radius $A$. Denote the set of regular centres by $T$. These hits cannot repeat or be zero. In coordinates with lower row zero the complete lists read
\[
 \begin{aligned}
 X&=\{\pm A,\pm a\}\cup(\pm T),\\
 R&=\{0,D\}\cup(T+a)\cup(T+A),\\
 L&=\{a,A\}\cup T\cup(T+D).
 \end{aligned}
\]
The $m-1$ members of $T$ have distinct nonzero absolute values less than $a$. Precisely $(m-1)/2$ have either parity, since each column parity contains $m+1$ coordinates and the two large radii have opposite parity. Also $\mu=\sum T/m$ is integral, since it is the difference of the board and frame row midpoints, both half-integers.

Write $e,o$ for the even and odd elements of $\{A,a\}$. For the even rows in the displayed coordinates,
\[
 S=\sum_{r\in R,\,2\mid r}r=m\mu+(m-1)D/2.
\]
The sums of the even and odd labels exceed $S$ by $e$ and $o$, respectively, by counting the two parities of $T$. On each of the two column parity grids against these even rows, the identity~\eqref{eq:hb:balanced-colours:1} gives $(V-S)^2\equiv S^2\pmod m$, where $V$ is its colour's label sum. Thus $m\mid A^2-a^2$ and $m\mid D^2-4a^2$. Subtracting the latter expression from twice the former yields
\[
 m\mid(A-a)^2.
\]
Finally $a\ge m$ because the $m-1$ distinct positive inner radii are less than $a$. Therefore $A-a\le m$. Equality would force $A=2m$, $a=m$, whereas the common row span $w=A+A'$ is at most $2a$ and $A'>0$. Thus $0<A-a<m$, impossible when $m$ is squarefree. This proves the theorem for squarefree $m$.

\subsection{Prime divisors of the two radii}\label{hb:odd-quarter-frames:prime-divisors-of-the-two-radii}

Since $m\nmid C$ but $m\mid C^2$, choose a prime $p$ with $v_p(C)<v_p(m)$. Then $p\mid C$ and $p^2\mid m$. Also $m\mid A^2-a^2=CD$, so $p\mid D$. The odd prime $p$ therefore divides $A,a$. Put $q=m/p$. For residues $j$ modulo $p$ let $T_j$ be the members of $T$ in that residue, and put $k_j=|T_j|+[j=0]$. Their sum is $m$. From the explicit lists above, the numbers of row and label coordinates in residue $j$ both equal $2k_j$. The column count is $k_j+k_{-j}+2[j=0]$.

The grid on columns of residue zero and rows of residue $j$ uses only the two label families of residue $j$. For $k_j>0$, the grid bound gives $k_0+1+k_j\le2k_j+1$, so $k_0\le k_j$. Let $I$ consist of the residues with $k_j>0$. It cannot consist of zero alone: then the $m-1$ distinct absolute values of $T$ would all be positive multiples of $p$ less than $a<2m$. There are fewer than $2m/p<m-1$ such multiples.

Suppose $I$ is proper and contains a nonzero residue. Choose a nonzero $i$ with $k_i=J=\max_j k_j$, possible since $k_0$ is a minimum on $I$. If $k_0\ge2$, each $j\in I$ has at least two column coordinates. The grid on those columns and the $2J$ rows of residue $i$ must use both diagonal families: a single slope would need at least $2J+2-1$ labels, by the elementary sumset bound on the real line. Thus $i+j,i-j\in I$ for every $j\in I$. In particular $i+I=I$, which forces $I$ to be the entire group. Hence a proper $I$ has $k_0=1$. On the grid of column residue $i$ and row residue $i$, the perimeter bound now gives
\[
 J+k_{-i}+2J-2\le2k_0+2k_{2i}\le2+2J.
\]
Thus $J\le4$, whereas $J\ge m/|I|>m/p\ge p$. This is impossible for $p\ge5$; for $p=3$ it also fails since $m\ge17$ gives $J>17/3>5$.

Consequently $I$ is the full group. For any nonzero $j$, if $k_j+k_{-j}\ge2q+1$, the perimeter bound on columns of residue $j$ and rows of residue $i$ gives, by integrality,
\[
 k_{i-j}+k_{i+j}\ge k_i+q
\]
for all $i$. Summation forces equality everywhere. With $u_i=k_i-q$, the recurrence $u_{i+j}=u_i-u_{i-j}$ gives $u_{i+3j}=-u_i$ and $u_{i+6j}=u_i$. If $p=3$ all $u_i$ vanish by the first identity; otherwise periodicity modulo $p$ makes them constant by the second, and the recurrence makes that constant zero. This contradicts $k_j+k_{-j}\ge2q+1$. Therefore $k_j+k_{-j}\le2q$ for all nonzero $j$. Summing over these residues gives $k_0\ge q$. As $k_0$ is a minimum, this proves $k_j=q$ for every residue.

For $j\ne0$, restrict to columns of residue zero and rows of residue $j$. This is a full wide grid of size $(2q+2)\times2q$, covered by $2q$ labels of residue $j$ in each family. Its column set is symmetric and has extrema $\pm A$. Its rows are $T_j+\{a,A\}$ and its labels are $T_j+\{0,D\}$. Thus it has the paired form used in the case $W<D$, with row separation $C$, label separation $D$, and pair centres $T_j+D/2$. Its row span is $\operatorname{span}(T_j)+C<D$ since every member of $T$ has absolute value less than $a$. The same upper- and lower-side argument gives central symmetry of both the rows and the labels about the subframe midpoint. Translating the rows and labels to their common centre, Lemma~\ref{lem:symmetric-wide-descent} gives an arithmetic progression of $2q$ labels. The lower half of this progression is $T_j$ and the upper half is $T_j+D$, since $\operatorname{span}(T_j)<D$. Its step $d$ is divisible by $p$ and $D=qd$, so $m\mid D$. As $2m<D<4m$, this gives $D=3m$ and $d=3p$.

The span of $T_j$ is now $D-3p$. As $T_j\subseteq[1-a,a-1]$, we have $D-3p\le2a-2=D-C-2$. Thus $C\le3p-2$; since $C$ is an odd positive multiple of the odd prime $p$, $C=p$. The relations $C<m$ and $m\mid C^2$ give $m=p^2$. In particular $p\ge5$ as $m\ge17$.

We finish by comparing the residue progressions. For $j=1,\ldots,p-1$ let $h_j$ be the midpoint of the $p$-term progression $T_j$. It belongs to $T_j$, so $h_j\equiv j\pmod p$. Using $a=(3p^2-p)/2$ and the half-span $3p(p-1)/2$, the interval $[1-a,a-1]$ gives $|h_j|\le p-1$. Hence $h_j=j+p\epsilon_j$ with $\epsilon_j\in\{0,-1\}$. All labels of residue $j$ are congruent to $h_j$ modulo $3p$. The rows of this residue occupy the two distinct residues $h_j+p,h_j-p$ modulo $3p$, since $\{a,A\}\equiv\{p,-p\}\pmod{3p}$.

Take a column $x\in T_1$ and rows of residue $j$ for $2\le j\le p-2$. The two row residues must be covered by the two available label residues. As each family gives only one choice modulo $3p$, we have
\[
 \{h_{j-1}+h_1,h_{j+1}-h_1\}=\{h_j+p,h_j-p\}\pmod{3p}.
\]
Adding the two elements gives $\epsilon_{j-1}+\epsilon_{j+1}-2\epsilon_j\equiv0\pmod3$. This second difference lies between $-2$ and $2$, so it is zero. All $\epsilon_j$ are constant, since they form an arithmetic progression in $\{0,-1\}$ of length $p-1\ge4$. Reflection of the rows about the frame midpoint replaces $T_j$ by $-T_{p-j}$ in all three defining lists (the label set becomes $D-L$). It interchanges the two constant choices, so take $h_j=j$. At $j=2$ the first member on the left is then $h_2$, which is neither of the required residues. This rules out the final possibility and proves Theorem~\ref{thm:odd-quarter}.
\section{Unequal parity profiles on boards of order divisible by eight}\label{hb:eight-unequal}

We prove Lemma~\ref{lem:even-quarter-profile}. For even $m$, a bichromatic half-size cover on $Q_{4m}$ must have exactly $m$ empty rows and columns of each parity.

\subsection{A rectangle with two more columns than rows}\label{hb:eight-unequal:a-rectangle-with-two-more-columns-than-rows}

\begin{gridprop}[Signed blocks in a wide rectangle]\label{prop:signed-blocks}
Let $q\ge3$ be an integer. Let $X=-X$ and $R$ be real coordinate sets
of sizes $2q+2$ and $2q$, and let $L$ be a set of $2q$ real labels.
Suppose every $(x,y)\in X\times R$ has $y-x\in L$ or $y+x\in L$.
Write $A>a$ for the largest two positive elements of $X$. Translate
$R,L$ together so that $\min R=0$ and put $W=\max R$.
Then $W\le A+a$. If $W<A+a$, both $R$ and $L$ are symmetric about $W/2$.

If $W=A+a$, put $c=(A-a)/2$ and $d=(A+a)/2$. For some integer
$1\le r\le q$ and some set $T$ of $q-r$ real numbers with distinct
nonzero absolute values less than $a$, we have
\begin{equation}\label{eq:hb:eight-unequal:1}
\begin{aligned}
 X&=\{\pm(d+c-2ic):0\le i\le r\}\cup(\pm T),\\
 R-d&=\{\pm(d-2ic):0\le i<r\}\cup(T\pm c),\\
 L-d&=\{\pm(2i+1)c:0\le i<r\}\cup(T\pm d).
\end{aligned}
\end{equation}
All entries are distinct within each set. Here $T\pm c$ denotes the
union of $T+c$ and $T-c$, and likewise for $T\pm d$.
Let $u=q^{-1}\sum_{t\in T}t$, the common mean of $R-d$ and $L-d$.
If $u=0$ then $T$ is empty. If $u\ne0$, at least one of the following equalities holds.
\begin{equation}\label{eq:hb:eight-unequal:2}
r=1,\qquad r=q-1,\qquad d=2qc,\qquad d=(r+1)c,\qquad d=(q+r-1)c.
\end{equation}
In three of these cases the mean also satisfies
\begin{equation}\label{eq:hb:eight-unequal:3}
\begin{array}{c|c}
 r=1 & (qu)^2=(q-1)^2c^2\\
 r=q-1 &(qu)^2=(2qc-c-d)^2\\
 d=(q+r-1)c &(qu)^2=(q-r)^2c^2 .
\end{array}
\end{equation}
\end{gridprop}

\begin{proof}
Write $m=q$ and $g=2m$ for the coefficient calculation.
Lemma~\ref{lem:wide-frame-span} gives the span bound and the symmetry
when $W<A+a$. It remains to classify $W=A+a$.

Write $C=A-a$, $D=A+a$. The vertical span is smaller than $2A$, so the two extreme columns use every diagonal exactly once. The $4g$ boundary targets use every diagonal twice. In particular each diagonal also hits an open horizontal side. The extreme columns place every label in $[-A,a]\cup[A,D+A]$. The corner labels $a,A$ are forced because the alternative diagonals are tangent. For each interior column radius $p<a$, the bottom side needs one of $p,-p$, and the top needs one of $D+p,D-p$. All these hits are distinct. Thus there are two signed choices $U,V$ of the same $m-1$ inner radii, with
\[
 R=\{0,D\}\cup(A+U)\cup(a+V),\qquad
 L=\{a,A\}\cup U\cup(D+V).
\]
The formula for $R$ follows from the vertical-side hits.

For $b\in U\setminus V$, its negative is in $V\setminus U$. On row $A+b$ at radius $a$, the candidate $D+b$ is unavailable, so $C+b\in L$. Likewise row $a-b$ forces $D-(C+b)\in L$ since $-b$ is unavailable. If $C+b\ne a$, then $C+b<A$ and $D-(C+b)>a$. The two required labels belong to $U$ and $D+V$, respectively, using the gap $(a,A)$ and exclusion of $A$ in the first expression. Thus $C+b\in U\setminus V$. Repeating these steps shows
\[
 U\setminus V=\{a-iC:1\le i<r\}
\]
for some $1\le r\le m$, including the empty set when $r=1$.

Take $T=U\cap V$. Its size is $m-r$, and its elements are common
signed choices of distinct inner radii. Substituting $U\setminus V$
and its negative $V\setminus U$ into the formulas for $X,R,L$ gives
\eqref{eq:hb:eight-unequal:1}. Summing the rows and labels there shows
that both have mean $u$ relative to $d$.

\paragraph{Interpolation identities for the common signs.}
For a set $B$ of size $s$ let $H_i(B)=[w^i]\prod_{b\in B}(1-wb)^{-1}$ and $E_i(B)=[w^i]\prod_{b\in B}(1-wb)$. Set $Y=R-d-u$, $K=L-d-u$, so all three inputs $X,Y,K$ have mean zero. Define
\[
 f_{ij}(b)=\frac{[t^{2m+b}](1-t)^{2m-i}(1+t)^{2m-j}}{(-1)^m\binom{2m}{m}}.
\]
If $0\le1-b\le h$, the following quantity vanishes:
\[
 B_h(b)=\sum_{i+j+v+w=h}E_i(K)E_j(K)H_v(X)H_w(Y)f_{ij}(b+v).
\]
Indeed the covering polynomial $P=\prod_{l\in K}(y-x-l)(y+x-l)$, multiplied by $x^{1-b}y^{h-1+b}$, vanishes on $X\times Y$. Apply the product of the two leading-coefficient remainder functionals. On $x^{s-1+i}$ the one-variable functional for a set of size $s$ is $H_i$ of that set. This gives the displayed identity.

First suppose $u=0$ and $T$ is nonempty. Some odd power sum of $T$ of degree $h\le |T|$ is nonzero, by Newton's identities and the distinct nonzero absolute values. Take the least such $h$. Since $\sum T=0$, we have $h\ge3$. Both $Y$ and $K$ have the same first nonzero odd power sum, equal to twice that of $T$. Thus $B_h(b)=0$ for every even $b$ in $[1-h,1]$ forces $f_{00}(b)=2f_{h0}(b)$: every lower-weight product contains a vanishing odd moment. For $h=3$, direct expansion at $b=0$ gives $f_{30}(0)=-(g+2)/(4(g-1))$, whereas $f_{00}(0)=1$.

For odd $h\ge5$, the available even indices $j=g+b$ ($b\in[1-h,1]$ even) contain an interior even triple $\{j-2,j,j+2\}\subset[0,2g-h]$, so Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) excludes proportionality of $(f_{h0}(b))$ and $(f_{00}(b))$. This rules out $u=0$ for nonempty $T$.

For $u\ne0$, put $z_j=\sum_{t\in T}(t-u)^j$, so $z_0=m-r$, $z_1=ru$. Equations $B_2(0)=B_3(0)=0$ successively determine $z_2,z_3$. For $h=4,5$ put
\[
 J_h=[z_h]B_h(-2)\,B_h(0)-[z_h]B_h(0)\,B_h(-2),
\]
where the bracket denotes the linear coefficient, and substitute the values of $z_2,z_3$. Write
\[
 Q=c^2(m^3-4m^2+3mr^2+2m-2r^2)
   +cd(-3mr+3m-r^2+2r-1)+d^2(r-1).
\]
Expansion gives
\[
 J_5=\frac{16r u(c+d)(cr-d)}{(m+1)(2m-3)(2m-1)}
        \bigl(m^2(m-2)u^2-Q\bigr).
\]
The factor $cr-d$ cannot vanish: if $d=cr$ then the last signed column coordinate $d+c-2rc$ in \eqref{eq:hb:eight-unequal:1} is $-a$, repeating a column radius already present (and $r=1$ would give $a=0$). Substitute $u^2=Q/(m^2(m-2))$ into the fourth-weight equation. It gives
\[
 J_4=\frac{10m(2c+d)(2m+1)(r-1)(2mc-d)(r+1-m)((r+1)c-d)((m+r-1)c-d)}
 {(m-2)(m+1)^2(m+2)(2m-3)(2m-1)}.
\]
Since $J_4=0$, this proves \eqref{eq:hb:eight-unequal:2}. Substituting the three specializations in $Q/(m-2)$ gives \eqref{eq:hb:eight-unequal:3}. The symbolic checker (\file{code/frame/check_wide_block_moments.py}) expands the common coefficient formula for all four weights using exact rational functions.

\end{proof}

\subsection{Applying the identities on the board}\label{hb:eight-unequal:applying-the-identities-on-the-board}

At $m=2$ the established domination number of $Q_8$ is five~\cite[Proposition~21]{Weakley}. Assume $m\ge4$. If a parity class of empty columns has size at least $m+2$, the \HBref{hb:wide-frames}{parity-grid and reflection reductions} give exactly $m+2$ columns in that class, $m$ empty rows of each parity, and $m$ queens of each colour. The high column class already has its full reflection about its integer centre. After adjoining reflected empty columns of the other parity, the complete grid has sizes $2m+2,2m$, with common sum and difference labels. Its centre in original board coordinates is $2m-1$ or $2m$. Indeed the sums of the at most two adjoined or excess column coordinates give $2m(2t-(4m-1))$ for column centre $t$, as in the \HBref{hb:odd-quarter-frames}{column-sum calculation}. Reflecting the board permits $t=2m-1$. Thus $A\le2m$, and if $A=2m$ then $A$ lies in the low column class: its reflected column $-2m$ is off-board. There are $m-1$ distinct positive inner radii below $a$, giving $a\ge m$.

The full empty rows have mean $(4m-1)/2$, by Lemma~\ref{hb:grid-bound} on the reflected grid $X\times R$ and single occupancy of every occupied row. If $W<D$ the full rows and labels are centrally symmetric by Lemma~\ref{lem:wide-frame-span}; the same holds for $T=\varnothing$ in \eqref{eq:hb:eight-unequal:1}. In both cases Lemma~\ref{lem:wide-board-exclusion} forces every queen onto the centre column, contradicting the empty-column count. We may therefore apply Proposition~\ref{prop:signed-blocks} with $q=m$ and $u\ne0$ throughout the board calculation below. The board row mean gives
\begin{equation}\label{eq:hb:eight-unequal:4}
2u=4m-1-2y_0-D,
\end{equation}
where $y_0$ is the smallest empty row in board coordinates.

\begin{itemize}
\item If $r=1$, equations \eqref{eq:hb:eight-unequal:3} and \eqref{eq:hb:eight-unequal:4} give $m\mid C$. Since $0<C\le m$, this forces $C=m$, $A=2m$ and $a=m$. The inner radii are exactly $1,\ldots,m-1$, so the even radii $2,4,\ldots,m,2m$ constitute the high class. This contradicts the preceding restriction on $A=2m$.
\item If $d=2mc$, then $A=(2m+1)C/2$. Integrality makes $C$ even, giving $A>2m$.
\item If $d=(r+1)c$ and $r\ge2$, the column entries at indices $2$ and $r$ in \eqref{eq:hb:eight-unequal:1} are negatives of one another. At $r=2$ the common value is zero. Both violate the indicated cardinalities.
\item Suppose $r=m-1$, so $T=\{t\}$. The middle line of \eqref{eq:hb:eight-unequal:3} gives $|t|=|mC-A|$. If $C$ is even, every column in \eqref{eq:hb:eight-unequal:1} now has the parity of $A$, which is impossible. For $C$ odd, $D$ is odd and \eqref{eq:hb:eight-unequal:4} makes $t=mu$ a nonzero multiple of $m$. Since $|t|<a<2m$, $|t|=m$. Thus $A$ is a multiple of $m$, hence $A=2m$. Its parity class is low, making $a$ the largest high-class radius. As $r\ge2$, \eqref{eq:hb:eight-unequal:1} puts $0,2a=D-C$ among the uncentred empty rows. These rows are of the same parity and their separation is the entire high-class diameter $2a$. However, covering their $2(m+2)$ high-column targets needs at least $2(m+2)-2>2m$ diagonals: only the two corner-to-corner lines could serve both rows. This exceeds the $2m$ diagonal occurrences of their colour.
\item Finally take $d=(m+r-1)c$ with $1<r<m-1$. Then $A=(m+r)C/2$, $a=(m+r-2)C/2$. The bounds $m\le a<A\le2m$ give $C\in\{2,3\}$. Equations \eqref{eq:hb:eight-unequal:3} and \eqref{eq:hb:eight-unequal:4} give $m\mid rC$. If $C=3$, then $r\le m/3$ from the upper bound on $A$, so $r=m/3$ and $A=2m$. The same contradiction on rows $0,2a$ applies.
\item For $C=2$ we have $r=m/2$, $D=3m-2$. The $r+1$ column radii $|A-iC|$ comprise the whole high class, and every common radius in $T$ has the other parity. The odd rows of the uncentred frame are precisely $(T+a)\cup(T+A)$, and the label pool for these rows and the high columns is $T\cup(T+D)$. This is itself a lossless $(m+2)\times m$ rectangle. Relative to its pair centres, its rows and labels have offsets $\pm c$ and $\pm d$, respectively. The row span $w=\operatorname{span}(T)+C$ is strictly smaller than $D$, since $|t|<a$. The upper-side hits of the upper label half and the lower-side hits of the lower half give the same multiset of absolute interior column radii. If $t_*$ is the midpoint of the extrema of $T$, these multisets are $|T-t_*+(D-w)/2|$ and $|T-t_*-(D-w)/2|$. Lemma~\ref{hb:two-radius-symmetry} gives symmetry of $T$ about $t_*$, so this local rectangle has symmetric rows and symmetric labels. After centring the rows and labels, Lemma~\ref{lem:symmetric-wide-descent} makes its $m$ labels an arithmetic progression. Its two disjoint ordered halves are $T,T+D$, so its step is $D/(m/2)=6-4/m$. All labels have the same integer parity, so the step must be an even integer, impossible for $m\ge4$.

\end{itemize}
This exhausts \eqref{eq:hb:eight-unequal:2} and excludes a column parity class of size $m+2$.

\subsection{Two repeated column occurrences}\label{hb:eight-unequal:two-repeated-column-occurrences}

The remaining unequal-column profiles, after transposition, have $m+1$ empty columns of one parity, and $m$ empty rows of each parity. If the other column class also has $m+1$ members, the full empty grid is again $(2m+2)\times2m$. Lemma~\ref{lem:quarter-wide} gives a symmetric column set and common labels in centred column coordinates. The column centre is the board midpoint: both parity classes have odd cardinality, and reflection about an integer would fix a point in each one, which is impossible. The \HBref{hb:wide-frames}{column-sum formula} therefore gives the midpoint. Thus every column radius is a half-integer, and $A\le2m-1/2$.

If the full rows and labels are symmetric they are centred on the board row midpoint, by the mean identity. Lemma~\ref{lem:symmetric-wide-descent} then makes every centred label an odd multiple of $A-W/2$, a positive integer because the row midpoint and the column radii are half-integers. The average of any two such labels is an integer, whereas every queen row has half-integer coordinate in this frame. Hence \eqref{eq:hb:eight-unequal:1}--\eqref{eq:hb:eight-unequal:4} apply with $u\ne0$.

Since $2\sum T=m(4m-1-2y_0-D)$ is even while each $2t$ is odd, $m-r$ is even. This eliminates $r=1,m-1$. It also eliminates $d=(m+r-1)c$, which would give integral $A=(m+r)C/2$. The same repeated-radius calculation eliminates $d=(r+1)c$. Finally, if $d=2mc$, then $A=(2m+1)C/2$ forces $C=1$ and $D=2m$. The $m+1$ radii of $X$ use all the half-integers from $1/2$ to $m+1/2$. In particular the two extreme board columns, of radius $2m-1/2$, are occupied. On the other hand the lower labels in $U$ have absolute value at most $a-1$ and the upper labels belong to $D+V$ with the same bound on $V$. The corners $a,A$ lie between $1-a$ and $D+a-1$ as well. Thus the spread of the full label set is at most $D+2a-2=4m-3$. A queen in an extreme column would require two labels separated by $4m-1$. This excludes this last case.

Let $N_x,N_y,N_s$ count queens with odd column, odd row and odd sum label, respectively. Since $x+y$ is a queen's sum label, $N_x\equiv N_y+N_s\equiv m+m=0\pmod2$. The profile $m+1,m-1$ with no repeated column would give odd queen-column totals $m-1,m+1$, so is impossible. Consequently an unequal-column profile must have $m+1,m$ empty columns, with precisely one repeated column. The repeat must be in the high empty parity, giving $m$ queen occurrences in either column parity and $m/2$ queens in each coordinate parity cell. On either high-column grid of size $(m+1)\times m$, the mean identity equates the sum of the $m$ queen rows of that colour to the sum of the $m$ empty rows of a single parity. This sum is even, while exactly $m/2$ of the queens have odd row. Thus $4\mid m$ is necessary.

There is a further constraint if the two empty row parity classes have different coordinate sums. For each colour write $U,V,J$ for the sums of queen column coordinates, row coordinates and products of the two coordinates. Apply Lemma~\ref{hb:square-moments}(\ref{sq:even}) to any $m$ high columns and the $m$ empty rows of that colour. The row-coordinate mean identity gives $mJ=UV$. On the grid with the $m$ low columns and the opposite empty row class, the same covariance identity now gives $(\sum C_L-U)(\sum R_{1-j}-V)=0$. Since $V=\sum R_j$, the unequal row sums give $U=\sum C_L$ for both colours.

\subsection{One repeated column}\label{hb:eight-unequal:one-repeated-column}

We exclude the last unequal profile. Take $m\ge8$, since $\gamma(Q_{16})=9$ excludes $m=4$ \cite[Proposition~21]{Weakley}. Write $H,L_x$ for the column parity classes, of sizes $m+1,m$, and $Y_0,Y_1$ for the row classes, both of size $m$. Let $D_j,S_j$ be the difference and sum labels covering $H\times Y_j$, counted with multiplicity. They also cover $L_x\times Y_{1-j}$.

We need two facts about third moments. Centre the rows at the board midpoint. Regardless of the column origin, the eight third moments of
\[
 H,L_x,Y_0,Y_1,D_0,S_0,D_1,S_1
\]
are determined by the first and second moments. Further, if the first moments of the eight sets in this order are $(h,0,v,-v,v,v,-v,-v)$, then
\begin{equation}\label{eq:hb:eight-unequal:5}
p_3(H)=h^3,\quad p_3(L_x)=0,\quad p_3(D_j)=p_3(S_j)\quad (j=0,1).
\end{equation}

To verify these facts, use the same interpolation formula as above for the five grids $H\times Y_0,H\times Y_1,L_x\times Y_1,L_x\times Y_0$ and the full grid, using their own label families. For degree $g$ in each slope, $e=2g-|C|-|R|+2$ and weight $w$, use the multipliers $x^a y^{w-e-a}$ in increasing order of $a$. The coefficient of the term $H_i(C)H_j(R)E_d(D)E_s(S)$ is the normalized coefficient of $z^{|C|-1-a+i}$ in $(1-z)^{g-d}(1+z)^{g-s}$ when $i+j+d+s=w$. At weight three the zero-indexed rows $0,1,3,4,6,7,10,11$ give an invertible system on all eight new moments. Its determinant, writing $t=m/2$, is
\[
 \frac{-2t^7}{729(t+1)^2(2t-1)^4(2t+1)(4t-1)^2}.
\]
For the first moments specified in \eqref{eq:hb:eight-unequal:5}, solve first at weight two using rows $0,1,2,3,6$ and column indices $0,1,2,4,6$, leaving $p_2(Y_1),p_2(S_0),p_2(S_1)$ arbitrary. This minor has determinant $-t^4/(16(t+1)(2t-1)^2(2t+1))$. Substituting in the weight-three system gives \eqref{eq:hb:eight-unequal:5}. The exact symbolic calculation (\file{code/frame/check_single_repeat_moments.py}) verifies both minor determinants and all four identities.

\textbf{Equal row sums.} If $\sum Y_0=\sum Y_1$ in board coordinates, the mean identity puts both at the board row midpoint. Reflect the full arrangement about that midpoint, tracking the two reflected row sets in their original order. Reflection leaves each of the eight moment sequences unchanged through degree two: the row sums vanish in centred coordinates, $D_j,S_j$ are interchanged and negated, and the equality of their second moments follows from the zero covariance within each colour. The cubic uniqueness therefore gives $p_3(Y_j)=0$ and $p_3(D_j)=-p_3(S_j)$.

In each individual high-column grid these first three moments force row reflection in every degree. Transpose the grid so that its row set becomes the reflected coordinate set, of size $m$, and the unchanged axis has size $m+1$. At weight $s$, comparison with the reflected input gives the reflection equations of Lemma~\ref{lem:quarter-wide} on the odd indices $j\in[m-s,m-1]$. For every even $s\ge4$, Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}) gives $(f_{m-3},f_{m-1})\ne(0,0)$. For odd $s\ge5$ the interval contains an interior odd triple $\{j-2,j,j+2\}\subset[0,2m-s]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear independence. These are precisely the equations for the odd coordinate moment and the difference of the two label moments in the transposed frame. Thus every odd moment of each $Y_j$ through degree $m-1$ vanishes. Newton's identities make each $Y_j$ symmetric about the board row midpoint. Reflection about this half-integer reverses the parity of a board row, whereas every member of $Y_j$ has the same parity. This excludes equal row sums.

\textbf{Unequal row sums.} Centre the columns at the shared mean of $L_x$ and each colour's queen columns, established in the previous section. The first moments now have the pattern in \eqref{eq:hb:eight-unequal:5}, since each colour's row sum agrees with its high-grid row set. Put $Z=H\mathbin{\dot\cup}\{-h\}$ as a multiset in these coordinates. Its first and third moments vanish by \eqref{eq:hb:eight-unequal:5}. The two label pools of each colour likewise agree through degree three, using zero covariance for degree two. Applying Lemma~\ref{lem:augmented-column-reflection} to $H,Y_j,D_j,S_j$ for each colour gives $Z=-Z$ and $D_j=S_j$ as multisets.

If $h=0$, then $H=-H$. Since $H$ has odd size, the column origin is an actual high-parity board column. Reflecting all empty columns across it preserves the complete diagonal covering, so the grid bound gives at most $2m+2$ reflected columns in all. The hull of $L_x$ has size at most $m+1$. If it had size $m+1$, its extra nonzero coordinate would equal the difference of the coordinate sums of the hull and $L_x$, both zero. Thus $L_x=-L_x$. All $2m+1$ empty columns and the $2m$ queen column occurrences now have the same mean in board coordinates, contradicting Lemma~\ref{hb:single-repeat-congruence}.

Take $h\ne0$. The adjoined $-h$ is a new column, for otherwise $h$ would also occur twice in the symmetric multiset, although $H$ is a set. We have $h\in H$. At least one pair of opposite coordinates in $Z$ belongs entirely to $H$; its two board indices have the same parity, so the column origin is integral. Thus $Z$ consists of $m+2$ columns of the high parity, and the grid bound forces $L_x=-L_x$ since its reflected hull can have at most $m$ columns. We again have a lossless full wide rectangle with common labels, even after separating by colour. There is one adjoined empty column and one repeat. The \HBref{hb:odd-quarter-frames}{column-sum argument} gives the origin $2m-1$ after a possible board reflection; in particular $A\le2m$. The same symmetric-frame contradiction applies, and the remaining full frame satisfies \eqref{eq:hb:eight-unequal:1}--\eqref{eq:hb:eight-unequal:4}. If $A=2m$, the off-board index $-2m$ must be the single adjoined high column. We give the corresponding modifications to the arithmetic cases above.

For $r=1$ we still obtain $A=2m$, $a=m$, and $T$ must choose the same sign for all of $1,\ldots,m-1$ to attain $|\sum T|=m(m-1)/2$. Reflect rows to take the positive signs. Equation \eqref{eq:hb:eight-unequal:4} gives $y_0=0$. The top $m-1$ board rows are occupied. They are also the $m-1$ largest labels $3m+1,\ldots,4m-1$ in each family. Descending from the top row forces its queen's two labels both to equal the row coordinate, since their average is that coordinate and each family uses every label exactly once. This puts $m-1$ queens on the centre column, although there is only one repeat.

The cases $d=2mc$, $d=(r+1)c$ with $r\ge2$, and $C=2$ in the last line of \eqref{eq:hb:eight-unequal:3} are excluded exactly as above. In the last case the local high class includes the adjoined column; its grids remain covered by the appropriate colour because $D_j=S_j$ individually. If $r=m-1$, an even $C$ still places every column in the same parity. For odd $C$ we again have $|t|=m$ for the single $t\in T$, $A=2m$ and $|mC-A|=m$. Thus $C=1$ or $3$. If $C=1$, $D=4m-1$ is the entire board row span, forcing $u=0$ by \eqref{eq:hb:eight-unequal:4}. If $C=3$, the $2m-2$ labels in the arithmetic block all belong to one residue modulo three in the original frame with minimum row zero: they are $a-iC,A+iC$ with $0\le i<r$ and $A\equiv a\pmod3$. At least $2m-4$ queens use that residue in both label families, so their distinct rows all belong to a single residue modulo three. This exceeds $\lceil4m/3\rceil$ for $m\ge8$.

The final possibility is $C=3,r=m/3,A=2m,a=2m-3,D=4m-3$. Here $12\mid m$. In each residue $j$ modulo three let $T_j$ be the members of $T$ in that residue and put $k_j=|T_j|+r[j=0]$. On translating rows back to minimum zero, the full frame has $2k_j$ rows and $2k_j$ labels in residue $j$, and $k_j+k_{-j}+2[j=0]$ columns. For $k_j>0$, the residue-zero columns against the rows of residue $j$ give $k_0\le k_j$ by the grid bound. The support cannot consist of zero alone: the $m+1$ distinct positive column radii would all be multiples of three at most $2m$. Choose a nonzero $i$ with $k_i$ maximal, possible since $k_0$ is a minimum on the support. In each supported column residue $j$ there are at least $k_0\ge r\ge4$ columns. Against the $2k_i$ rows of residue $i$ one slope alone would require more than $2k_i$ distinct labels, by the sumset bound on the real line. Thus $i+j,i-j$ belong to the support; in particular taking $j=i$ gives $-i=2i$ in the support. All three counts equal $r$, since $k_j\ge k_0\ge r$ and their sum is $m=3r$.

Now use the $2r+2$ columns of residue zero and the $2r$ rows of residue one. These rows are $(T_1+a)\cup(T_1+A)$ and both label families are $T_1\cup(T_1+D)$. The span of $T_1$ is less than $2a$. As in the $C=2$ case, this lossless rectangle has centrally symmetric rows and labels, and the labels form an arithmetic progression of step $D/r=12-9/m$. That step is not integral for $12\mid m$, contradicting integer labels. This excludes the last single-repeat case.

A parity class larger than $m$ forces both empty row classes to have exactly $m$ members by the grid bound and the lower bound of $2m$ empty rows. We have excluded every resulting column profile, and transposition proves Lemma~\ref{lem:even-quarter-profile}.
\section{Parity means and reflection on the four empty grids}\label{hb:even-square-variance}

\begin{gridlemma}[Equality of variances]\label{lem:even-square-variance} Suppose $g\ge4$ is even and the grid $X\times Y$, with $g$ distinct coordinates on each axis, is covered by $g$ difference and $g$ sum occurrences. Take the respective means of $X,Y$ as origins. Let $u,v$ be the coordinate sums of the $g$ queens in these translated axes. In terms of the label multisets $D,S$, these sums are $u=(\sum S-\sum D)/2$, $v=(\sum S+\sum D)/2$. Then
\[uv\left(\sum_{x\in X}x^2-\sum_{y\in Y}y^2\right)=0.\]
\end{gridlemma}
\begin{proof}
Put $P(x,y)=F(y-x)G(y+x)$ for the monic root polynomials of the two label lists, and denote the coefficients two places below their leading terms by $d_2,s_2$. Let $L_X,L_Y$ take the coefficient of degree $g-1$ after division with remainder by the respective grid polynomials. On degrees $g-1,g,g+1$ the values for $X$ are $1,0,X_2/2$ with $X_2=\sum x^2$, and likewise for $Y$.

Since $P$ vanishes on the grid, $L_XL_YP=0$. The leading part $(y^2-x^2)^g$ contributes zero, since the grid means are zero and $g-1,g+1$ are odd. The degree-$2g-1$ part is killed by the zero means. In degree $2g-2$ the product of the two first root coefficients also contributes zero, since $(y^2-x^2)^{g-1}$ contains no odd powers. The coefficients multiplying $d_2,s_2$ are opposites. The one for $d_2$ is $[z^{g-1}](1-z^2)^{g-2}(1+z)^2=2(-1)^{g/2-1}\binom{g-2}{g/2-1}\ne0$. Hence $d_2=s_2$.

Adjoin a virtual queen at $(-u,-v)$, so that each enlarged root list sums to zero. Its new second coefficients satisfy
\[d_2^+-s_2^+=d_2-s_2-(v-u)^2+(v+u)^2=4uv.\]
The enlarged polynomial still vanishes on the original grid. Apply $L_XL_Y$ to it. The maximum degree now exceeds $2g-2$ by four. With the two label sums and the two grid means zero, only a single fourth-degree contribution or two second-degree contributions are possible. The leading form $(y^2-x^2)^{g+1}$ contributes zero, since exponents $g-1,g+1,g+3$ are odd. The two fourth root coefficients also give zero. For example the coefficient for the difference list is $[z^{g-1}](1-z^2)^{g-3}(1+z)^4=0$, by equality of the middle binomial coefficients of odd order $g-3$. The product of the two second root coefficients gives zero by parity.

For a second root coefficient paired with a second axis moment, let $B=(-1)^{g/2}\binom{g}{g/2}$. The coefficients of $(1-z^2)^{g-1}(1+z)^2$ at $g-1,g+1$ are $-B,B$, respectively. Reflection in $z$ reverses both signs for the sum list. The remaining interpolation identity is therefore
\[0=\frac{B}{2}(X_2-Y_2)(d_2^+-s_2^+).\]
\end{proof}

\subsection{Equal parity-class means on both axes}\label{hb:even-square-variance:equal-parity-class-means-on-both-axes}

Suppose $n=8h$ in the equal-grid case of Appendix~\ref{hb:eight-unequal}, and the even and odd empty coordinate sets have the same mean on each axis. Use these common means as axis origins. It is impossible for both colours to have nonzero coordinate sums on both axes.

Indeed let $g=2h$ and write $C_0,C_1,R_0,R_1$ for the two parity classes on each axis. Both colours have $g$ queens. If both products of coordinate sums are nonzero, the lemma on the four grids $C_i\times R_j$ says that all four square sums coincide. We show that $C_0=C_1$ and $R_0=R_1$ in their respective centred axes, contradicting disjointness.

For any $3\le r\le g$ suppose the two column sets and the two row sets respectively agree in all power sums below $r$. Write $U,V$ for the column and row power-sum differences at $r$, subtracting class one from class zero. The same colour covers $C_0\times R_j$ and $C_1\times R_{1-j}$ with identical diagonal lists. Comparing the product interpolation identities for its diagonal polynomial multiplied by the monomials of degree $r-2$ gives
\[c_{a+r}U+(-1)^j c_aV=0,\qquad g+1-r\le a\le g-1,\qquad c_i=[z^i](1-z^2)^g.\]
All lower-moment contributions cancel. The coefficient of the new power sum in the complete homogeneous symmetric polynomial of degree $r$ is $1/r$ on either axis. Thus these equations require no new label moments. For odd $r$, take $a=g-1,g-2$ in turn to obtain $U=V=0$. For even $r$, take $a=g-2$ in both colours' equations; both coefficients are nonzero and the two signs give the same conclusion. Newton's identities now identify the two pairs of sets.

The two colours also cannot both have zero coordinate sum on the same axis. Suppose their column sums are zero. The common column mean is then the board midpoint: it is the mean of the empty columns and also of the singly occupied columns. We prove that each column parity set is symmetric about this midpoint, contradicting the fact that reflection in the half-integral midpoint interchanges parities.

Reflect a grid about its centred column axis. The two label families of its colour are exchanged and the rows stay fixed. The label first moments agree because $u=0$. The second moments agree by $d_2=s_2$ in the lemma's proof. In each comparison all column moments of degrees one and two also agree. If the moments agree below degree $r$, put $A=p_r(C_i)-p_r(-C_i)$ and $T=p_r(D)-p_r(S)$ for the colour in question. The same interpolation comparison now gives
\[c_{a+r}A=(1-(-1)^a)f_aT,\qquad g+1-r\le a\le g-1,\qquad f_a=[z^a](1-z)^{g-r}(1+z)^g.\]
At $r=3$ choose $a=g-1$. Reversal gives $f_{g-1}=-f_{g-2}$ and $c_{g+2}=c_{g-2}$. Binomial expansion yields $f_{g-2}/c_{g-2}=-(g+2)/(4(g-1))$. Each column class is used by both colours, so the column changes coincide and the two colour changes coincide. The union grid has twice each change but a different coefficient ratio at $2g$. Thus all third moments agree in these comparisons.

At even $4\le r\le g$ we have $A=0$. Some available odd $a$ has $f_a\ne0$, since the interval includes two odd indices two places apart in $[0,2g-r-1]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}) applies. Thus $T=0$. At $r=5\le g$, reversing the two odd indices gives even indices $g-2,g-4$. Put $q=g/2$. The difference between the ratios $f_a/c_a$ at these even indices is
\[\frac{5(q+1)(2q+1)}{4(q-1)(2q-3)(2q-1)}\ne0.\]
Reversal preserves $c_{2g-a}=c_a$ and sends $f_a$ to $-f_{2g-r-a}$ for odd $r$. Consequently the two equations are independent. For odd $r\ge7$ the interval contains an interior odd triple $\{a-2,a,a+2\}\subset[0,2g-r]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear independence of $(f_a)$ and $(c_{a+r})$. Hence $A=T=0$ at all the remaining odd degrees as well. Newton's identities give the asserted column symmetry, a contradiction. The same holds with rows and columns exchanged.

Finally Lemma~\ref{hb:square-moments}(\ref{sq:even}) at these origins gives $J_j=u_jv_j$ for each colour, where $J_j$ is the sum of products of the queen coordinates. Applying the same identity to the full grid gives $J_0+J_1=(u_0+u_1)(v_0+v_1)$. Thus $u_0v_1+u_1v_0=0$. Together the exclusions imply that one colour has both coordinate sums zero and the other has both nonzero. Lemma~\ref{lem:even-square-variance} then equates the coordinate variances on each parity grid served by the latter colour.
\subsection{The relations between the four parity means}\label{hb:eight-means}

Suppose $2m$ queens of both colours dominate $Q_{4m}$, where $m$ is even. The \HBref{hb:eight-unequal}{unequal-grid exclusion} leaves $m$ empty rows and columns of each parity, with every occupied line used once. Work first in coordinates about the board midpoint, retaining the original indices for the parity classes.

Let $A$ be the sum of the empty column coordinates measured from the board midpoint, and let $a$ be the sum over even indices minus the sum over odd indices in these coordinates. Define $B,b$ in the same way for the empty rows. Let $p$ be the difference of the sums of the column coordinates of the two queen colours, even colour minus odd, and define $q$ likewise for rows. Then
\begin{equation}\label{eq:four-mean-products}
bp=2aB,\qquad aq=2bA,\qquad pq=4AB.
\end{equation}
If $ab\ne0$, a further identity is
\begin{equation}\label{eq:four-mean-separations}
AB(a^2-b^2)=0.
\end{equation}
In particular either the empty lines have the board midpoint as their mean on one axis, or their two parity means are separated by the same distance on both axes.

\begin{proof} The four empty-coordinate sums are $(A\pm a)/2,(B\pm b)/2$, and the corresponding sums of queen coordinates by colour are $(-A\pm p)/2,(-B\pm q)/2$. For each colour apply Lemma~\ref{hb:square-moments}(\ref{sq:even}) to each of its two grids. Subtracting the two expressions for its covariance numerator, then adding and subtracting the resulting colour equations, yields the first two identities in \eqref{eq:four-mean-products}. The sum of the two colours' identities, using the average of the two grid expressions in each colour, and the same mixed moment identity on the full grid yields $m(pq-4AB)=0$.

For \eqref{eq:four-mean-separations}, re-centre both axes at their respective full empty-coordinate means and scale all coordinates by $2/a$. The two column parity sums are then $1,-1$, and the row sums $t,-t$, where $t=b/a$. In these coordinates the two queen colours have column and row sums $(u,-tu)$ and $(v,tv)$ by \eqref{eq:four-mean-products}, with
\[u=\frac2a(-A+B/t),\qquad v=\frac2a(-A-B/t).\]
For each of the four grids $i,j\in\{0,1\}$ put $P_{ij}=\prod(y-x-d)\prod(y+x-s)$ over the $m$ occurrences of each family of its colour. Denote by $E_{ij,0},E_{ij,1}$ the product interpolation functionals applied to $yP_{ij},xP_{ij}$ respectively, divided by $(-1)^{m/2}\binom m{m/2}$. They all vanish. The following linear combination eliminates all third moments:
\[
K_0=E_{11,0}-E_{00,0}+E_{01,0}-E_{10,0},\qquad
K_1=E_{11,1}-E_{00,1}-E_{01,1}+E_{10,1}.
\]
After substituting the two difference-label second moments from the weight-two identities on grids $00,01$, direct expansion gives
\[K_1-tK_0=2t(t-1)(t+1)(u-v)(u+v).\]
The expansion uses a complete homogeneous symmetric polynomial on each axis and the corresponding elementary symmetric polynomial with alternating signs on each label family, as in the \HBref{hb:grid-moments}{coefficient formula}. The symbolic checker (\file{code/frame/check_eight_grid_means.py}) uses that formula over the rational function field in $m/2$. Since $u-v=4B/(at)$ and $u+v=-4A/a$, the vanishing gives \eqref{eq:four-mean-separations}.

\end{proof}

\subsection{Equal variances and the board midpoint}\label{hb:eight-means:equal-variances-and-the-board-midpoint}

\begin{gridlemma}[Board midpoint and reflection]\label{lem:midpoint-reflection}
Suppose a bichromatic half-size cover of $Q_{4m}$ has $m$ empty lines of
each parity on each axis, with $m\ge6$ even. Write $X_i,Y_i$ for the empty
columns and rows of board parity $i$, and $D_i,S_i$ for the difference
and sum multisets of queen colour $i$. Suppose the four empty parity
classes have equal variances and the differences $a,b$ of their sums
on the respective axes are both nonzero. Assume either $|a|=|b|$ or
no colour has the same coordinate sum as an empty parity class on either axis.

On each axis the full empty set and each queen colour have mean
$(4m-1)/2$. Taking this midpoint as origin on both axes gives
\[
 X_0=-X_1,\qquad Y_0=-Y_1,\qquad D_0=S_1,\qquad S_0=D_1.
\]
Each of the four diagonal multisets is invariant under negation.
\end{gridlemma}

\begin{proof}
Keep the scaled coordinates and the notation $t,u,v$ above. Equal variances say that the raw square sums on the two column groups are $P,P$ and those on the row groups are $P+(t^2-1)/m,P+(t^2-1)/m$. These second moments enter both the weight-three and the weight-four equations below. If $t^2\ne1$ then \eqref{eq:four-mean-separations} gives $u=\pm v$. Transposing if needed puts the vanishing board-centred sum on the column axis, so $v=-u$. In that case the weight-three equations determine the difference of the two sum-label second moments, and the weight-four equations imply
\[t u(t^2-1)(u^2-1)=0.\]
If the four parity means have unequal separations, the second hypothesis excludes $|u|=1$. This proves the reduction under the stated hypotheses.

To verify the eliminations, write $h=m/2$ and list the eight power sums in the order $X_0,X_1,Y_0,Y_1,D_0,S_0,D_1,S_1$, where diagonal subscripts denote colour. At weights two, three and four we use respectively the product interpolation functionals on $P_{ij}$, on $yP_{ij},xP_{ij}$, and on $y^2P_{ij},xyP_{ij},x^2P_{ij}$. Use the same equations on the full grid (unions of the two colours and of the two axis groups). In the $v=-u$ branch put $S=p_2(S_1)$. The weight-two equations on $00,01$ give both difference second moments, and the cubic contrast gives $p_2(S_0)=S-4t u^2+4t-2t/h$. The difference of the first quartic equations on $10,01$, reduced by the cubic equations on $00,01,10$, is $-2tu(t^2-1)(u^2-1)/h$ with the same binomial normalization as above. The cubic and quartic checker (\file{code/frame/check_eight_grid_means.py}) performs these operations directly.

We are left with $t^2=1$ or $u=v=0$ in the nonexceptional case. For $t=-1$ reverse the ordinate about the board midpoint, keeping the original parity names for each coordinate group, so that $t=1$ in the formulas. Reversing an axis interchanges and negates the label families as appropriate. The four-grid means and mixed-moment equations apply in the new coordinates.

The weight-three equations on $00,01,10$ and the full grid form an eight-by-eight system in the third moments. Its determinant with the stated normalizations is
\[\frac{4h^{10}}{729(h+1)^4(2h-1)^4(2h+1)^2(4h-1)^2}.\]
Solving and imposing the two unused cubic equations gives $p_3(X_0)=-p_3(X_1)$ and $p_3(Y_0)=-p_3(Y_1)$ in both cases. Each of the four label third moments equals the cube of the first moment of that family. When $t=1$, the four label sums are $-2u,0,0,2v$. When $u=v=0$ they are all zero, and in this case also $p_2(D_0)=p_2(S_1)$ and $p_2(S_0)=p_2(D_1)$. The reflection checker (\file{code/frame/check_eight_grid_reflection.py}) verifies these identities over the rational function field in $h$.

\subsection{A half-turn and the two corner labels}\label{hb:eight-means:a-half-turn-and-the-two-corner-labels}

Adjoin to $D_0$ the negative of its sum and to $S_1$ the negative of its sum. In either case the four augmented label families now have zero first and third moments. The first three power sums of $X_0$ agree with those of $-X_1$, and likewise on the row axis. The covering polynomials enlarged by the two additional factors still vanish on their respective target grids.

Compare the grid $X_0\times Y_j$ with the half-turn of $X_1\times Y_{1-j}$, of the same colour, for each $j=0,1$. We show by induction that this identifies the axes under the half-turn and each augmented label family under negation. For a local grid with $d,s$ augmented labels and a comparison at degree $r$, write
\[
c_i=[z^i](1-z)^d(1+z)^s,\qquad
f_i=[z^i](1-z)^{d-r}(1+z)^s,\qquad
b_i=[z^i](1-z)^d(1+z)^{s-r}.
\]
The coefficient row on the four new moment changes is $(c_{i+r},c_i,-f_i,-b_i)$ by the product interpolation formula. The local range is $m+2-r\le i\le m-1$ since $d+s=2m+1$. At even $r$, label changes vanish. At $i=m-2$ both axis coefficients are nonzero for $4\le r\le m$. They are the same in both colours, since $i,i+r$ are even and the top polynomials are $(1-z^2)^m(1\pm z)$. The two comparisons have opposite row changes and the same column change, so both changes vanish.

At odd $r$, the two common axis unknowns are $p_r(X_0)+p_r(X_1)$ and $p_r(Y_0)+p_r(Y_1)$. There are four label unknowns, each twice its corresponding augmented power sum. At $r=5$ the six local rows have determinant
\[\frac{25h^6(h+1)^4}{8(h+2)^2(2h-3)^4(2h-1)^4(2h+1)^2}.\]
At $r=7$ number the ten local rows from zero with increasing $i$ within each colour, and take rows $0,1,2,4,5,6$. Their determinant is
\[\frac{49h^6(h-1)(h+1)^4(2h-9)}
{4(h+2)(h+3)^2(2h-5)^4(2h-3)^4(2h-1)^3(2h+1)^2}.\]
Here the row normalization uses $(-1)^h\binom{2h+1}{h}$. Both determinants are nonzero whenever the weight is needed and are checked in the same script.

For odd $9\le r\le m$, compare the full grid with its half-turn. Here $d=s=2m+1=g$. The indices $g+2-r\le i\le g-2$ include an interior odd triple and an interior even triple in $[0,2g-r]$. On the odd indices only $c_{i+r}$ contributes from the axes, and it is linearly independent of $f_i$ by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}); the reversed statement in the same lemma gives the corresponding independence of $c_i$ and $f_i$ on the even indices. Thus both full axis changes vanish. They are twice the local axis changes. Returning to each local grid, $f_i,b_i$ are independent on its interval: they obey three-term recurrences of the same degree with distinct middle coefficients $s-d+r$ and $s-d-r$ by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:op}), so proportionality would force two consecutive interior coefficients to vanish, contradicting that lemma. Thus each individual label change vanishes.

Newton's identities now identify $X_0=-X_1$, $Y_0=-Y_1$ and the unaugmented degree-$m$ label families with their negatives. For the two augmented families of degree $m+1$, the remaining odd power sum at degree $m+1$ also vanishes. The axes and all lower moments are already identified, and the only unknown on each local grid has coefficient from $(1\pm z)^m$, nonzero at $i=m-1$. This establishes the claimed symmetry.

The two centres in physical board coordinates, $t_x,t_y$, are half-integers because each reflection exchanges the two parity sets. Let $b_0=(4m-1)/2$ and $j_x=b_0-t_x$, $j_y=b_0-t_y$, both integers. Treat an ordinate reversal, if used, as a board reflection in these physical coordinates. The sum of all queen coordinates on each axis relative to its empty mean is $4m j_i$. The full relative difference and sum totals are therefore $4m(j_y-j_x)$ and $4m(j_y+j_x)$. In each slope one colour's true labels are already symmetric and the other colour needed only one added root. If a total is nonzero it is itself an actual label, opposite the adjoined root. In either slope the actual labels on the board range over an interval of radius $4m-1$ about $e=j_y\mp j_x$. Hence a nonzero $e$ satisfies $|(4m-1)e|\le4m-1$ and $|e|=1$. The two values $j_y-j_x,j_y+j_x$ have the same parity. If they were nonzero, both would yield an extreme diagonal and force a queen at its unique board corner. A difference-extreme corner and a sum-extreme corner share a row or column, contrary to single occupancy. Hence $j_x=j_y=0$ and both centres are the board midpoint. This also gives $A=B=0$ and $u=v=0$ by \eqref{eq:four-mean-products}.

Finally the actual centred difference and sum multisets coincide across the two colours. Reflect an axis of a parity grid about the midpoint. It goes to an opposite-colour grid, and the new labels exchange slopes up to signs. The individual label families are already symmetric. Their first three moments match those of the target grid's families, by the cubic computation at $u=v=0$. For an even $r$ at the first unmatched moment, the fixed grid gives equations $f_i(\Delta D+(-1)^i\Delta S)=0$, with $f_i=[z^i](1-z)^{m-r}(1+z)^m$ and $m+1-r\le i\le m-1$. At $r=4$, the even index $m-2$ has $f_{m-2}/[z^{m-2}](1-z^2)^m=-(m+2)/(4(m-3))\ne0$, and one of the two odd coefficients is nonzero. For even $r\ge6$ there are two indices of each parity in $[0,2m-r-1]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}) excludes simultaneous zeros two indices apart. Thus both changes vanish, giving $D_0=S_1$ and $S_0=D_1$ in board-centred coordinates.

\end{proof}
\subsection{Equal parity means on exactly one axis}\label{hb:eight-balanced:equal-parity-means-on-exactly-one-axis}\label{hb:eight-balanced}

For either parity of $h$, suppose the two empty parity classes on the column axis have the same mean, while the two row means differ. This case and its transpose are impossible. In the notation of the \HBref{hb:eight-means}{first-moment identities}, $a=0$, $b\ne0$, so $p=0$ and $A=0$. Both empty column classes and both colours of queens therefore have mean column coordinate equal to the board midpoint. In board-centred coordinates the sum of queen columns is $U=0$ in each colour. On every parity grid the even-square mixed identity gives $J=0$ since its empty columns sum to zero. Thus $p_1(D)=p_1(S)$ and $p_2(D)=p_2(S)$ for each colour.

Reflect each of the four grids in its column axis, leaving the row coordinates fixed. The comparison used in the \HBref{hb:even-square-variance}{column-reflection proof} now applies without a condition on the row means. The column sum is zero, the row inputs agree, and the first two label moments match across slopes. The two inputs therefore agree through degree two. The comparison at weight three uses only the newly changing moments. For each column parity its cubic change therefore gives the same difference of the two label cubics in each colour. Combining both parities and comparing with the full grid doubles the changes but changes the coefficient ratio from $-(2h+2)/(4(2h-1))$ to $-(4h+2)/(4(4h-1))$. Thus all cubic changes vanish. For the induction put $g=2h$ and suppose the inputs agree below degree $r$.
Let $A_r=p_r(C_i)-p_r(-C_i)$ and $T_r=p_r(D)-p_r(S)$ on one parity grid.
The row set is identical on both sides. Thus the comparison in
Appendix~\ref{hb:even-square-variance} gives
\[
 c_{j+r}A_r=(1-(-1)^j)f_j T_r,\quad g+1-r\le j\le g-1,
\]
with $c_j=[z^j](1-z^2)^g$ and $f_j=[z^j](1-z)^{g-r}(1+z)^g$.
For even $r\ge4$, $A_r=0$ and some odd $j$ has $f_j\ne0$ by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}), giving $T_r=0$.
For $r=5$ the two odd-index equations are independent by the quintic ratio
calculation there. For odd $r\ge7$ Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives the same
independence on an interior odd triple. Thus both changes vanish
through degree $g$, and Newton's identities give $C_i=-C_i$. Each single-parity column class would be symmetric about the board midpoint, whereas that reflection interchanges parities.
\section{Symmetric empty axes at the board midpoint}\label{hb:eight-symmetric-rectangle}

\begin{gridlemma}[Coincidence of the two empty axes]\label{lem:eight-sym-rect} Let $n=8h$, $h\ge3$. Use the board midpoint as origin on both axes. Suppose a half-size bichromatic cover has symmetric empty coordinate sets $X=-X$, $Y=-Y$ of size $4h$ and identical symmetric multisets $L=-L$ of all difference and sum occurrences. Suppose each parity occurs $2h$ times on each empty axis and in each diagonal family. If the four empty parity classes have equal variances and all four of their means are nonzero, then $X=Y$.
\end{gridlemma}

\subsection{The remaining endpoint configuration}\label{hb:eight-symmetric-rectangle:the-remaining-endpoint-configuration}

Write $A=\max X$, $B=\max Y$ and transpose if necessary so $A\ge B$.
First suppose $A=B$. If $0\in L$, symmetry and the even cardinality
of $L$ give at least two zero occurrences. There are then at most $8h-2$ distinct diagonals on the $4h\times4h$
grid. By Lemma~\ref{hb:radius-boundary} the two axes have the same
multiset of radii. Both are symmetric about zero, so $X=Y$.
If $0\notin L$, the four tangent diagonals at
the corners must all occur. Their four single hits exhaust the incidence
slack, and every other diagonal hits twice. Thus a line covering
a target of an open horizontal side also meets an open vertical side
at the same absolute coordinate, and conversely. Thus symmetry of each
axis gives $X=Y$.

Consider $A>B$. Put $\delta=A-B$, $M=A+B$; these are integers of opposite parity. All occurrences must hit the two extreme columns exactly once, so $L=\pm P$ for $2h$ distinct positive labels, $h$ of each parity. The corner requires exactly one of $\delta,M$ to belong to $P$.

If $M\in P$, delete the two extreme columns. The two lines of label $\pm M$ in each slope hit only the deleted corners. The remaining symmetric rectangle has dimensions $4h$ by $4h-2$, with $4h-2$ common symmetric labels. Write $a$ for the smaller axis's extreme radius. After transposition, Lemma~\ref{lem:symmetric-wide-descent} gives $B>a$ and identifies the positive remaining labels as the odd multiples of $B-a$ through $(4h-3)(B-a)$. Both $B,a$ are half-integers, so these $2h-1$ labels have a single parity, whereas after removing $M$ at least $h-1$ labels of each parity remain.

Hence $\delta\in P$ and $M\notin P$. The extreme-column targets give
$Y=\{\pm(p-A):p\in P\}$ with all projected absolute values distinct,
and $\delta\le p<M$ for each $p$. In particular no two members of $P$
sum to $2A$. Every nonextreme empty column must belong to
$\{\pm(p-B):p\in P\}$ by coverage at row $B$. Only one pair of labels
can collide in this projection, since a collision loses two signs and
there are $4h-2$ nonextreme columns.

If there is a collision, its labels $e,o$ satisfy $e+o=2B$ and have
opposite parities. Every projected coordinate is then an actual
nonextreme empty column, in particular $\delta-B$. At the cell
$(\delta-B,p-A)$ the absolute difference and sum are $|p-2\delta|$
and $|p-2B|$ in some order. For $p$ outside the colliding pair the
second is unavailable. If $p\ge2B$ it is less than $\delta$, and
otherwise membership would cause another collision. Every $p>\delta$
outside the pair consequently has $p\ge3\delta$ and $p-2\delta\in P$.
Choose $e$ in the collision pair of parity opposite to $\delta$.
All $h$ members of that parity descend to $e$ in steps $2\delta$.
Since $h\ge2$, the member $e+2\delta$ and the other colliding label
$o$ sum to $2A$, which contradicts distinct row projections.

Without a collision, if $\delta-B\in X$, the same descent applies to
every $p>\delta$. It makes $P$ a progression of odd multiples of
$\delta$, contrary to the two equally numerous parities. Thus the
nonextreme columns use all projected pairs except $\pm(\delta-B)$.

Put $Q=(P\setminus\{\delta\})\cup\{M\}$. Then
\[
 X=\{\pm(q-B):q\in Q\},\qquad Y=\{\pm(q-A):q\in Q\}.
\]
The parity group $Q_+$ of $M$ has $h+1$ entries; the other group $Q_-$ has $h-1$. Write $d=M/2$, $c=\delta/2$. Write $u,v$ for the two group means. Choose the parity class on each axis taking positive signs for $Q_+$ and negative signs for $Q_-$. Within-group variances are identical on both axes. Equality of the two union variances gives $(u+v-2A)^2=(u+v-2B)^2$ and hence $u+v=M$. Their reduced denominators divide $h+1,h-1$, respectively, and are equal since $u+v$ is integral. For even $h$ these two bounds are coprime. For odd $h$ each bound can first be halved, since summing an even number of integers of like parity gives an even numerator. The resulting bounds are consecutive. Thus $u,v$ are integers. Writing $u=d+z$, we have $v=d-z$ and $2z=u-v\in\mathbb Z$.

\subsection{Local and full grid moments}\label{hb:eight-symmetric-rectangle:local-and-full-grid-moments}

For $q\in Q$ put $r=q-d$ and give it sign $\epsilon=1$ on $Q_+$, $-1$ on $Q_-$. The two selected axis classes and their label pools are
\[
\begin{aligned}
 X_0&=\{\epsilon(r+c)\},&Y_0&=\{\epsilon(r-c)\},\\
 D_0&=\{\pm(r+d):q\in Q_-\}\cup\{\pm2c\},&
 S_0&=\{\pm(r+d):q\in Q_+\setminus\{M\}\}.
\end{aligned}
\]
Indeed a cell using the same $q$ on both axes has difference of parity $\delta$ and sum of parity $M$. Since each axis class has a single board parity, this determines its pools everywhere. The full grid has axes $\pm X_0$, $\pm Y_0$ and both its label pools are $D_0\cup S_0$.

Write $U_j=\sum r^j$, $V_j=\sum\epsilon r^j$. We have $U_0=2h$, $V_0=2$, $U_1=2z$, $V_1=2hz$. The selected axis sums are $2hz+2c,2hz-2c$, so $hz\ne\pm c$ by hypothesis. Apply \eqref{hb:moment-equation} (normalized by $(-1)^{g/2}\binom{g}{g/2}$ with multiplier $x^{-1-b}y^{w-1+b}$) to the local grid of side $g=2h$ and the full grid of side $g=4h$. At weight $w$ use offsets $b=1-w,\ldots,-1$ in this order, first on the local grid, then on the full grid. The exact checker (\file{code/frame/check_eight_symmetric_rectangle.py}) uses the binomial theorem on the displayed sets to generate all power sums. At weight two eliminate $V_2$; at weight three eliminate $V_3,U_2$; at weight four eliminate $V_4,U_4,U_3$; at weight five eliminate $V_5$. In each step use the first equation with a nonzero linear coefficient. The only geometric factors in the pivots are $c,d$, both positive.

In units with $c=1$, the numerator polynomials of two unused weight-five
equations have the same leading term in $z$, which cancels on subtraction.
Their difference factors into a nonzero factor depending only on $h$,
the factors $d$ and $(hz)^2-1$, and a quadratic in $z$. Here $d>0$ and $hz\ne\pm1$ in these units.
Thus the quadratic vanishes. Restoring $c$ gives
\begin{equation}\label{eq:sym-rect-quadratic}
(3h-2)(d^2-4c^2)+2dz=h(6h-1)(2h+1)z^2.
\end{equation}
If $z=0$, \eqref{eq:sym-rect-quadratic} gives $d=2c$ and hence $A=3B$. This violates $B\ge2h-1/2$ and $A\le4h-1/2$. Assume $z\ne0$.

There is a second constraint from the board itself. Each occupied row and column contains precisely one queen. Summing $(y-x)^2+(y+x)^2=2(x^2+y^2)$ over those queens gives
\[
 3U_2+4dz+(2h-4)d^2+(4h+4)c^2=\frac{8h((8h)^2-1)}{12}.
\]
Here the sum of squares over the two empty axes is $4U_2+8hc^2$; the square sum over one full label family is $2U_2+8dz+(4h-8)d^2+8c^2$. Substitute the value of $U_2$ found at weight three to obtain
\begin{equation}\label{eq:sym-rect-energy}
Fc^2+Gd^2+Hz^2-Idz=128h^4-2h^2,
\end{equation}
where
\[
\begin{aligned}
 F&=12h^2+48h-36, &G&=12h^2-12h+12,\\
 H&=48h^4-24h^3+24h^2-12h, &I&=24h^3-12h^2+12.
\end{aligned}
\]
Completing the square in $d$ bounds $z^2$ strictly below $25/4$. Indeed $25(4HG-I^2)-16G(128h^4-2h^2)$ has strictly positive coefficients in $h-3$. Consequently $|z|$ is one of $1/2,1,3/2,2$.

\subsection{Four modular obstructions}\label{hb:eight-symmetric-rectangle:four-modular-obstructions}

Use units of $z$, writing $v=d/z$, $w=c/z$. Equation \eqref{eq:sym-rect-quadratic} determines
\[ w^2=\frac{(3h-2)v^2+2v-h(6h-1)(2h+1)}{4(3h-2)}. \]
Reduce the third unused weight-five equation by this identity. After removal of nonzero factors depending only on $h$, it is $(v-2h-1)C(h,v)=0$ for a cubic $C$ in $v$. The factor $v=2h+1$ would give $w^2=0$, impossible. One integer normalization of the cubic is
\[
 C(h,v)=c_3v^3+c_2v^2-hc_1v-h^2(2h-1)^2(2h+1)c_0,
\]
where
\begin{align*}
c_3={}&(h^2-1)(3h-2)(3h+1)^2,\\
c_2={}&h^4(216h^4-252h^3-654h^2+265h+623)
                -150h^3-90h^2+20h-2,\\
c_1={}&h^4(1008h^4-768h^3-500h^2+2536h-1296)\\
      &\mathrel{}-177h^3+261h^2-37h+5,\\
c_0={}&288h^5-96h^4-172h^3+138h^2-17h+3.
\end{align*}

Substituting the same $w^2$ in \eqref{eq:sym-rect-energy} gives the quadratic numerator $E$ of $z^2(Fw^2+Gv^2+H-Iv)-(128h^4-2h^2)$. A common root of $C,E$ forces their resultant in $v$ to vanish. For each allowed magnitude, the resultant is a nonzero rational constant times $h^3(3h-2)^2$ times a primitive integer polynomial $P_z(h)$ of degree 24. In each case the indicated prime has the property that $P_z(h)$ is nonzero at every residue, contradicting integral $h$.

\begin{center}\small
\begin{tabular}{@{}lllll@{}}\toprule
Magnitude of $z$ & $1/2$ & $1$ & $3/2$ & $2$ \\\midrule
Prime & 11 & 17 & 17 & 23 \\
\bottomrule\end{tabular}
\end{center}

The program \file{code/frame/check_eight_symmetric_rectangle.py} constructs the four resultants over the rationals and checks every residue in the indicated finite fields.
\subsection{A square sum identity for symmetric labels}\label{hb:even-square-one-repeat}

\begin{gridlemma}[The sixth-degree identity]\label{lem:sixth-degree-identity} Let $g=2q\ge6$ and let $Z$ be a set of $g$ real coordinates with nonzero mean $t$. Suppose $Z\times Z$ is covered by $g-1$ difference occurrences $D$ and $g$ sum occurrences $S$, where both multisets are symmetric about zero. Then
\[
 \sum_{s\in S}s^2=\frac43g(g^2-1)t^2,\qquad
 \sum_{z\in Z}(z-t)^3=0.
\]
In coordinates centred at $t$, the augmented sum multiset $(S-2t)\mathbin{\dot\cup}\{2gt\}$ has zero first and third power sums.
\end{gridlemma}
\begin{proof}
Divide all coordinates and labels by $t$, so that the axis mean is one. Translate both axes by $-1$ and call the resulting set $X$. Write $D_i,S_i$ for the coefficients $i$ places below the leading terms of the original monic difference and sum polynomials, respectively. Both polynomials have zero coefficients at odd depths, and $D_0=S_0=1$. The translated differences are unchanged. For the translated sums the coefficient is
\[G_s=\sum_{i=0}^s\binom{g-i}{s-i}2^{s-i}S_i,\]
since their root polynomial is the original sum polynomial evaluated at $T+2$. Let $H_i=[w^i]\prod_{x\in X}(1-wx)^{-1}$, so $H_0=1$ and $H_1=0$.

For $2\le r\le6$ and $0\le a\le r-1$ the following expression vanishes:
\begin{equation}\label{eq:one-repeat-recurrence}
E_{r,a}=\frac{1}{(-1)^q\binom{2q}{q}}
 \sum_{i+j+d+s=r}H_iH_jD_dG_s
 [w^{g-1-a+i}](1-w)^{g-1-d}(1+w)^{g-s}.
\end{equation}
Omit indices beyond the degree of their root polynomial. Indeed, multiply the diagonal covering polynomial by $x^a y^{r-1-a}$ and take the coefficient of $x^{g-1}y^{g-1}$ after reduction by the two axis polynomials. This gives zero on account of coverage. The single-axis functional on degree $g-1+i$ gives $H_i$, yielding \eqref{eq:one-repeat-recurrence}.

Set $V=3S_2+16q^3-4q$. Use the following equations successively to solve for the listed quantities, substituting each result in the later equations. The last column is the coefficient of the quantity being eliminated after all preceding substitutions.

\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Equation & Quantity & Coefficient \\\midrule
$E_{2,0}$ & $D_2$ & $-q/(2(2q-1))$ \\
$E_{3,0}$ & $H_3$ & $-q/(q+1)$ \\
$E_{4,1}$ & $H_4$ & $-q/(q+1)$ \\
$E_{4,0}$ & $D_4$ & $q/((2q-3)(2q-1))$ \\
$E_{5,0}$ & $H_5$ & $-3q/((q+1)(q+2))$ \\
$E_{5,1}$ & $S_4$ & $-10q(2q+1)/(3(2q-3)(2q-1))$ \\
\bottomrule\end{tabular}
\end{center}

All six coefficients are nonzero for $q\ge3$. The second equation gives $H_3=-2(q+1)V/(3(2q-1))$. With the six substitutions, binomial expansion of \eqref{eq:one-repeat-recurrence} gives
\begin{equation}\label{eq:one-repeat-square}
(q-1)(2q-1)(E_{6,0}-E_{6,1})+2(2q^2-5q-6)E_{6,2}
 =-\frac{16q}{(2q-1)^2}V^2.
\end{equation}
The exact checker (\file{code/frame/check_even_square_one_repeat.py}) builds \eqref{eq:one-repeat-recurrence} in the rational function field in $q$, verifies the six coefficients and checks both the displayed cubic expression and \eqref{eq:one-repeat-square}. For $g=6$ the absent coefficient $D_6$ can be set to zero before the final combination. The checker also verifies every coefficient that occurs at this endpoint by ordinary binomial expansion.

Thus $V=H_3=0$. Since $X$ and $S$ both sum to zero, $3H_3=\sum_{x\in X}x^3$ and $S_2=-\tfrac12\sum_{s\in S}s^2$. Restoring the scale yields the two claims. Finally the new sum label $2gt$ cancels the sum of the members of $S-2t$. Its enlarged third power sum is
\[-6t\sum_{s\in S}s^2-8gt^3+(2gt)^3=0,\]
using the symmetry of $S$ and its square sum just proved.
\end{proof}
\subsection{Excluding identical empty axes}\label{hb:odd-eighth-orders:excluding-equal-spans}\label{hb:odd-eighth-orders}

Suppose that $X=Y$ and that the two parity means are nonzero, as in the
unmatched case of Theorem~\ref{thm:all-eight}. Put $g=2h$.
Take either empty parity set $T$, of size $g$ and mean $t\ne0$.
In board-centred coordinates its differences are even and its sums odd.
The $2g$ targets $(x,x)$ on the full empty square force a zero
difference, since only $g$ sums of their colour are available.
The common symmetric diagonal multiset of even cardinality therefore
repeats zero. The perimeter bound gives precisely one duplicate in
each slope. On $T\times T$ there are $g-1$ distinct even differences
$D$ and $g$ odd sums $H$, both symmetric about zero.

Translate each axis by $-t$, writing $K=T-t$. The differences are unchanged. Add one auxiliary sum to obtain the multiset $S=(H-2t)\mathbin{\dot\cup}\{2gt\}$ of size $g+1$. Its total is zero. The \HBref{hb:even-square-one-repeat}{degree-six calculation} gives $p_3(K)=p_3(S)=0$, where $p_r$ denotes the sum of $r$th powers. For this application $g\ge6$ is even.

We show that $K=-K$ and $S=-S$. For odd $5\le r\le g+1$, assume that all lower odd power sums vanish. Use the polynomial with roots $D$ in $y-x$ and $S$ in $y+x$. It vanishes on $K\times K$. Multiply by each monomial of degree $r-2$ and apply the leading-coefficient interpolation functionals on the two axes. Products of lower moments of total odd weight $r$ vanish, and $D=-D$. As in \eqref{eq:hb:sharp-squares:1}, the remaining equations are

\[
 v_j p_r(K)=b_j p_r(S),\qquad g+1-r\le j\le g-1,
\]

where $v_j=c_{j+r}+c_j$, $c_j=[z^j](1-z)^{g-1}(1+z)^{g+1}$ and $b_j=[z^j](1-z)^{g-1}(1+z)^{g+1-r}$. The two vectors are linearly independent. Apply Lemma~\ref{hb:binomial-recurrence}(\ref{bin:op}) with $d=g-1$, $s=g+1$, and $N=2g-r$: the operator $\mathcal{L}$ annihilates $b$ (which has no two consecutive zeros in $[0,N]$) and maps $v$ to $r(e_j-e_{j+r+1})$, where $e_j=[z^j](1-z^2)^g(1+z)$ satisfies $e_{2i}=e_{2i+1}=(-1)^i\binom{g}{i}$. At $r=5$ the two terms have opposite signs at an interior index. At odd $r\ge7$ there are at least four consecutive interior indices, hence at least two distinct values of $i=\lfloor j/2\rfloor$; the binomial magnitudes at $i$ and $i+(r+1)/2$ agree for at most one such $i$. Thus $v$ fails the recurrence on the interval, so both moments vanish. Newton's identities now give the two claimed symmetries.

Put $w=2t$. Returning to board-centred coordinates, $T=w-T$ and $H\mathbin{\dot\cup}\{(g+1)w\}$ is symmetric about $w$. Since $H=-H$ and $w\ne0$, we obtain

\[ H=\{(1-g)w,(3-g)w,\ldots,(g-1)w\}. \]

Indeed its translate $H+2w$ and $H$ differ as multisets by deleting $(1-g)w$ and adding $(1+g)w$. The displayed progression has this difference, and a finite multiset difference invariant under a nonzero translation is zero. Since $g$ is even and every member of $H$ is odd, $w$ is an odd integer.

The map $(x,y)\mapsto(w-y,w-x)$ preserves $T\times T$ and fixes differences. Thus this square remains covered by $D$ and the $g-1$ sums in $H\cap(2w-H)$. After translating to the grid mean, Lemma~\ref{lem:quarter-sharp-square} identifies $D$ with $(H\cap(2w-H))-w$, the even multiples of $w$ from $-(g-2)w$ to $(g-2)w$. The full physical label set consists of the consecutive multiples of $w$ from $-(g-1)w$ to $(g-1)w$, with a second occurrence of zero.

If $|w|\ge3$, the identity $2y=s+d$ puts all occupied raw rows in a single residue modulo $|w|$, since $|w|$ is odd. That residue contains fewer than $4h$ board rows. If $|w|=1$, every occupied row is a half-integer in $[-(g-1),g-1]$, an interval containing only $2g-2=4h-2$ such coordinates. Both cases contradict the $4h$ distinct occupied rows.
\section{Centred grids and complementary matched axes}\label{hb:centred-even-square}

\begin{gridlemma}[Reflection on a centred square]\label{lem:centred-square} Let $g=2h\ge6$. Let $X,Y$ be sets of $g$ real coordinates and let $D,S$ be multisets of $g$ difference and $g$ sum labels that cover $X\times Y$ diagonally, with difference $y-x$. Suppose all four coordinate and label sums are zero. Then at least one of the following identities holds.
\[
 X=-X\quad\hbox{and}\quad D=S,\qquad
 Y=-Y\quad\hbox{and}\quad D=-S.
\]
\end{gridlemma}

This applies in particular to the two parity grids served by one colour when that colour's queen-coordinate means equal both empty-coordinate means on each axis. Translate to these means. The same label pools occur on both grids, so the conclusion holds on the same axis for both of them. On an integer board each of those two sets has a single parity. Consequently its reflection centre has an integer board coordinate.

\begin{proof} Use the polynomial $\prod_{d\in D}(y-x-d)\prod_{s\in S}(y+x-s)$ and the leading-coefficient functionals on $X,Y$. Write $p_i(Z)=\sum_{z\in Z}z^i$. Normalize the coefficients by
\[
 f_{ij}(b)=\frac{[t^{g+b}](1-t)^{g-i}(1+t)^{g-j}}{(-1)^h\binom{2h}{h}},
 \qquad c(b)=f_{00}(b).
\]
At weight $w$ the available offsets are $1-w\le b\le-1$, on multiplying the covering polynomial by $x^{-1-b}y^{w-1+b}$. The term $H_v(X)H_z(Y)E_i(D)E_j(S)$, for indices summing to $w$, has coefficient $f_{ij}(b+v)$. Here $H,E$ are the generating coefficients of $\prod(1-zs)^{-1}$ and $\prod(1-zs)$ respectively, as in the \HBref{hb:grid-moments}{grid interpolation formula}.

At weight two the odd offset $-1$ gives $p_2(D)=p_2(S)$, since the axis means vanish. Put $p=p_3(D)$, $q=p_3(S)$ and $k=(h+1)/(2(2h-1))$. At the odd and even offsets of weight three we obtain
\[
 p_3(X)=k(p-q),\qquad p_3(Y)=-k(p+q).
\]
Indeed $f_{30}(-1)/c(2)=k$ and $f_{30}(-2)/c(-2)=-k$. At weight four, the odd offsets yield $p_4(D)=p_4(S)$. Lower even label terms are invariant under exchange of the slopes, and a term of weight three cannot contribute in combination with a zero first moment. At least one of $f_{40}(-1),f_{40}(-3)$ is nonzero by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}).

At weight six use an odd offset $b$. Since $p_2(D)=p_2(S)$ and $p_4(D)=p_4(S)$, the even label terms through degree four pair under exchange of slopes. They cancel at odd offsets, where $f_{ij}(b)=-f_{ji}(b)$. The remaining terms, multiplied by $18$, give
\[
 -3 f_{60}(b)(p_6(D)-p_6(S))+K_b(p^2-q^2)=0,
\]
where
\[
 K_b=f_{60}(b)-2k^2c(b+3)-2k f_{30}(b+3)+2k f_{30}(b).
\]
In detail, $18 E_6(D)-18 E_6(S)=-3(p_6(D)-p_6(S))+p^2-q^2$ after cancelling the lower even parts. The other three terms in $K_b$ come from $H_3(X)H_3(Y)$ and the products of an axis cubic with a label cubic. For $b=-1,-3$, direct binomial expansion gives
\[
 K_{-1}f_{60}(-3)-K_{-3}f_{60}(-1)
 =\frac{9h^2}{(2h-5)(2h-3)(2h-1)^3}\ne0.
\]
Thus $p=q$ or $p=-q$.

Take $p=q$. The column reflection $(X,Y,D,S)\mapsto(-X,Y,S,D)$ agrees with the original input through degree three. At a subsequent degree $v\le g$, induction leaves only the new moments. At the available odd integers $j\in[g+1-v,g-1]$, the reflection equations of Lemma~\ref{lem:quarter-wide} are
\[
 \mathbf{1}_{v\ {\rm odd}}\,[t^{j+v}](1-t^2)^g\,p_v(X)
 =[t^j](1-t)^{g-v}(1+t)^g\,(p_v(D)-p_v(S)).
\]
For even $v\ge4$ the coefficients on the right cannot both vanish at $g-3,g-1$ by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}). For $v=5$ the two-index determinant in Lemma~\ref{lem:augmented-column-reflection} at the same indices, up to sign and normalization, is
\[
 \frac{5h^2(2h+1)}{4(h+1)(h+2)(2h-3)(2h-1)}\ne0.
\]
For odd $v\ge7$ the interval contains an interior odd triple in $[0,2g-v]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:indep}) gives linear independence. Thus all odd column moments vanish through degree $g$ and the two label multisets agree through this degree. Newton's identities give $X=-X$ and $D=S$. When $p=-q$, transpose the grid: its new labels are $-D,S$, whose cubics now agree. This gives the row conclusion. The symbolic coefficient checks (\file{code/frame/check_single_repeat_moments.py}) include the cubic ratios and the sixth-degree determinant.

\end{proof}

\subsection{One matched coordinate}\label{hb:centred-even-square:one-matched-coordinate}

\begin{gridlemma}[Reflection with one matched coordinate]\label{lem:one-matched-coordinate}
Let $g=2h\ge6$. Let $X,Y$ be sets of $g$ real coordinates and suppose the
multisets $D,S$ of $g$ labels each cover $X\times Y$ by differences $y-x$
and sums $y+x$. If $p_1(X)=p_1(D)=p_1(S)=0$, then
\begin{equation}\label{eq:one-matched-cubics}
p_3(D)^2=p_3(S)^2.
\end{equation}
If $p_3(D)=p_3(S)$, the grid has the column reflection $X=-X$, $D=S$.
\end{gridlemma}
\begin{proof}
To prove \eqref{eq:one-matched-cubics}, we eliminate moments through weight six. Order the four moments as $X,Y,D,S$ and the $w-1$ rows of the weight-$w$ system by decreasing offset $b=-1,-2,\ldots,1-w$, counting from zero. Solve the following rows for the indicated columns, leaving the other moments at that weight free.

\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Weight & Rows & Columns \\\midrule
2 & 0 & 2 \\
3 & 0,1 & 0,1 \\
4 & 0,1 & 0,2 \\
5 & 0,1,2,3 & 0,1,2,3 \\
6 & 0,1,3 & 0,1,2 \\
\bottomrule\end{tabular}
\end{center}

At each step the selected minor is nonzero for every integer $h\ge3$. The first four minors have numerators proportional respectively to $h,h^2,h^2,h^4(2h+1)^2$. The fifth has numerator proportional to $h^3(2h+1)(2h^2-5h-6)$, whose final factor has discriminant $73$. Row 2 of the final system after elimination gives, up to sign,
\[
 \frac{h\,(p_3(D)^2-p_3(S)^2)}{(2h-1)^2(2h^2-5h-6)}=0.
\]
The exact checker (\file{code/frame/check_single_repeat_moments.py}) computes the minors and the residual with all free moments symbolic.

Now assume in addition that $p_3(D)=p_3(S)$. The weight-two equation
gives $p_2(D)=p_2(S)$ for arbitrary $p_1(Y)$. Comparing the weight-three
equations for the grid and its column reflection then gives $p_3(X)=0$.
The reflected inputs thus agree through degree three. Since the row set
is fixed in every comparison, the induction in Lemma~\ref{lem:centred-square}
gives $X=-X$ and $D=S$.
\end{proof}

Suppose now that one colour covers two parity grids. Translate to that colour's queen means. Assume the first grid has column mean zero and the second has row mean zero. The label sums on both grids vanish. If their cubics agree, the first grid has the column reflection just proved. Otherwise \eqref{eq:one-matched-cubics} gives $p_3(D)=-p_3(S)$. Transpose the second grid to replace $D$ by $-D$ and apply the same result there. Its row class is symmetric and $D=-S$. Both conclusions hold when both label cubics vanish.

\subsection{The colour sharing both coordinate means}\label{hb:centred-even-square:the-colour-sharing-both-coordinate-means}

\begin{gridlemma}[The centred colour]\label{lem:centred-colour} Let $m\ge6$ be even. Suppose a bichromatic dominating set of $2m$ queens on $Q_{4m}$ has $m$ empty lines of each parity on both axes. Suppose the two empty column classes have the same mean $\alpha$, the two empty row classes have the same mean $\beta$, and one queen colour has mean coordinates $(\alpha,\beta)$. If the other colour has a different mean on both axes, the placement is impossible.
\end{gridlemma}
\begin{proof}
Use $(\alpha,\beta)$ as origin. Number the column sets $X_0,X_1$ and row sets $Y_0,Y_1$ so that the centred colour covers the two matching indices. It has labels $D_0,S_0$. Write $U,V$ for the sums of queen column and row coordinates in the other colour and $D_1,S_1$ for its labels, with sums $d=V-U$, $s=V+U$. Both $U,V$ are nonzero. The \HBref{hb:even-square-variance}{even-square variance identity} gives $p_2(X_0)=p_2(Y_1)$ and $p_2(X_1)=p_2(Y_0)$. The covariance identity gives $p_2(S_0)=p_2(D_0)$ and $p_2(S_1)-p_2(D_1)=4UV$, since the grid axes are centred.

In the order $X_0,X_1,Y_0,Y_1,D_0,S_0,D_1,S_1$, the first three moment vectors now have the form
\begin{equation}\label{eq:centre-cubic-moments}
\begin{aligned}
 p_1&=(0,0,0,0,0,0,d,s),\\
 p_2&=(a,b,b,a,v,v,w-4UV,w),\\
 p_3&=(0,0,0,0,0,0,d^3,s^3).
\end{aligned}
\end{equation}
For the last line, use the parity grids $X_i\times Y_j$ in the order $00$, $01$, $11$, $10$, followed by the full grid. Each provides its two weight-three equations with the multipliers $y,x$. Substitution shows the proposed cubic vector satisfies all ten equations for arbitrary $a,b,v,w$. The zero-indexed rows $0,1,2,3,4,5,8,9$ have determinant
\[
 \frac{-4h^{10}}{729(h+1)^4(2h-1)^4(2h+1)^2(4h-1)^2},\qquad h=m/2,
\]
on the eight cubic moments, proving uniqueness. The symbolic checker (\file{code/frame/check_single_repeat_moments.py}) verifies both the substitution and the determinant directly over the rational function field.

Both label cubics of the centred colour vanish. The reflection induction in Lemma~\ref{lem:centred-square} therefore applies on both axes, giving $X_i=-X_i$, $Y_i=-Y_i$ for both parities. In particular $\alpha,\beta$ are integers.

Complete the other colour's pools to $D'=D_1\cup\{-d\}$ and $S'=S_1\cup\{-s\}$, counting occurrences. Both have odd size $g=m+1$ and vanishing first and third moments by \eqref{eq:centre-cubic-moments}. They are both centrally symmetric. Indeed, on the symmetric grid $X_0\times Y_1$ compare their covering polynomial to its image under simultaneous negation of both coordinates. If a first unequal coefficient in either univariate label polynomial occurs at odd depth $r$, then $r\ge5$. The difference of the two covering polynomials vanishes on the grid. Each coefficient of total degree $N=2g-r$ at an index $j$ with $m+3-r\le j\le m-1$ must vanish by interpolation on subsets. These coefficients are proportional to
\[
 [z^j](1-z)^{g-r}(1+z)^g\,\bigl(A+(-1)^j B\bigr),
\]
where $A,B$ are the first coefficient changes of the two pools. The central two coefficients of the displayed binomial product belong to the indicated interval, are equal by reciprocity since $g-r$ is even, and cannot both vanish by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:op}). Their indices have opposite parity, forcing $A=B=0$. Thus no such depth exists.

Return to board coordinates $0,\ldots,M$, with $M=4m-1$. Every occupied row and column contains one queen. Summing the empty and occupied lines on each axis gives
\[
 U=4m(M/2-\alpha),\qquad V=4m(M/2-\beta).
\]
If $d\ne0$, symmetry of $D'$ forces $d$ to occur in the actual pool $D_1$. Its original board difference label is
\[
 d+\beta-\alpha=M(\alpha-\beta).
\]
Similarly if $s\ne0$, an actual board sum label is
\[
 s+\alpha+\beta=M(1+M-\alpha-\beta).
\]
Hence each of the integers $\alpha-\beta$, $M-\alpha-\beta$ is $0,1$ or $-1$ by the board label ranges. Their sum is odd, so exactly one is nonzero. It forces a board difference label $\pm M$ or a board sum label $0,2M$, respectively. This label belongs to a unique board square, forcing a queen of the second colour in a corner.

The corner queen's other diagonal has centred label zero. Indeed when $\alpha=\beta$ the forced corner has equal coordinates, while when $\alpha+\beta=M$ its coordinates sum to $M$. The corresponding actual label pool is symmetric, since its adjoined label was zero. Its size is even, so zero occurs with even multiplicity. Another queen therefore covers the entire non-tangent diagonal of the corner queen. Delete that corner queen and its row and column. Each remaining square it covered on the remaining board is still dominated. This gives a dominating set of $2m-1$ queens on $Q_{4m-1}$,
whereas the lower bound $(n-1)/2$ on an odd board is attained only
at $n=3,11$~\cite{FW,Weakley}.
\end{proof}

\subsection{Complementary matched axes}\label{hb:centred-even-square:complementary-matched-axes}

Let $n=4m=8h$, $h\ge3$. Suppose the two queen colours have the same mean board row $\eta$, also the mean of one empty row class $R_L$, and distinct mean board columns $t_0,t_1$, also the respective means of the two empty column classes. Suppose $(t_0+t_1)/2=b=(4m-1)/2$, and that the other empty row class $R_H$ has a different mean. Number the colours so that colour $i$ covers column class $i$ against $R_H$ and the opposite column class against $R_L$. These are the complementary matched axes at $v=-u$, $u=\pm1$ in the \HBref{hb:eight-means}{parity-mean reductions}. The normalization also covers both signs and the aligned case. For $v=-u$, $u=1$ the shared row sum is $-t$ and $R_L$ is the class with this sum. For $u=-1$ the shared sum is $t$; exchanging the colour and row-class names yields the displayed moment convention. For $t=1$, $v=u=\pm1$, transposition sends the queen sums $(u,-u),(u,u)$ to $(-u,u),(u,u)$, reducing to $v=-u$. If $t=-1$, first reverse the ordinate about the board midpoint, retaining parity class names; this changes $t$ to $1$ and permutes and negates the label families. Equality of the coordinate sum of a queen colour to a single empty column class forces $h$ even: each colour has exactly $h$ odd columns, whereas an empty class of size $2h$ has even sum.

Translate to $(b,\eta)$, scale to column parity sums $1,-1$, and write $2\tau$ for the high-row sum. In the order $X_0,X_1,R_H,R_L,D_0,S_0,D_1,S_1$ the first moments are
\[ (1,-1,2\tau,0,-1,1,1,-1). \]
The weight-two identities give equal difference and sum second moments $l_i$ in each colour. Write $a_i=p_2(X_i)$. Solving the same eight independent cubic equations used in \eqref{eq:centre-cubic-moments}, the two unused equations give $l_1-l_0=(m-1)(a_0-a_1)$. Now move the column origin for each colour to its own queen mean. In these coordinates its two label pools have mean zero; denote their cubics by $d_i,s_i$. The same cubic solution gives
\[
 d_0+s_0=d_1+s_1,\qquad
 (d_0-s_0)+(d_1-s_1)=-\frac{4(h-1)(2h-1)}h(a_1-a_0).
\]
The symbolic checker (\file{code/frame/check_single_repeat_moments.py}) evaluates these expressions with free second moments.

Lemma~\ref{lem:one-matched-coordinate} gives $d_i^2=s_i^2$. If one colour has the row reflection, then $d_i+s_i=0$ in both colours. Applying the lemma to the transposed low-row grid of each colour gives the common row reflection about $\eta$. Otherwise both colours have the column reflection about their own means, with equal sums and differences in those coordinates.

\subsubsection{Excluding common row reflection}\label{hb:centred-even-square:excluding-common-row-reflection}

Transpose the board, take $\eta$ as the origin on the reflected axis, and keep raw coordinates on the other axis. Then $\eta$ is an integer, since the low empty class has a single board parity. The full common label multiset covers the grid with the $k=2m$ empty coordinates $C$ on the other axis and the symmetric hull $J$ of the actual empty coordinates on the reflected axis. Its size is $k,k+1$ or $k+2$ by the perimeter bound. Exactly the high class can gain reflected partners. The common label mean is the midpoint $b$, since the total occupied coordinate mean on the other axis is $b$.

A hull of size $k$ would make both the empty and occupied axes have mean $\eta$, although $\eta$ is integral and $b$ is a half-integer. For a hull of size $k+2$, the two added indices have sum $k(2\eta-(2k-1))$ in coordinates relative to $\eta$. Each absolute value is at most $(2k-1+|2\eta-(2k-1)|)/2$. Thus $|2\eta-(2k-1)|=1$; by a board reflection take $\eta=k-1$. The largest radius $A$ is at most $k-1$, since $A=k$ would require the two additions $-k$ and zero, whereas an even-sized symmetric hull contains no zero. The enlarged parity class has $m+2$ members, the other $m$. Apply Appendix~\ref{hb:eight-unequal:applying-the-identities-on-the-board}
with $J$ as its column set and $C$ as its row set. In the original board
these are the enlarged row set centred at $\eta$ and the empty columns
in their original coordinates, respectively. The latter axis has single
occupancy on its complement and mean $b$ on its empty set. On the former
axis it is the high class that gained two reflected partners. The bound
$A<k$ just proved takes the place of that appendix's restriction on
which class can contain a radius $k$. The hull $J$ has integer coordinates relative to $\eta$, with $m+2$
and $m$ indices in its two parity classes. Each colour's labels cover its
own parity blocks throughout $J$: adjoining a reflected index preserves
coverage by that colour because its two label multisets coincide.
The empty set $C$ on the raw axis and the common label pool both have
mean $b$. Thus \eqref{eq:hb:eight-unequal:4} holds with $y_0=\min C$.

In the symmetric cases Lemma~\ref{lem:wide-board-exclusion} puts every
queen on the reflected axis's centre line. For the signed-block cases,
use the notation of Proposition~\ref{prop:signed-blocks}, including
$C=A-a$ for the radius difference within the following list.
\begin{itemize}
\item The mean identity and \eqref{eq:hb:eight-unequal:3} force $A=k$
for $r=1$, for $r=m-1$ with $C$ odd, and for $C=3$ in the last
alternative. Each contradicts $A<k$.
\item If $d=2mc$, integrality of $A=(2m+1)C/2$ makes $C$ even, giving
$A>k$. If $d=(r+1)c$ with $r\ge2$, the signed list repeats a radius
or contains zero. If $r=m-1$ with $C$ even, all columns have one parity.
Each conclusion is incompatible with $J$.
\item The remaining $C=2$ case uses the high columns of $J$ and the rows
odd relative to $y_0$. This block has one colour and its reflected
targets are covered by that same colour. The lossless-rectangle
calculation therefore gives step $6-4/m$ between successive labels
of one parity, impossible for $m\ge4$.
\end{itemize}
This excludes the hull of size $k+2$.

If the hull has size $k+1$, it contains zero, so write it as $\{0\}\cup(\pm V)$ with $V>0$ of size $m$. Lemma~\ref{hb:zero-in-hull} gives $L=C=\{0,2k-1\}\cup V\cup(2k-1-V)=H\cup(u+H)$ for a unique $u\in V$ exceeding $(2k-1)/2$, with $|H|=m$ and $H=(2k-1-u)-H$. The one added index $j$ satisfies $j=k(2\eta-(2k-1))$, and $0<|j|<2k-1$. Reflecting the board gives $\eta=k-1$ and $j=-k$. Thus $k$ is the largest radius, so $u=k$ and $H=(k-1)-H\subseteq[0,k-1]$ with $0\in H$. The actual empty coordinates about $\eta$ are $0,k$ and $\pm(H\setminus\{0\})$. Put $I=[0,k-1]\setminus H$. The occupied coordinates on this axis are $\pm I$, and on the other axis $I\cup(k+I)$. In the sum of the two squared label families the half-sum equals the sum of the two occupied-axis square sums. Since $I,H$ have the same size and mean $(k-1)/2$, cancellation gives
\[
 \sum_{j\in I}j^2=\frac13\sum_{j=0}^{k-1}j^2.
\]
By Cauchy--Schwarz, the left side is at least $|I|((k-1)/2)^2=k(k-1)^2/8$, strictly larger than the right side for $k>5$. This excludes common row reflection.

\subsubsection{Two remaining progressions under column reflection}\label{hb:centred-even-square:two-remaining-progressions-under-column-reflection}

In this case $d_i=s_i$ for both colours. The cubic identities give $a_0=a_1$ and $l_0=l_1$. Thus the two column sets, translated to their own reflection centres $t_i$, have matching first and second moments; the same is true of their label sets $L_i$, taking raw row coordinates and column origin $t_i$. In these coordinates each colour uses $L_i$ as both slopes. Both $t_i$ are integers, by the single parity of each symmetric column set.

In fact the two column shapes are identical, as are $L_0,L_1$. For the induction let $K_i$ be the symmetric translated column sets, $s=t_1-t_0$. Compare $K_0$ to $K_1$ against the same $R_H$ and $K_1+s$ to $K_0+s$ against the same $R_L$. The latter follows by reflecting the columns of one colour's low-row grid. At the first potentially unmatched power $w\ge3$, these comparisons give, on even indices $m+1-w\le j\le m-1$,
\[
 \pm c_{j+w}\Delta K=2f_j\Delta L,\qquad
 c_j=[Z^j](1-Z^2)^m,\quad f_j=[Z^j](1-Z)^{m-w}(1+Z)^m.
\]
The signs are opposite. At odd $w$ the axis difference is already zero; at even $w$ the indicated $c_{j+w}$ is nonzero. At weights 3 and 4 the normalized coefficients $f_{m-2}$ are $h/(4h-2)$ and $h/(4h-6)$ respectively. For $w\ge5$ two consecutive even indices are available in $[0,2m-w-1]$ and Lemma~\ref{hb:binomial-recurrence}(\ref{bin:sym}) rules out simultaneous zeros there. The induction and Newton's identities give $K_0=K_1=K$ and $L_0=L_1=L$.

Now $s$ is odd, since $t_0+t_1=2b$; take $s>0$ by reflecting the board. In the raw row coordinates the common labels cover
\[ K\times R_H,\qquad ((K-s)\cup(K+s))\times R_L. \]
The second column set has size at most $m+2$. Consequently $K$ consists of at most two maximal arithmetic progressions of step $2s$: each such progression contributes one excess member to the union. If there is one, central symmetry gives $K=s\{-(m-1),-(m-3),\ldots,m-1\}$. The board span of its two translates at centres $t_0,t_1$ forces $s=1$. The enlarged set then contains zero, so $L=R_L$. All occupied row coordinates are means of two members of $R_L$. The two board endpoints are therefore empty, one in each parity class. At the endpoint of $R_L$, coverage requires $m/2+1$ labels at the inward even offsets $0,2,\ldots,m$. At the opposite endpoint of $R_H$, it requires $m/2$ labels at inward offsets $1,3,\ldots,m-1$. These groups are disjoint and exceed $|L|=m$.

If there are two progressions, the enlarged symmetric set has even size $m+2$ and omits zero. Thus $K$ omits $0,\pm s$. A progression fixed by negation would contain $0$ or $\pm s$, so negation exchanges the progressions and both have length $h$. For some $e$ one therefore has
\[
 K=\bigcup_{i=0}^{h-1}\{\pm e+(2i-h+1)s\},\qquad
 (K-s)\cup(K+s)=\bigcup_{i=0}^h\{\pm e+(2i-h)s\}.
\]
The raw empty columns are $t_0+K,t_1+K$, so $2s(h-1)+s\le8h-1$, giving $s\in\{1,3\}$. The low grid is now a lossless $(m+2)$ by $m$ rectangle. Symmetry of both its row and label sets about their common mean $\eta$ would give the excluded common row reflection. Apply Proposition~\ref{prop:signed-blocks} with $q=h$, since this
grid has $m+2=2h+2$ columns and $m=2h$ rows. The symmetric cases are
excluded, so the rectangle has the signed blocks in
\eqref{eq:hb:eight-unequal:1} with $u\ne0$. Its five possible
parameter relations and the corresponding mean constraints are
\eqref{eq:hb:eight-unequal:2} and \eqref{eq:hb:eight-unequal:3}.

\subsubsection{Excluding the two progressions}\label{hb:centred-even-square:excluding-the-two-progressions}

Take $e>0$. It is an integer, since the progressions have integer coordinates. Write $A=e+hs$ for the largest radius of the enlarged hull, $a$ for its second radius, $c=(A-a)/2$ and $d=(A+a)/2$. The second largest coordinate is either $A-2s$ from the same progression or $A-2e$ from the opposite progression, so $c=\min(e,s)$ and $d=A-c$. Write row and label coordinates about the midpoint of the low row frame. There exist $1\le r<h$ and $h-r$ signed radii $T$ with distinct nonzero magnitudes strictly less than $a$, such that
\[
\begin{aligned}
 U&=\{\pm(A-2ic):0\le i\le r\}\cup(\pm T),\\
 R_L&=\{\pm(d-2ic):0\le i<r\}\cup(T\pm c),\\
 L&=\{\pm(2i+1)c:0\le i<r\}\cup(T\pm d).
\end{aligned}
\]
Here $U=(K-s)\cup(K+s)$. In these coordinates write $v=\sum T/h$ for the common mean of $R_L,L$. The \HBref{hb:eight-unequal}{wide-rectangle identities} require
\[ r=1,\quad r=h-1,\quad d=2hc,\quad d=(r+1)c,\quad\text{or}\quad d=(h+r-1)c. \]

First take $e<s$. Thus $s=3$, $e=1$ or 2, $c=e$, $d=3h$. Every coordinate of $U$ is $\pm e$ modulo six since $h$ is even. If $r\ge2$, the required coordinate $A-4c$ has residue $-3e$ modulo six, impossible. Hence $r=1$. All elements of $T$ have residues $\pm e$ modulo three, so every label has residue $\pm e$, with both residues present from $\pm c$. The low row set has $h+1$ members of residue zero: its two endpoints $\pm d$, and one of each pair $T\pm c$. The high rows have at least $h$ members of residue zero. Indeed $K$ has $h$ columns of each nonzero residue. High rows of residue $e$ against columns of residue $e$ all require sum labels of residue $-e$, giving at least $h+|R_{H,e}|-1$ such labels if this row class is nonempty, by the elementary sumset cardinality bound. The same applies with signs reversed. If both row classes occur, they have together at most two members since $|L|=2h$. If only one occurs it has at most $h$ members since its required label class has size at most $2h-1$.

As both $y-x$ and $y+x$ avoid zero modulo three in each colour's translated coordinates, every queen has either zero row residue or zero column residue in these coordinates. The two column origins differ by three and the row origin is common, so these are single physical board residues. The available occupied lines in their union number at most $2\lceil 8h/3\rceil-(2h+1)<4h$. This is impossible with $4h$ queens singly occupying their own rows and columns.

It remains that $e\ge s$, $c=s$, $d=e+(h-1)s$. If $e=js$ with $1\le j\le h$, the two progressions in $U$ coincide at some coordinate, which its full cardinality forbids. Thus $d=(h+r-1)c$ would give the forbidden $e=rs$, and $d=(r+1)c$ with $e\ge s$ would give $e=(r-h+2)s$ with integer multiplier between 1 and $h$.

At $r=1$, the wide-rectangle identities give $v^2=(h-1)^2s^2/h^2$. The half-square-sum of $U$ is $(h+1)e^2+s^2h(h+1)(h+2)/3$ from its two progressions. Subtracting $A^2+(A-2s)^2$ gives $\sum T^2$. Hence the centred second moment $z_2$ in the wide-grid equations is this difference minus $(h+1)v^2$. Substitution in its weight-two equation gives
\[
 0=\frac{2(h-1)(e-s)(e-(h+1)s)}{2h-1}.
\]
The symbolic check (\file{code/frame/check_wide_block_moments.py}) performs the substitution. Since $e=s$ is forbidden, $e=(h+1)s$, which is also the alternative $d=2hc$. In that case $\max K=2hs$. The raw board bound $\max K\le4h-(s+1)/2$ forces $s=1$. Then $A=2h+1$, $a=2h-1$, $d=2h$, and $\max|T|\le2h-3$ by the parity of $U$. The label range has length at most $8h-6$, by the displayed description of $L$. Both extreme board columns are occupied since $\max K=2h$; either one has distance at least $4h-1$ to its queen colour's column centre. The column displacement of each queen is half the difference of two members of $L$. This requires label range at least $8h-2$.

Finally let $r=h-1$. The single member of $T$ has magnitude $|2hs-s-d|=|hs-e|$ by the wide-rectangle identities. Reflect the frame ordinate if needed to put $T=\{e-hs\}$. Then
\[
 L=\{\pm(2j+1)s:0\le j\le h-2\}\cup\{-(2h-1)s,2e-s\}.
\]
If $s=3$, all but at most one label have the same residue modulo three. Each colour then has at most two queens using an exceptional occurrence (one in each slope). All other queens have both labels in the same residue, so their column is congruent to their colour's centre modulo three. The centres coincide modulo three. Thus $4h-4>\lceil8h/3\rceil$ occupied columns would lie in one residue, impossible for even $h\ge4$.

If $s=1$, disjointness of the progressions gives $e>h$, and the board gives $e\le3h$. For $e<3h$ the board's two extreme columns are occupied: $\max K=e+h-1<4h-1$. Again the label range must be at least $8h-2$, but its length is exactly $2(e+h-1)<8h-2$. For $e=3h$ the two classes $t_i+K$ occupy the two outer blocks of empty columns $[0,2h-1]\cup[6h,8h-1]$. Every queen column is therefore within distance $2h$ of its own centre. The label $6h-1$ exceeds every other label by at least $4h+2$, so it must be paired with itself in both slopes of its queen colour. This forces a queen at the same physical row in each colour, contrary to single occupancy. The two progressions, and hence all complementary matched-axis cases, are excluded.
\section{The aligned frame with one matched colour}\label{hb:aligned-anti-reflection}

Let $m=2h\ge6$. Use the \HBref{hb:eight-means}{four-grid normalization} with $t=u=1$, $v^2\ne1$. The four empty parity sets $X_0,X_1,Y_0,Y_1$ have size $m$ and respective sums $1,-1,1,-1$. The coordinate sums of the two queen colours are $(1,-1)$ and $(v,v)$. Colour $i\mathbin{\mathrm{xor}}j$ covers $X_i\times Y_j$ and its diagonal multisets are $D_{i\mathbin{\mathrm{xor}}j},S_{i\mathbin{\mathrm{xor}}j}$, with difference convention $y-x$. We prove

\[
X_i=-Y_{1-i},\qquad S_0=-S_0,\qquad S_1'= -S_1',\qquad
S_1'=S_1\mathbin{\dot\cup}\{-2v\}.
\]

\subsection{The first five moments}\label{hb:aligned-anti-reflection:the-first-five-moments}

On the two grids of colour one the queen means differ from both grid means, so the \HBref{hb:even-square-variance}{even-square variance identity} gives $p_2(X_i)=p_2(Y_{1-i})$. Here $p_w$ is the sum of $w$th powers. The weight-three identities give

\[p_3(X_i)=-p_3(Y_{1-i}),\qquad p_3(S_0)=0,\qquad p_3(S_1)=(2v)^3.\]

For the computation, order the eight moments as $X_0,X_1,Y_0,Y_1,D_0,S_0,D_1,S_1$. Use the first moments $(1,-1,1,-1,-2,0,0,2v)$ and second moments $(a,b,b,a,d_0,s_0,d_1,s_1)$. The weight-two equations determine $d_0,d_1$. The six cubic rows from grids $00,01,10$ and the two full-grid rows determine the eight cubic moments. With the binomial normalization in the four-grid calculation their determinant is

\[
\frac{4h^{10}}{729(h+1)^4(2h-1)^4(2h+1)^2(4h-1)^2}.
\]

Substituting into the two unused cubic rows determines $s_0$ and yields the identities above. The symbolic verifier (\file{code/frame/check_aligned_anti_reflection.py}) keeps $a,b,s_1,v$ free.

Use $S_1'$ in place of $S_1$ from now on. The enlarged covering polynomial still vanishes on both of its grids. Compare the inputs on $X_i\times Y_j$ with those on $-Y_{1-i}\times(-X_{1-j})$. This is the image of the grid $X_{1-j}\times Y_{1-i}$ under $(x,y)\mapsto(-y,-x)$. Differences are fixed, sums are negated, and the associated colour is unchanged. All input moments through degree three agree by the preceding identities.

Set $H_i=p_4(X_i)-p_4(Y_{1-i})$. The fourth-power changes on columns and rows are $H_i,-H_{1-j}$, and every fourth-power label change is zero. On grid $00$ the row with multiplier $xy$ gives $H_0=H_1$, since the coefficients of $z^{m-2}$ and $z^{m+2}$ in $(1-z^2)^m$ agree and are nonzero. Write their common value as $H$.

At weight five the unknowns are $H$, the two changes $p_5(X_i)+p_5(Y_{1-i})$, and the two changes $2p_5(S_0),2p_5(S_1')$. Take the four rows of grid $00$ with multiplier $x^a y^{3-a}$ for $a=0,1,2,3$, followed by the row of grid $01$ with multiplier $y^2$. Each row is the difference of the two product interpolation functionals divided by $(-1)^h\binom{2h}{h}$. The determinant in the listed column order is

\[
\frac{h^4(2h+1)^2}{500(h+1)^3(h+2)^2(2h-3)^2(2h-1)^2}.
\]

This second identity is checked by the same verifier. Its first column includes the degree-four change multiplied by the degree-one terms of the functional. Hence $H=0$ and all input moments through degree five agree.

\subsection{Lifting the reflection}\label{hb:aligned-anti-reflection:lifting-the-reflection}

For $6\le w\le m$, assume equality below weight $w$. On $X_i\times Y_{1-i}$ write $c_j=[z^j](1-z^2)^m(1+z)$ and $b_j=[z^j](1-z)^m(1+z)^{m+1-w}$. Let $U_i=p_w(X_i)-(-1)^w p_w(Y_{1-i})$. The row change on this grid is $-(-1)^wU_i$ and its difference labels are fixed. After cancellation of lower moments the equations become

\[
 \big(c_{j+w}-(-1)^wc_j\big)U_i
 = b_j\big(1-(-1)^w\big)p_w(S_1'),
 \qquad m+2-w\le j\le m-1 .
\]

For even $w\ge6$, take $j=m-2$. The two coefficients on the left have binomial magnitudes $\binom m{h-1+w/2}$ and $\binom m{h-1}$, which differ. This gives $U_0=U_1=0$.

For odd $w\ge7$ put $V_j=c_{j+w}+c_j$ and $N=2m+1-w$. Apply Lemma~\ref{hb:binomial-recurrence}(\ref{bin:op}) with $d=m$, $s=m+1$, and $r=w$: the operator $\mathcal{L}$ annihilates $b$ (which has no two consecutive zeros in $[0,N]$) and maps $V$ to $w(e_j-e_{j+w+1})$, where $e_j=[z^j](1-z^2)^{m+1}$. At two distinct even interior indices $j=2k$, the terms have binomial magnitudes $\binom{m+1}k$ and $\binom{m+1}{k+(w+1)/2}$, which coincide for at most one $k$. Therefore $V_j$ fails the recurrence on the interval, so the two vectors are linearly independent, giving $U_0=U_1=p_w(S_1')=0$. On grid $00$ only $2p_w(S_0)$ remains, whose coefficients come from $(1-z)^m(1+z)^{m-w}$ on $m+1-w\le j\le m-1$ and cannot all vanish by Lemma~\ref{hb:binomial-recurrence}(\ref{bin:op}).

Newton's identities now identify both degree-$m$ axes and the degree-$m$ sum family with their reflected images. On grid $01$ at weight $m+1$ only the last power-sum change of $S_1'$ remains. Its coefficient at $j=m-1$ in $(1-z)^m$ is nonzero. This proves the three multiset identities.

\subsection{Coordinates on the board}\label{hb:aligned-anti-reflection:coordinates-on-the-board}

Let $c,r$ be the physical mean column and row of colour zero. These are also the physical means of $X_0,Y_1$, respectively. Relative to them the sums in both label families of this colour vanish. Its sum-label origin has not moved in normalized coordinates, since the translation vector is $(1/m,-1/m)$. Thus its centred sum-label third moment still vanishes. Lemma~\ref{lem:one-matched-coordinate} applied to its first grid also gives vanishing centred difference-label third moment. Applying the column and row conclusions to the two grids, its translated labels are one symmetric multiset $L=-L$ in both slopes, and both matched axes are symmetric about their respective means. In particular $c,r$ are integers, since each axis is of one physical parity.

In these physical coordinates the anti-transposition just proved has the form $X_0=-Y_1$, $X_1=-Y_0$ after each axis uses its own matched mean as origin. Write $K=X_0=Y_1=-K$ and $F=X_1=-Y_0$, with $f$ the nonzero mean of $F$. Let $U,V$ denote the translated column and row sums of colour one. Its coordinate sums relative to the full empty means are equal, giving $U-V=mf$. On the physical board, all occupied lines are singly occupied. Writing $b=(4m-1)/2$ and adding the empty and occupied sums on each axis gives

\[
4m(b-c)=mf+U,\qquad 4m(b-r)=-mf+V .
\]
Subtract the two equations and use $U-V=mf$. The physical centres satisfy
\begin{equation}\label{eq:aligned-centres}
4(r-c)=3f .
\end{equation}
\subsection{The diagonal labels on the matched square}\label{hb:aligned-frame:the-two-empty-axes-and-the-physical-labels}\label{hb:aligned-frame}

Continue in physical coordinates about $(c,r)$. The matched colour
covers $K\times(-F)$ and $F\times K$ with $L$ in both slopes.
The other colour covers $K^2$ and $F\times(-F)$, and its difference
total is $V-U=-mf\ne0$. Here $K,F$ have opposite coordinate
parities on the column axis, and $m=2h\ge8$ since a match requires
even $h$.

On $K\times K$ keep only labels paired with their negatives in both slopes, counting distinct values. This preserves coverage, since all four combinations of signs on the two diagonal labels occur among the symmetries of this square. The retained differences have size at most $m-1$ since the true difference total is nonzero. Thus sum zero is necessary, or all $m$ points $(x,-x)$ would need distinct differences. The paired sum set has odd cardinality, hence size at most $m-1$. The perimeter needs at least $2m-2$ labels. Both sets therefore have size $m-1$, and Lemma~\ref{lem:quarter-sharp-square} identifies them as a single symmetric set $N$ containing zero. Each physical multiset has one further occurrence, possibly repeated. The extra difference is $-mf$, and we denote the extra sum by $s$.

On $F\times(-F)$ the map $(x,y)\mapsto(-y,-x)$ fixes differences and negates sums. This permits deletion of the extra sum occurrence, whether it lies in $N$ or outside it. Reflect the row coordinate. We obtain coverage of $F\times F$ by differences $N$ and sums $N\mathbin{\dot\cup}\{mf\}$.

\subsection{The two possible sizes of the symmetric hull}\label{hb:aligned-frame:the-two-possible-sizes-of-the-symmetric-hull}

Put $Z=F\cup(-F)$. The matched colour covers $K\times Z$ with $L$ in both slopes. The perimeter bound gives $|Z|\le m+2$, and $f\ne0$ gives $|Z|>m$. Write $E=F\setminus(-F)$, so $\sum E=mf$. If a cell of $F^2$ misses both labels in $N$, its coordinate sum must equal $mf$. Neither nonzero coordinate can have its opposite in $F$, since negating it preserves the absence of both labels in $N$ while changing the coordinate sum. A cell with equal absolute coordinates has zero as a label. These facts restrict the possible holes in the coverage of $Z^2$ by $N$ alone.

\textbf{One additional coordinate.} Here $Z$ contains zero, and $E=\{mf\}$. The only possible holes in $Z^2$ are $(0,\pm mf)$ and their transposes. The perimeter contains $4m$ cells, while $N$ in both slopes covers at most $4m-4$ of them. Thus all four holes lie on the perimeter, and $A=|mf|$ is the largest radius. At coordinate zero the remaining targets give $N=F\cap(-F)$. Let $B=\max N$, with $0<B<A$. For every positive $z\in N$, the cells with absolute coordinates $(A,z)$ and $(B,z)$ imply $A-z,B-z\in N$, since the larger sum is above $B$. Therefore $A-B$ is a member. Composing the two reflections gives $z-(A-B)\in N$ for $z\ge A-B$, while $0<z<A-B$ is impossible because $A-z>B$. All positive members descend to zero and the chain from the maximum fills every step. It follows that $N$ is a progression of step $A-B$, with $B=(m/2-1)(A-B)$, so $A-B=2|f|$. The actual set $F=N\cup\{mf\}$ is a progression of length $m$ with this step. Its coordinates all have the parity of zero, so the step is even and $f$ integral. Equation \eqref{eq:aligned-centres} makes $f$ a nonzero multiple of four. The resulting span $2|f|(m-1)$ exceeds the board width $4m-1$.

\textbf{Two additional coordinates.} Now $0\notin Z$ and $E=\{p,q\}$ with distinct absolute values. The only possible holes in $Z^2$ are the eight sign choices and transposes of $(p,q)$. There are $4m+4$ perimeter cells and again at most $4m-4$ hits. All eight holes occur on the perimeter, all other boundary cells are covered exactly once, and one of $|p|,|q|$ is its extreme radius $A$. Reverse both axes if necessary and take $p=A$.

Write $B=\max K$. Lemma~\ref{lem:symmetric-wide-descent} on $Z\times K$ gives $\delta=A-B>0$ and

\[
\begin{aligned}
 L&=\{\pm(2i-1)\delta:1\le i\le h\},\\
 K&=\{\pm(A-(2i-1)\delta):1\le i\le h\},\\
 Z&=\{\pm(A-2i\delta):0\le i\le h\}.
\end{aligned}
\]

Since $A,B$ have opposite parities, $\delta$ is an odd integer.

Put $a=A/\delta$ and henceforth use units of $\delta$. The largest positive matched-colour label $2h-1$ is strictly smaller than $a+(a-1)$, since the tangent hits just one boundary cell, so $a>h$. Also $a\notin\{h+1,\ldots,2h\}$. Indeed for any such integer choose $1\le i,i'\le h$ with $i+i'=a$; then the interior coordinates $a-2i,a-2i'$ are opposite, or zero if the indices coincide, contrary to their distinct absolute projections.

Let $1\le j\le h$ be the index for $|q|=|a-2j|$. Write $U_i=2i$, $V_i=2a-2i$. In these units the perimeter of $Z^2$ at outer coordinate $a$ requires one positive label of $N$ from each pair $\{U_i,V_i\}$ for $1\le i\le h$, $i\ne j$. The perimeter of $K^2$ at $a-1$ requires one from each pair $\{U_i,V_{i+1}\}$ for $1\le i<h$. Each list selects $h-1$ labels, the full number of positive members of $N$. The $U$'s and $V$'s are disjoint, since $U_i=V_{i'}$ would give the forbidden integer $a=i+i'$. The second list contains no $V_1$ and no $U_h$, so neither can belong
to $N_{>0}$. If $1<j$, the first pair of the first list forces $U_1$.
Selecting $U_i$ rules out $V_{i+1}$ in the second list and forces
$U_{i+1}$ in the first whenever $i+1<j$. From the other end, if $j<h$,
the last pair of the first list forces $V_h$. Selecting $V_i$ rules
out $U_{i-1}$ in the second list and forces $V_{i-1}$ in the first
whenever $i-1>j$. These choices already account for all $h-1$ labels,
including when $j$ is an endpoint. Hence

\begin{equation}\label{eq:aligned-transversal}
N_{>0}=\{2i:1\le i<j\}\ \cup\ \{2a-2i:j<i\le h\}.
\end{equation}

\subsection{The exceptional index is an endpoint}\label{hb:aligned-frame:the-exceptional-index-is-an-endpoint}

In the same units $q=2j-a$ or $a-2j$, $F=Z\setminus\{-a,-q\}$, and the extra sum on $F^2$ is $a+q$. Apply the product interpolation functional on $F^2$ to $y^2P(x,y)$, where $P$ is the diagonal polynomial with differences $N$ and sums $N\mathbin{\dot\cup}\{a+q\}$. Its total degree after multiplication is $2m+1$, three beyond the interpolation degree $2m-2$. After division by $(-1)^h\binom{2h}{h}$, the resulting expression is

\begin{equation}\label{eq:aligned-hole-cubic}
\frac{4(j-h)(2h+1-2a)(h+j-a)}{2h-1}
\begin{cases}-j,&q=2j-a,\\ j-a,&q=a-2j.\end{cases}
\end{equation}

For an explicit check, for $k=1,2,3$ take the axis power sums from $\sum_{z\in Z}z^k-(-a)^k-(-q)^k$, and the difference power sums from \eqref{eq:aligned-transversal} and its negatives. The sum power sums are the difference power sums plus $(a+q)^k$. In the standard leading-coefficient formula a term with complete homogeneous indices $i,j'$ on the axes and root-polynomial depths $d,s$ on the labels takes the coefficient of $z^{m-1+i}$ in $(1-z)^{m-1-d}(1+z)^{m-s}$, with $i+j'+d+s=3$. This gives \eqref{eq:aligned-hole-cubic} in both cases, as verified symbolically by \file{code/frame/check_aligned_frame_hole.py}.

The expression must vanish. We have $a>h\ge j>0$. The factor $2h+1-2a$ cannot vanish because $A$ is integral and $\delta$ odd. The factor $h+j-a$ cannot vanish by the prohibition on integer $a$ in this interval. Thus $j=h$.

\subsection{Distinct occupied columns}\label{hb:aligned-frame:distinct-occupied-columns}

Return to board units. All members of $N$ are now even multiples of $\delta$ through $(m-2)\delta$ in magnitude, and $L$ consists of the intervening odd multiples through $(m-1)\delta$. Across the two slopes, at most two queens use either exceptional occurrence. Each remaining queen has its two diagonal labels divisible by $\delta$, so its raw column is congruent to $c$ modulo the odd integer $\delta$. The $2m-2$ distinct columns required cannot fit in one residue modulo any $\delta\ge3$ on $4m$ columns, for $m\ge8$. Hence $\delta=1$.

Those same queens have column offset of magnitude at most $m-1$. There are $2m-1$ integer offsets in that interval, so at most one can belong to the empty columns. But $K$ contains both $\pm(A-(m-1))$, distinct since $A$ is now an integer greater than $2h=m$ by the projection constraint. Thus $A>2m-2$. The largest radius of $K$ is $A-1$ about the integral centre $c$, giving $A\le2m$ from the width of the board. Therefore $A=2m-1$ or $2m$. At $j=h$, $mf=A+q$ is $m$ or $2A-m$. Consequently

\[ f\in\{1,\ 3-2/m,\ 3\}. \]

For $m\ge8$ none has integral $3f/4$, contradicting \eqref{eq:aligned-centres}. This completes the aligned-frame exclusion.

\end{document}